\documentclass[runningheads,orivec]{llncs}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsfonts}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{multirow}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[section]{placeins}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newcommand{\F}{\mathbb{F}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\Pr}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\rk}{\mathrm{rank}}
\newcommand{\Row}{\mathrm{Row}}
\newcommand{\Col}{\mathrm{Col}}
\newcommand{\im}{\mathrm{im}}
\newcommand{\spn}{\mathrm{span}}
\newcommand{\Toep}{\mathrm{Toep}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\negl}{\mathrm{negl}}
\newcommand{\T}{^{\mathsf{T}}}
\newcommand{\PK}{\mathrm{PK}}
\newcommand{\MSK}{\mathrm{MSK}}
\newcommand{\SK}{\mathrm{SK}}
\newcommand{\CT}{\mathrm{CT}}
\newcommand{\Adv}{\mathsf{Adv}}
\newcommand{\Setup}{\mathsf{Setup}}
\newcommand{\Enc}{\mathsf{Enc}}
\newcommand{\KeyGen}{\mathsf{KeyGen}}
\newcommand{\Dec}{\mathsf{Dec}}
\newcommand{\KeyGenTree}{\mathsf{KeyGenTree}}
\newcommand{\DecTree}{\mathsf{DecTree}}
\newcommand{\NC}{\mathsf{NC}}
\newcommand{\ModL}{\mathsf{Mod}_p\mathsf{L}}
\newcommand{\SXDH}{\mathsf{SXDH}}
\newcommand{\DDH}{\mathsf{DDH}}
\newcommand{\kLin}{k\text{-}\mathsf{Lin}}
\newcommand{\UZFA}{\mathsf{UZFA}}
\newcommand{\ep}{\varepsilon}
\newcommand{\abs}[1]{\lvert #1 \rvert}

\spnewtheorem{construction}{Construction}{\bfseries}{\itshape}
\title{Adaptive KP-ABE for Span Programs from SXDH}
\titlerunning{Adaptive KP-ABE for Span Programs from SXDH}
\hypersetup{pdftitle={Adaptive KP-ABE for Span Programs from SXDH},pdfauthor={Tianpei Lu, Cong Wang}}

\author{Tianpei Lu\inst{1,2} \and
Cong Wang\inst{2}}
\authorrunning{T. Lu et al.}
\institute{Zhejiang University, Hangzhou, China, \\
\email{lutianpei@zju.edu.cn}
\and
City University of Hong Kong, Hong Kong SAR, China, \\\email{congwang@cityu.edu.hk}\\
}

\begin{document}
\maketitle

\begin{abstract}
We construct adaptively secure key-policy attribute-based encryption (KP-ABE) for multi-use span programs over odd prime fields under the symmetric external Diffie--Hellman (SXDH) assumption. For $n$ attributes and an $m$-row policy with $d=O(n)$ columns after reduction, the public key and ciphertext each contain $O(n)$ group elements and the secret key contains $O(m)$.

Our construction uses a random Toeplitz projection of the active rows over $\F_p$. It never accepts an unauthorized input. With uniform sampling, it rejects an authorized input with probability at most $1/p$. A deterministic dual construction achieves the same sizes whenever the submatrix of columns $2$ through $d$ has left nullity $O(n)$.

For $d=n^2$ and $p>4d^7$, we prove a worst-case lower bound of $\Omega(n^4)$ key elements for universal matrix compilers in our affine model with $O(n)$ ciphertext coordinates and one-sided error $\ep\le\ep_0<1/2$. The bound concerns arbitrary matrices. A compiler for a particular policy can also exploit its literal labels. Under selective security, a bilinear construction with setup tailored to $d$ gives $O(n)$ ciphertext elements and $O(d)$ key elements for all $d\le n^2$.

\end{abstract}

\section{Introduction}
\label{sec:intro}

In key-policy attribute-based encryption (KP-ABE)~\cite{GPSW06,SW05}, a ciphertext carries an attribute vector $x\in\{0,1\}^n$ and a secret key specifies a policy $f$. The holder of the key should recover the message precisely when $f(x)=1$. A span program~\cite{KW93} represents $f$ by a matrix whose rows are labeled by literals. The input selects the active rows, and the program accepts if they span a fixed target vector.

An attribute can occur in many parts of a policy. In a span program this amounts to assigning the same literal to several rows. Thus the number of rows $m$ can far exceed the number of attributes $n$. Ideally, the public key and ciphertext should each contain $O(n)$ group elements, and a policy key should contain $O(m)$. We call these three bounds \emph{triple linearity}. We count the policy description separately, since even writing down a dense $m\times d$ matrix takes $md$ field elements.

The difficulty is to retain these bounds when the adversary chooses the challenge attributes after seeing keys. We work in the standard model under the symmetric external Diffie--Hellman assumption ($\SXDH$) in prime-order asymmetric bilinear groups. The adversary can request polynomially many keys before and after the challenge, provided that each queried policy rejects the challenge attributes. The proof requires neither random oracles nor $q$-type assumptions.

\paragraph{Prior work.}
Dual-system encryption~\cite{Waters09,LW10,CW13} and predicate encodings~\cite{Wee14,CGW15} give adaptively secure schemes with linear ciphertext and key sizes for one-use monotone span programs. One way to handle repeated literals is to duplicate the attribute universe. For example, supporting $b$ occurrences with FAME~\cite{AC17} increases the ciphertext cost by a factor of order $b$. FAME uses a variant of DLIN in the random-oracle model.

For multi-use span programs under $\SXDH$, Kowalczyk et al.~\cite{KLMM} give an adaptive scheme in which the secret key contains $(3d+6)m+6$ source-group elements. Its public key has a term quadratic in $d$. Even for $d=n$, this leaves a factor of order $n$ between the secret-key size and the row count. Other constructions address different policy classes. Kowalczyk and Wee~\cite{KW19} obtain compact keys for logarithmic-depth formulas. The constructions of Lin and Luo~\cite{LL20EC,LL20AC} for algebraic branching programs (ABPs) incur a factor of $n$ in the key size. Tomida and Wee~\cite{TW26} achieve sublinear ciphertexts for span programs with selective security. Their adaptive result applies to broadcast encryption.

\subsection{From a span program to a policy key}

Our construction separates two costs that depend on the policy. The ciphertext reserves $H_*$ coordinates, called \emph{roots}, at setup. Each branch of a compiled policy uses $h\le H_*$ of these coordinates and $D$ additional vertices. Its secret key contains $4D+2h+2$ elements of $G_2$. Increasing $D$ leaves every ciphertext unchanged. We can thus ask which span programs admit a representation with $H_*=O(n)$ and $O(m)$ key elements across all branches.

\paragraph{Folding the key.}
A branch describes an affine system whose first $h$ coordinates are free. Once decryption fixes these coordinates, it solves for the rest in block order. The key generator combines all contributions to a coordinate into a single row of a two-column matrix. Decryption then groups the terms by attribute before pairing. It uses $2n+4$ scalar pairings for one branch, independent of the size of the policy. Theorem~\ref{thm:main1} proves adaptive security for this construction, \textsf{FoldVecBlock-K}. For an affine directed acyclic graph with one root and a single variable group, a reverse traversal computes the same key as direct expansion in $O(N+E)$ field operations for $N$ nodes and $E$ edges. Corollary~\ref{cor:parttree} extends the construction to trees of conjunctions and disjunctions.

\paragraph{Two ways to use the roots.}
Write $\mu\le m$ for the number of rows left after replacing the rows for each literal by a basis. For an input $x$, zero out the inactive rows. Multiplying this matrix on the left by a random $d\times\mu$ Toeplitz matrix leaves at most $d$ rows. Every resulting row belongs to the original active span, so the projection can never make a rejecting input accept. On an accepting input it loses the target with probability at most $1/p$ under uniform sampling. This gives a policy key with at most $4\mu+2d+2$ elements of $G_2$ whenever $d\le H_*$.

There is a second way to write the same membership test. Any linear combination producing the target $e_1\T$ must annihilate columns $2$ through $d$. We can therefore express its coefficients in a basis of the left kernel of these columns. If that kernel has dimension $\rho\le H_*$, the resulting test fits in the ciphertext and is deterministic. When both $d$ and $\rho$ exceed $H_*$, we partition the possible ranks into intervals and reuse a pair of Toeplitz matrices across intervals. Theorem~\ref{thm:main2} gives the resulting bounds. Table~\ref{tab:main-results} lists the regimes in which the three size bounds hold.

\begin{table}[!htb]
\centering
\caption{Linear-size regimes for a reduced span program with $d\le\mu\le m$. We use $H_*=n$ for adaptive security and $H_1=H_2=\lceil\sqrt d\rceil$ for selective security. Error denotes the probability of rejecting an authorized input with uniform field sampling.}
\label{tab:main-results}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Construction & Sufficient condition & Error & Security \\
\midrule
Toeplitz $L'$ & $d\le n$ & $\le 1/p$ & Adaptive \\
Dual $Z$ & $\rho\le n$ & $0$ & Adaptive \\
Forward \textsf{Aff-S} & $d>n$, $d^4=O(nm)$ & $<2/(p-1)$ & Adaptive \\
Dual \textsf{Aff-S} & $\rho>n$, $\rho^4+\mu\rho=O(nm)$ & $<2/(p-1)$ & Adaptive \\
\midrule
\textsf{FoldBiRoot-K} & $d\le n^2$ & $\le 1/p$ & Selective \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{What limits the key size?}

Consider the case $m=n^3$, $d=n^2$, and $H_*=n$. The forward interval construction gives an upper bound of $(1/12+o(1))n^7$ non-root vertices. Could a more economical representation reduce this to $O(m)$? The answer depends on what information the compiler can use.

A universal matrix compiler must test whether the target lies in the row space of \emph{any} $d\times d$ matrix. For each random tape the same affine systems must work on every matrix. With no false acceptances and miss probability $\ep\le\ep_0<1/2$, Theorem~\ref{thm:main3} gives a worst-case lower bound of
\[
 (1-2\ep)\frac{d(d+1)(d+2)}{3H_*(H_*+1)}
\]
non-root vertices when $p>4d^7$. At the above parameters the bound is $\Omega(n^4)$. The proof relates the ranks on which a branch succeeds to the degrees of its minors.

A compiler that knows the literal labels can exploit which rows are active together. For guarded lookup among $N\times N$ tables, our one-root system uses $3N$ vertices and agrees with the span program even on invalid selectors. Restricting each triangular row to one variable gives a worst-case lower bound of $\Omega(\sqrt n\,d)$ for this family under the conditions of Theorem~\ref{thm:main3}(3).

\paragraph{Selective security.}
If the adversary fixes the challenge vector before setup, the construction in Section~\ref{sec:thm4} indexes roots by pairs. With $n$ choices per index, it supports $d\le n^2$ using $4d+2n+2$ key elements. All key queries remain adaptive. Theorem~\ref{thm:main4} explains why the linear shifts of the adaptive proof have limited scope here.

\paragraph{Comparison.}
Table~\ref{tab:prior-work} uses $n$ active literals out of $2n$, encoded sparsely when possible. We write $m_{\mathrm{share}}$ for the number of formula shares and $m_{\mathrm{garb}}=O(W)$ for the garbling size of an ABP of size $W$. Appendix~\ref{app:klmm} compares Toeplitz $L'$ with KLMM~\cite{KLMM}.

\begin{table}[!htb]
\centering
\caption{Source-group elements and ideal miss probabilities for pairing-based KP-ABE. The counts exclude the policy and compiler randomness. No scheme admits false acceptance.}
\label{tab:prior-work}
\footnotesize
\setlength{\tabcolsep}{2.6pt}
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
Scheme & Policies & Ciphertext & Secret key & Miss \\
\midrule
\multicolumn{5}{@{}l}{\emph{Adaptive security}}\\
CGW~\cite{CGW15} & One-use MSP & $(k+1)(n+1)$ & $O(km)$ & $0$ \\
FAME~\cite{AC17} & One-use MSP & $3n+3$ & $3m+3$ & $0$ \\
KLMM~\cite{KLMM} & Multi-use MSP & $3n+3d+9$ & $(3d+6)m+6$ & $0$ \\
KW~\cite{KW19} & Formulas & $O(kn)$ & $O(km_{\mathrm{share}})$ & $0$ \\
LL~\cite{LL20EC} & ABPs & $O(kn)$ & $O(k^2nW)$ & $0$ \\
LL~\cite{LL20AC} & ABPs & $2k+3$ & $((k+1)(n+2)+1)m_{\mathrm{garb}}$ & $0$ \\
\addlinespace[2pt]
Toeplitz $L'$ & $d\le H_*$ & $2n+2d+2$ & $4q+2d+2$ & $\le 1/p$ \\
Dual $Z$ & $\rho\le H_*$ & $2n+2\rho+2$ & $4\mu+2\rho+2$ & $0$ \\
\textsf{Aff-S} & Table~\ref{tab:main-results} & $4n+2$ & $O(m)$ & $<2/(p-1)$ \\
\midrule
\multicolumn{5}{@{}l}{\emph{Selective security}}\\
GPSW~\cite{GPSW06} & Trees & $n$ & $m$ & $0$ \\
TW~\cite{TW26} & Span programs & $O(\sqrt n)$ & $O(\sqrt n\,|f|)$ & $0$ \\
Bilinear roots & $d\le n^2$ & $2n+2r+2$ & $4d+2r+2$ & $\le 1/p$ \\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}\footnotesize
MSP denotes a monotone span program. We count ciphertext elements in $G_1$ and key elements in $G_2$. GPSW uses DBDH for monotone trees over a bounded universe. KW supports logarithmic-depth formulas. CGW, KW, LL and TW use $\kLin$, and KLMM and our schemes use $\SXDH$. FAME uses a DLIN variant in the random-oracle model. With $b$ copies per attribute, FAME uses $3bn+3$ ciphertext elements and $m$ counts rows after duplication.

For Toeplitz $L'$ and Dual $Z$ we set $H_*=d$ and $H_*=\rho$, respectively, with $q\le\mu$ gates in $L'$. A shared setup uses $2n+2H_*+2$ ciphertext elements. For \textsf{FoldBiRoot-K}, $r=\lceil\sqrt d\rceil$.
\end{minipage}
\end{table}

\section{Preliminaries}
\label{sec:prelims}

\subsection{Bilinear groups and notation}
For $m\in\N$, write $[m]:=\{1,\dots,m\}$ and $[0,m):=\{0,\dots,m-1\}$.
We use column vectors and write $e_i$ for the $i$-th standard basis vector. Root indices start at $0$, whereas the target of a span program is $e_1=(1,0,\dots,0)\T$ in one-based coordinates.
For a matrix $M\in\F_p^{m\times d}$, $\Row(M)$ and $\Col(M)$ denote its row and column spaces.
We denote the set of $r\times c$ Toeplitz matrices over $\F_p$ by $\Toep(r,c)$, parameterized by $r+c-1$ field elements $t_0,\dots,t_{r+c-2}$ via $T_{i,j}=t_{j-i+r-1}$.

An asymmetric prime-order bilinear group generator $\mathcal{G}_{\mathrm{bg}}(1^\lambda)$ outputs $\mathcal{G}=(p,G_1,G_2,G_T,e,g_1,g_2)$ with odd prime $p>2^\lambda$, cyclic groups $G_1,G_2,G_T$ of order $p$, generators $g_1\in G_1, g_2\in G_2$, and non-degenerate efficiently computable pairing $e:G_1\times G_2\to G_T$ (written multiplicatively in $G_T$).
We use implicit bracket notation: $[a]_1 := g_1^a$, $[b]_2 := g_2^b$, $[c]_T := e(g_1,g_2)^c$, extended componentwise to vectors and matrices, so that $e([u]_1,[v]_2)=[u\T v]_T$ denotes the product $\prod_i e([u_i]_1,[v_i]_2)$.
We write $\mathcal{E}_{\mathrm{gen}}$ for the event that $\mathcal{G}_{\mathrm{bg}}(1^\lambda)$ outputs a valid prime-order group description with odd prime $p>2^\lambda$ (assumed to hold with probability $1$ or $1-\negl(\lambda)$), and define $\nu(\lambda):=\E[1/p \mid \mathcal{E}_{\mathrm{gen}}]$.
Whenever we bound a bad event whose probability for a fixed group $\mathcal{G}$ is at most $c/p$, we condition first on $\mathcal{G}$ and then take expectation over $\mathcal{E}_{\mathrm{gen}}$ to obtain $c\nu(\lambda)$.

The $\SXDH$ assumption asserts that $\DDH$ holds simultaneously in $G_1$ and $G_2$: for $b\in\{1,2\}$, $\ep_b(\lambda,T)$ bounds the distinguishing advantage of any $T$-time adversary between $([A]_b, [sA]_b)$ and $([A]_b, [c]_b)$ where $A=(1,\sigma)\T$ with $\sigma,s\gets\F_p$ and $c\gets\F_p^2$.

\subsection{Sampling and coordinates}

\begin{lemma}[Sampling modulo $p$]
\label{lem:sampling}
Let $p\ge 3$ be an odd prime with bit-length $\ell_p=\lceil\log_2 p\rceil$, and let $\kappa=\poly(\lambda)\ge\lambda\ge 4$.
Sampling $r\gets\{0,1\}^{\ell_p+2\kappa}$ uniformly and outputting $r\bmod p$ yields total variation distance from the uniform distribution $U(\F_p)$ equal to
\[
\TV(r\bmod p,\, U(\F_p)) = \frac{t(p-t)}{p M} \le \frac{p}{4M} < \frac{1}{4}2^{-2\kappa},
\]
where $M:=2^{\ell_p+2\kappa}=qp+t$ with $0\le t<p$.
For an experiment with at most $C_{\mathrm{draws}}$ field draws, the distance between the finite and ideal experiments is at most $\rho_*(\lambda):=C_{\mathrm{draws}}\cdot\frac{1}{4}2^{-2\kappa}$.
\end{lemma}
\begin{proof}
Each residue in $\{0,\dots,t-1\}$ occurs $q+1$ times (probability $(q+1)/M$) and each residue in $\{t,\dots,p-1\}$ occurs $q$ times (probability $q/M$).
Hence
\[
\TV = \frac{1}{2}\left(t\left(\frac{q+1}{M}-\frac{1}{p}\right) + (p-t)\left(\frac{1}{p}-\frac{q}{M}\right)\right) = \frac{t(p-t)}{pM}.
\]
The bound follows from $t(p-t)\le p^2/4$ and $M>p\cdot 2^{2\kappa}$. Coupling the draws one at a time and taking a union bound gives the claim for an entire experiment.
\qed
\end{proof}

\paragraph{Sampling convention.}
We call rejection of an authorized input a \emph{miss}. Unless stated otherwise, miss probabilities assume independent uniform draws from $\F_p$ for the compiler tape. With $C_{\mathrm{comp}}$ finite-tape draws, Lemma~\ref{lem:sampling} increases each upper bound by at most $\frac14 C_{\mathrm{comp}}2^{-2\kappa}$.

\begin{lemma}[A basis for every slope]
\label{lem:basis}
For any odd prime $p$ and any $\sigma_A\in\F_p$, set $A=(1,\sigma_A)\T$ and $U=(-\sigma_A,1)\T$.
Then $A\T U=0$ and $\det[e_1\mid U]=1\ne 0$ for every $\sigma_A\in\F_p$ (including degenerate roots $\sigma_A^2\equiv -1\pmod p$ where $A\T A=0$).
Every vector $w=(w_1,w_2)\T\in\F_p^2$ decomposes uniquely as $w=(w_1+\sigma_A w_2)e_1 + w_2 U$, and $A\T w = w_1+\sigma_A w_2$.
Similarly, for any $\sigma_H,\sigma_0\in\F_p$, setting $H=(1,\sigma_H)\T, V=(-\sigma_H,1)\T, H_0=(1,\sigma_0)\T, V_0=(-\sigma_0,1)\T$ yields $V\T H=0$, $V_0\T H_0=0$, and $\det[e_1\mid V]=\det[e_1\mid V_0]=1$.
\end{lemma}
\begin{proof}
Direct expansion gives $A\T U = -\sigma_A+\sigma_A=0$, $\det\bigl(\begin{smallmatrix}1&-\sigma_A\\0&1\end{smallmatrix}\bigr)=1$, and $(w_1+\sigma_A w_2)\binom{1}{0}+w_2\binom{-\sigma_A}{1}=\binom{w_1}{w_2}$.
\qed
\end{proof}

\subsection{Span programs and affine systems}

A span program~\cite{KW93} on $n$ Boolean variables consists of a matrix $M\in\F_p^{m\times d}$ and a labeling $\rho_{\mathrm{lab}}:[m]\to[n]\times\{0,1\}$. Row $i$ with label $(j,b)$ is active when $x_j=b$. Write $M[x]$ for the submatrix of active rows. The program $\mathcal P=(M,\rho_{\mathrm{lab}})$ accepts $x$ if and only if $e_1\T\in\Row(M[x])$.

Rows with a common label are always active or inactive together. Replacing each such set by a basis preserves acceptance and yields a matrix $M_{\mathrm{red}}\in\F_p^{\mu\times d}$ with $\mu\le\min(m,2nd)$. We can also delete dependent columns among columns $2,\ldots,d$ without changing the target test or adding gates. This gives $d\le\mu+1$. If $e_1\T\in\Row(M_{\mathrm{red}})$, then $d\le\mu$. Otherwise the program rejects every input.

Let $\ell_i(x)$ be the indicator that row $i$ is active. We use the fixed-size matrix
\[
A_{\mathrm{red}}(x) := \diag(\ell_1(x),\dots,\ell_\mu(x))\, M_{\mathrm{red}} \in \F_p^{\mu\times d},
\]
which has the same row space as $M_{\mathrm{red}}[x]$.

A compiler represents this membership test by one or more affine systems. Within each system the root coordinates determine the remaining coordinates by block substitution. The group restriction below assigns different variable groups to the rows of each diagonal block.

\begin{definition}[Group-distinct block affine system]
\label{def:fvb-system}
Fix $n\in\N$, odd prime $p$, root capacity $H_*$, and a setup-fixed variable-group partition $\gamma_{\mathrm{var}}:[n]\to[g_{\mathrm{grp}}]$.
A \emph{group-distinct block affine system} $\mathcal{S}=(h,W,s,\{\mathcal{B}_m\}_{m=1}^{M_{\mathrm{blk}}},Y,\gamma_{\mathrm{row}})$ has the following components.
\begin{itemize}
    \item $h\in[H_*]$ root coordinates $\{0,\dots,h-1\}$, total vertex count $W\ge h$, and $s\ge 0$ residual output columns,
    \item an ordered partition of the non-root coordinates $\{h,\dots,W-1\}$ into $M_{\mathrm{blk}}\ge 0$ contiguous blocks $\mathcal{B}_m=\{r_m,\dots,r_m+G_m-1\}$ of widths $G_m\in[g_{\mathrm{grp}}]$,
    \item a row-group map $\gamma_{\mathrm{row}}:\{h,\dots,W-1\}\to[g_{\mathrm{grp}}]$ such that within every block $\mathcal{B}_m$, the row groups $\{\gamma_{\mathrm{row}}(r): r\in\mathcal{B}_m\}$ are \emph{pairwise distinct},
    \item for each row $r\in\mathcal{B}_m$, an affine row vector
    \[
    m_r(x)=m_{r,0}+\sum_{j:\,\gamma_{\mathrm{var}}(j)=\gamma_{\mathrm{row}}(r)} x_j m_{r,j}\in\F_p^{1\times W}
    \]
    supported only on coordinates $\{0,\dots,r_m+G_m-1\}$ (block-lower-triangular) such that the $G_m\times G_m$ diagonal block $M_{\mathcal{B}_m}(x)\in\F_p^{G_m\times G_m}$ satisfies $\det M_{\mathcal{B}_m}(x)\ne 0$ for every $x\in\{0,1\}^n$,
    \item an output matrix $Y=[y_0\mid y_1\mid\dots\mid y_s]\in\F_p^{W\times(s+1)}$.
\end{itemize}
Let $M_{\mathcal{S}}(x)\in\F_p^{W\times W}$ have first $h$ rows $[I_h\mid 0]$ and remaining rows $m_r(x)$ ($r=h,\dots,W-1$).
Since $M_{\mathcal{S}}(x)$ is block-lower-triangular with invertible diagonal blocks, $M_{\mathcal{S}}(x)\in\GL_W(\F_p)$ for all $x\in\{0,1\}^n$.
Define $T_{\mathcal{S}}(x):=M_{\mathcal{S}}(x)^{-1}\binom{I_h}{0}\in\F_p^{W\times h}$ and $V_{\mathcal{S}}(x):=T_{\mathcal{S}}(x)\T Y\in\F_p^{h\times(s+1)}$.
The system $\mathcal{S}$ \emph{accepts} $x$ iff there exists $v\in\F_p^h$ such that $v\T V_{\mathcal{S}}(x) = e_1\T = (1,0,\dots,0)$ (equivalently, setting $w:=T_{\mathcal{S}}(x)v\in\F_p^W$, $w\T Y = e_1\T$ and $m_r(x)w=0$ for all $r\ge h$).
Conversely, $\mathcal{S}$ \emph{rejects} $x$ iff there exists a rejection witness $w^*=(1,w_1^*,\dots,w_s^*)\T\in\F_p^{s+1}$ such that $V_{\mathcal{S}}(x)w^*=0$ (i.e., $T_{\mathcal{S}}(x)\T(Y w^*)=0$).
\end{definition}

\begin{definition}[Canonical rejection and empty slots]
\label{def:canon-rej}
The canonical rejecting system $\mathcal{S}_{\mathrm{rej}}:=(h=1,W=1,s=0,M_{\mathrm{blk}}=0,Y=(0))$ has $V_{\mathcal{S}_{\mathrm{rej}}}(x)=(0)$ and witness $w^*=(1)$ for every input.
In the security experiment, missing queries and queries that fail the syntax check contribute only identity transitions. A valid branch with $M_{\mathrm{blk}}=0$ has $W=h\ge 1$ and receives a real key. Only the root transition $E_0$ applies. A predicate that happens to reject every input goes through the usual compiler and reduction, so neither algorithm needs to decide semantic emptiness.
\end{definition}

\begin{definition}[Compiler requirements ($\UZFA$)]
\label{def:uzfa}
A randomized compiler $\mathrm{Comp}$ for a predicate family $\mathcal{F}$ with fixed setup parameters $(n,H_*,g_{\mathrm{grp}},\gamma_{\mathrm{var}})$ satisfies $\UZFA(\ep_{\mathrm{comp}})$ if the following conditions hold.
\begin{itemize}
    \item[\textbf{(A1)}] \emph{Efficiency.} Syntax membership $f\in\mathcal{F}$, original-predicate evaluation $f(x)\in\{0,1\}$, and compilation $\mathrm{Comp}(1^\lambda,p,f;\omega)\to\{\mathcal{S}_\beta\}_{\beta=1}^{B}$ run in $\poly(\lambda,|f|)$ time. If $B=0$, the compiler outputs the single canonical rejecting branch $\{\mathcal{S}_{\mathrm{rej}}\}$.
    \item[\textbf{(A2)}] \emph{Validity.} Every output branch $\mathcal{S}_\beta$ is a valid system in the sense of Definition~\ref{def:fvb-system} compatible with the setup-fixed partition $\gamma_{\mathrm{var}}$, with $h_\beta\le H_*$ and within-block pairwise distinct row groups $\gamma_{\mathrm{row}}(r)$.
    \item[\textbf{(A3)}] \emph{No false acceptance.} For every $f\in\mathcal{F}$, every $x\in\{0,1\}^n$ with $f(x)=0$, every compiler tape $\omega$, and every branch $\mathcal{S}_\beta\in\mathrm{Comp}(1^\lambda,p,f;\omega)$, $\mathcal{S}_\beta$ rejects $x$.
    \item[\textbf{(A4)}] \emph{Completeness.} For every $f\in\mathcal{F}$ and every $x\in\{0,1\}^n$ with $f(x)=1$, $\Prb_\omega[\exists\beta\in[B]: \mathcal{S}_\beta\text{ accepts }x]\ge 1-\ep_{\mathrm{comp}}$.
\end{itemize}
\end{definition}

\begin{remark}[Certifying invertibility]
\label{rem:rat-recognition}
Axiom~(A1) requires an efficient syntax check. The scalar blocks in our span program compilers have nonzero constant diagonal entries, so this check is immediate. The same holds for ABPs, \textsf{DAG-Adjoint}, \textsf{LUT-Fold-K} and the normal form in Theorem~\ref{thm:main3}(3). Other admissible examples include constant invertible blocks, triangular blocks with nonzero constant diagonal, and blocks whose invertibility has a polynomial-time checkable certificate. If a block depends on $O(\log\lambda)$ bits, one can test all assignments.

For an arbitrary matrix pencil of width $G_m\ge2$, checking invertibility on the entire Boolean cube may be intractable. In the expressiveness statement of Corollary~\ref{cor:parttree}(3), we therefore treat invertibility as a promise for unrestricted rational blocks.
\end{remark}

\section{Adaptive KP-ABE from Affine Systems}
\label{sec:thm1}

\subsection{Folding the policy key}

The ciphertext contains one pair of source-group elements per attribute and per root, along with a common pair and the masked message. The key contains a row of $\widehat K$ for each vertex. We write $[C_j]_1$ for the pair indexed by attribute $j$ and $C_{\mathrm{msg}}$ for the masked message.

\begin{construction}[\textsf{FoldVecBlock-K}$(H_*,g_{\mathrm{grp}})$]
\label{con:fvb}
Fix attribute length $n$, root capacity $H_*$, and variable-group partition $\gamma_{\mathrm{var}}:[n]\to[g_{\mathrm{grp}}]$.
\begin{itemize}
    \item $\Setup(1^\lambda,1^n,1^{H_*},\gamma_{\mathrm{var}})$. Generate the group description $\mathcal{G}\gets\mathcal{G}_{\mathrm{bg}}(1^\lambda)$. Use finite-tape sampling to draw $\sigma_A,\sigma_H,\sigma_0\gets\F_p$, forming $A=(1,\sigma_A)\T$, $H=(1,\sigma_H)\T$, $H_0=(1,\sigma_0)\T$.
    Sample $k\gets\F_p^2$, slope matrices $W_{0,g}\gets\F_p^{2\times 2}$ ($g\in[g_{\mathrm{grp}}]$), attribute matrices $W_j\gets\F_p^{2\times 2}$ ($j\in[n]$), and root matrices $D_a\gets\F_p^{2\times 2}$ ($a\in[0,H_*)$).
    Output
    \[
    \PK = \Big([A]_1,\ \{[W_{0,g}\T A]_1\}_{g\in[g_{\mathrm{grp}}]},\ \{[W_j\T A]_1\}_{j\in[n]},\ \{[D_a\T A]_1\}_{a\in[0,H_*)},\ [A\T k]_T\Big)
    \]
    and $\MSK=(\sigma_A,\sigma_H,\sigma_0,k,\{W_{0,g}\},\{W_j\},\{D_a\})$.
    The public key has size $|\PK|=(2n+2H_*+2g_{\mathrm{grp}}+2)\,G_1+G_T$.

    \item $\Enc(\PK, x\in\{0,1\}^n, \mathcal{M}\in G_T)$: Sample $s\gets\F_p$, set $c=sA$, and output
    \[
    \CT = \Big(x,\, [c]_1,\, \{[(W_j + x_j W_{0,\gamma_{\mathrm{var}}(j)})\T c]_1\}_{j\in[n]},\, \{[D_a\T c]_1\}_{a\in[0,H_*)},\, \mathcal{M}\cdot[c\T k]_T\Big).
    \]
    Its size $|\CT|=(2n+2H_*+2)\,G_1+G_T$ is independent of the block widths and the number of variable groups.

    \item $\KeyGen(\MSK, \mathcal{S})$ (per compiled branch $\mathcal{S}$ of Definition~\ref{def:fvb-system}):
    Sample $r_{\mathrm{root}}\gets\F_p$, $r_h,\dots,r_{W-1}\gets\F_p$, and residual vectors $\zeta_1,\dots,\zeta_s\gets\F_p^2$.
    Set $L_{\mathrm{root}}:=r_{\mathrm{root}}H_0\in\F_p^2$ and $L_r:=r_r H\in\F_p^2$ ($r\in\{h,\dots,W-1\}$).
    Compute the folded key matrix $\widehat{K}\in\F_p^{W\times 2}$:
    \begin{equation}
    \label{eq:folded-key}
    \begin{aligned}
    \widehat{K} &= y_0 k\T + \sum_{\tau=1}^s y_\tau \zeta_\tau\T + \sum_{a=0}^{h-1} e_a(D_a L_{\mathrm{root}})\T \\
    &\quad + \sum_{r=h}^{W-1}\!\Big(-m_{r,0}\T(W_{0,\gamma_{\mathrm{row}}(r)} L_r)\T + \sum_{j:\gamma_{\mathrm{var}}(j)=\gamma_{\mathrm{row}}(r)} m_{r,j}\T(W_j L_r)\T\Big).
    \end{aligned}
    \end{equation}
    Output $\SK_{\mathcal{S}} = (\mathcal{S}_{\mathrm{desc}},\ [\widehat{K}]_2,\ [L_{\mathrm{root}}]_2,\ \{[L_r]_2\}_{r=h}^{W-1})$.
    The key contains $(2W+2+2(W-h))\,G_2=(4W-2h+2)\,G_2$ per branch, or $4W$ group elements for $h=1$. Section~\ref{sec:discussion} accounts for the descriptor $\mathcal{S}_{\mathrm{desc}}$ separately.

    \item $\Dec(\SK_{\mathcal{S}}, \CT)$: Given $x$, evaluate $T_{\mathcal{S}}(x)$ and check whether $v\in\F_p^h$ exists with $v\T V_{\mathcal{S}}(x)=e_1\T$. If not, output $\bot$.
    Otherwise set $w:=T_{\mathcal{S}}(x)v\in\F_p^W$, compute $[K_*]_2 := [w\T \widehat{K}]_2\in G_2^2$, $[C_{0,v}]_1 := [\sum_{a=0}^{h-1} v_a D_a\T c]_1\in G_1^2$, and for each $j\in[n]$ aggregate $[L_{\mathrm{agg},j}]_2 := [\sum_{r\ge h:\,\gamma_{\mathrm{row}}(r)=\gamma_{\mathrm{var}}(j)} (m_{r,j} w) L_r]_2\in G_2^2$.
    Output
    \[
    \mathcal{M}' = C_{\mathrm{msg}} \cdot e([c]_1,[K_*]_2)^{-1} \cdot e([C_{0,v}]_1,[L_{\mathrm{root}}]_2) \cdot \prod_{j=1}^n e([C_j]_1,[L_{\mathrm{agg},j}]_2).
    \]
    A single branch uses $2n+4$ scalar pairings. For a tree the bound is $2n+2H_*+2$ (Corollary~\ref{cor:parttree}).
\end{itemize}
\end{construction}

\paragraph{Correctness.}
For $w=T_{\mathcal{S}}(x)v$, the first $h$ coordinates satisfy $w_a=v_a$, and $w\T Y=v\T V_{\mathcal{S}}(x)=e_1\T$. The first identity determines the root terms. The second cancels every residual mask $\zeta_\tau$. For $r\ge h$ we also have $m_{r,0}w=-\sum_j x_j(m_{r,j}w)$, since $m_r(x)w=0$. Applying these identities to Eq.~\eqref{eq:folded-key} gives
\begin{align*}
c\T (w\T\widehat{K})\T &= c\T k + \sum_{a=0}^{h-1} v_a c\T D_a L_{\mathrm{root}} \\
&\quad + \sum_{r=h}^{W-1}\!\Big(-(m_{r,0}w)c\T W_{0,\gamma_{\mathrm{row}}(r)}L_r + \sum_j (m_{r,j}w)c\T W_j L_r\Big) \\
&= c\T k + C_{0,v}\T L_{\mathrm{root}} + \sum_{r=h}^{W-1}\sum_j (m_{r,j}w) c\T (W_j + x_j W_{0,\gamma_{\mathrm{var}}(j)}) L_r \\
&= c\T k + C_{0,v}\T L_{\mathrm{root}} + \sum_{j=1}^n C_j\T L_{\mathrm{agg},j},
\end{align*}
so the pairings cancel all terms except the message in $G_T$. If one introduces free masks $Z_{r,0},Z_{r,j}\in\F_p^2$ in the unfolded representation, they cancel when the rows are combined. For fixed randomness this gives exactly Eq.~\eqref{eq:folded-key}.

\subsection{Linear-time key generation for affine DAGs}

Direct expansion of a graph can produce dense coefficient vectors even when each node has few incident edges. We first describe the expansion, then show how to compute its contribution to the key by traversing the edges in reverse order.

Consider a single-slope ($g_{\mathrm{grp}}=1, W_0:=W_{0,1}$), single-root ($h=1$) affine DAG $G=(\{0,\dots,N-1\},\mathcal{E})$ in topological order with source $0=\mathsf{SRC}$, sink $N-1=\mathsf{SNK}$, and edges $e=(u\to v,\mathsf{kind},w_e)$ where $\mathsf{kind}\in\{\mathsf{const}\}\cup([n]\times\{0,1\})$ and $w_e\in\F_p$.
Index the distinct pairs $(v,j)$ for which $v\ge1$ has an incoming edge labeled by a literal of variable $j$. Use topological order, writing $r=1+i(v,j)\in[D]$ and $(v_r,j_r)=(v,j)$. The expanded system has $W=1+D$ vertices.

The source has coefficient vector $v_0=e_0\T$. At node $v$, the coefficient of each incoming variable $j$ is
\[
 B_{v,j}=\sum_{(u\to v,(j,1),w_e)}w_e v_u-
          \sum_{(u\to v,(j,0),w_e)}w_e v_u\in\F_p^{1\times W}.
\]
Only coordinates below $r$ occur in this row. Set $m_r(x)=e_r\T-x_j B_{v,j}$. The constant part includes the contributions of the negative literals, giving
\[
 v_v=\sum_{(u\to v,\mathsf{const}\text{ or }(j,0),w_e)} w_e v_u+
       \sum_j e_{1+i(v,j)}\T.
\]
Substituting $y_0=v_{\mathsf{SNK}}\T$, $m_{r,0}=e_r\T$ and $m_{r,j_r}=-B_{v_r,j_r}$ into Eq.~\eqref{eq:folded-key} gives
\begin{equation}
\label{eq:dag-exact}
\widehat{K} = y_0 k\T + e_0(D_0 L_{\mathrm{root}})\T + \sum_{r=1}^D \Big(-e_r(W_0 L_r)\T - B_{v_r,j_r}\T(W_{j_r} L_r)\T\Big).
\end{equation}

\begin{construction}[\textsf{DAG-Adjoint}]
\label{con:dag-adjoint}
Each algorithm takes $G$ and the index map $r=1+i(v,j)\in[D]$. Key generation also takes $(L_{\mathrm{root}},\{L_r\}_{r=1}^D)$. Each algorithm uses $O(N+E)$ field operations.
\begin{enumerate}
    \item \textbf{\textsf{KeyGen-Adjoint}}. Initialize $\mathbf{m}_u\gets 0\in\F_p^{1\times 2}$ for $u<N-1$ and $\mathbf{m}_{N-1}\gets k\T$.
    Precompute $(W_0 L_r)\T$ and $(W_{j_r} L_r)\T$ for each $r\in[D]$.
    For every literal edge $e=(u\to v,(j,b),w_e)$ with $r=1+i(v,j)$, accumulate
    \[
    \mathbf{m}_u \gets \mathbf{m}_u + (-1)^b w_e (W_j L_r)\T.
    \]
    Sweep $v=N-1,N-2,\dots,1$ in reverse topological order.
    For each incoming variable $j$ of $v$ with $r=1+i(v,j)$, output row $\widehat{K}_r := \mathbf{m}_v - (W_0 L_r)\T$.
    Then for every constant edge $(u\to v,\mathsf{const},w_e)$ and every negative-literal edge $(u\to v,(j,0),w_e)$, propagate $\mathbf{m}_u \gets \mathbf{m}_u + w_e \mathbf{m}_v$.
    Finally output $\widehat{K}_0 := \mathbf{m}_0 + (D_0 L_{\mathrm{root}})\T$.
    \item \textbf{\textsf{Eval-Forward}}. Set $\mathsf{val}_0=T_0=1$. For $v=1,\dots,N-1$, sum the contributions of constant and negative-literal edges into $\mathsf{base}_v$. For each incoming variable compute
    \[
    \alpha_{v,j}=\sum_{(u\to v,(j,1))}w_e\mathsf{val}_u-\sum_{(u\to v,(j,0))}w_e\mathsf{val}_u.
    \]
    Set $T_{1+i(v,j)}=x_j\alpha_{v,j}$ and $\mathsf{val}_v=\mathsf{base}_v+\sum_j T_{1+i(v,j)}$.
    \item \textbf{\textsf{BackSub-Adjoint}}. For a rejecting input $x$, set $\mathsf{adj}_{N-1}=1$ and $\mathsf{adj}_u=0$ for $u<N-1$. Visit $v=N-1,\dots,1$ in that order, propagating $\mathsf{adj}_u\gets\mathsf{adj}_u+w_e\mathsf{adj}_v$ along each active edge. Output $\gamma_r=\mathsf{adj}_{v_r}$ for $r\in[D]$.
\end{enumerate}
\end{construction}

\subsection{Adaptive security and tree composition}

\begin{theorem}[Adaptive security and key generation]
\label{thm:main1}
Let $\mathrm{Comp}$ be any $\UZFA(\ep_{\mathrm{comp}})$ compiler (Definition~\ref{def:uzfa}) for a predicate family $\mathcal{F}$ with fixed setup parameters $(n,H_*,g_{\mathrm{grp}},\gamma_{\mathrm{var}})$.
Let $\mathcal A$ be a PPT adversary in the adaptive IND-CPA game. It makes at most $Q_{\max}^-$ pre-challenge queries and any polynomial number $Q_+$ of post-challenge queries. Each queried predicate must satisfy $f(x^\star)=0$ before compilation. For query $q$, let $B_q^{\max}$ bound the number of branches and let $M_{q,\beta}^{\max}$ bound the number of non-root blocks in branch $\beta$. Define
\begin{equation}
\label{eq:jmax}
J_{\max} := 1 + \sum_{q=1}^{Q_{\max}^-} \sum_{\beta=1}^{B_q^{\max}} \big(2M_{q,\beta}^{\max} + 1\big).
\end{equation}
The following statements hold.
\begin{enumerate}
    \item \emph{Adaptive IND-CPA security.} For \textsf{FoldVecBlock-K}$(H_*,g_{\mathrm{grp}})$ composed with $\mathrm{Comp}$, the advantage of $\mathcal A$ conditioned on $\mathcal{E}_{\mathrm{gen}}$ satisfies
    \begin{equation}
    \label{eq:thm1-adv}
    \begin{aligned}
    \Adv_{\mathcal{A}}^{\mathrm{IND\text{-}CPA}}(\lambda) &\le 2\ep_1(\lambda,T_{\mathrm{red}}) + (4J_{\max}-2)\ep_2(\lambda,T_{\mathrm{red}}) \\
    &\quad + 2J_{\max}\nu(\lambda) + (8J_{\max}+2)\rho_*(\lambda),
    \end{aligned}
    \end{equation}
    where $T_{\mathrm{red}}=T_{\mathcal{A}}+\poly(\lambda,Q_{\max}^-+Q_+)$ includes original-predicate evaluation of all queried policies (Axiom~(A1)).
    If there are no pre-challenge queries, then $J_{\max}=1$ and $\Adv_{\mathcal{A}}\le 2\ep_1+2\ep_2+2\nu+10\rho_*$.
    \item \emph{Equivalence of \textsf{DAG-Adjoint}.} For any single-slope ($g_{\mathrm{grp}}=1,h=1$) affine DAG $G$ with $N$ nodes and $E$ edges, \textsf{KeyGen-Adjoint}, \textsf{Eval-Forward}, and \textsf{BackSub-Adjoint} of Construction~\ref{con:dag-adjoint} execute in $O(N+E)$ scalar operations and produce the same folded key matrix $\widehat{K}$ of Eq.~\eqref{eq:dag-exact}, evaluation vector $T(x)$, and rejection back-substitution coefficients $\gamma$ as direct expansion.
\end{enumerate}
\end{theorem}

The proof in Appendix~\ref{app:thm1} treats pre-challenge queries one branch at a time. The reduction first randomizes the roots, then extends the random offset through successive blocks. A rejection witness permits the change of key once the offset spans the full system. After the challenge, a single change of variables handles all remaining queries. This accounts for the absence of $Q_+$ from the coefficients in Eq.~\eqref{eq:thm1-adv}.

\begin{corollary}[Tree composition (\textsf{PartTree})]
\label{cor:parttree}
Let $T$ be any rooted monotone $\land/\lor$-tree with $L$ leaves, where each leaf $\ell\in[L]$ holds a compiled group-distinct system $\mathcal{S}_\ell$ (or multi-branch set) under fixed $(n,H_*,g_{\mathrm{grp}},\gamma_{\mathrm{var}})$.
The algorithms $\KeyGenTree$ and $\DecTree$ in Appendix~\ref{app:parttree} use additive shares $k_v=\sum_i k_{v_i}$ at $\land$-gates and copy $k_v$ to every child at $\lor$-gates. They have the following properties.
\begin{enumerate}
    \item \emph{Cost and completeness.} $|\CT|=(2n+2H_*+2)\,G_1+G_T$ is unchanged, and $\DecTree$ aggregates all selected witness leaves into a single combined key vector $[K_*]_2$, root-mask vector $[L_{\mathrm{root},a}^{\mathrm{agg}}]_2$ ($a<H_*$), and variable-mask vectors $[L_{\mathrm{agg},j}]_2$ ($j\in[n]$), requiring at most $2n+2H_*+2$ scalar pairings ($2n+4$ at $H_*=1$). Multi-branch leaves are treated identically to $\lor$-nodes over their compiled branches. For any accepting input $x$ and any minimal satisfying leaf witness $S_{\mathrm{wit}}\subseteq[L]$ of the original tree, $\DecTree$ misses with probability at most $\sum_{\ell\in S_{\mathrm{wit}}}\ep_\ell$ by a union bound without assuming independence across leaves.
    \item \emph{Adaptive security.} For each pre-challenge query $q$, order the original leaves of $T_q$ by a left-to-right depth-first traversal. Let $L_q^{\max}$ bound the leaf count, $B_{q,s}^{\max}$ the number of branches at leaf $s$, and $M_{q,s,\beta}^{\max}$ the block count for branch $\beta$. Pad missing leaves, branches and blocks with identity transitions. Then \textsf{PartTree} is adaptively IND-CPA secure under $\SXDH$. Equation~\eqref{eq:thm1-adv} applies with $J_{\max}$ replaced by
    \[
    J_{\max}^{\mathrm{tree}}=1+\sum_{q=1}^{Q_{\max}^-}\sum_{s=1}^{L_q^{\max}}\sum_{\beta=1}^{B_{q,s}^{\max}}(2M_{q,s,\beta}^{\max}+1).
    \]
    One pair of $\DDH_2$ transitions handles all post-challenge queries.
    \item \emph{Expressiveness.} For primes $p(\lambda)>2^\lambda$ of bit-length $\poly(\lambda)$, polynomial-size \textsf{FoldVecBlock-K} systems capture $\NC^1/\poly$ by Spira's and Barrington's theorems~\cite{Spira71,Barrington89}. They also capture polynomial-size ABPs~\cite{MV97,ITCS24} and group-distinct rational-block networks under the promise or certification conditions of Remark~\ref{rem:rat-recognition}. Multiplication by $Q_{\mathrm{tot}}(x)=\prod_b\det M_b(x)$ reduces acceptance to linear-system feasibility. The entries are linear combinations of subdeterminants of $M_{\mathcal S}(x)$, computable with polynomial arithmetic size and depth $O(\log^2 W)$~\cite{Berkowitz84}. Thus valid polynomial-size networks lie in $\mathsf{P}/\poly$ for growing primes and in $\ModL/\poly$ for a fixed odd prime. The latter claim uses modular determinant evaluation, linear congruence feasibility and the closure $\mathsf{L}^{\ModL}=\ModL^{\ModL}=\ModL$~\cite{BDHM92,MV97,HRV00,deBeaudrap12}.
\end{enumerate}
\end{corollary}

\section{Compiling Span Programs}
\label{sec:thm2}

For a fixed root capacity $H_*$ and a single variable group, every compiler in this section gives the same public-key and ciphertext sizes,
\[
 |\PK|=(2n+2H_*+4)\,G_1+G_T,\qquad
 |\CT|=(2n+2H_*+2)\,G_1+G_T.
\]
The choice of compiler changes the number of branches and the size of the key. The forward construction uses one root per column. The dual construction uses one root per basis vector in the left kernel of the tail matrix. Its dimension is
\[
 \rho=\mu-\rk(M_{\mathrm{red},:,2:d}).
\]
For $d=1$ the tail is empty and $\rho=\mu$. For a tail of full column rank, $\rho=\mu-d+1$. Thus two programs with the same row count can favor different constructions.

If neither direct construction fits, \textsf{Aff-S} uses one branch for each interval of possible ranks. Table~\ref{tab:compilers} gives the cost of these choices and of several deterministic alternatives. Appendix~\ref{app:thm2} contains the proofs.

\begin{theorem}[Span program compilers and their error bounds]
\label{thm:main2}
Let $\mathcal{P}=(M,\rho_{\mathrm{lab}})$ be any span program over $\F_p$ ($p>2$) with literal-reduced matrix $M_{\mathrm{red}}\in\F_p^{\mu\times d}$ ($\mu\le m$) and dual row count $\rho = \mu-\rk(M_{\mathrm{red}, :, 2:d})$.
The compilers below satisfy Definition~\ref{def:uzfa} for \textsf{FoldVecBlock-K}$(H_*,1)$. In particular, they never accept a rejecting input, and Theorem~\ref{thm:main1} gives adaptive security under $\SXDH$.
\begin{enumerate}
    \item \textbf{Direct and interval constructions.}
    Fix $H_*$ at setup. If $\mu=0$ or $\rho=0$, output $\mathcal S_{\mathrm{rej}}$. Otherwise, after target-preserving column reduction, assume $d\le\mu\le m$. For $H_*=O(n)$, both direct constructions below achieve triple linearity.
    \begin{itemize}
        \item[(1a)] \emph{Toeplitz $L'$ ($d\le H_*$).}
        Draw $B\gets\Toep(d,\mu)$ using $\mu+d-1$ field elements. The projected matrix $S(x)=BA_{\mathrm{red}}(x)\in\F_p^{d\times d}$ gives one branch with $h=d$ roots and at most $q\le\mu$ non-root vertices. The key has size $(4q+2d+2)\,G_2$ and the miss probability is at most $1/p$.
        \item[(1b)] \emph{Dual $Z$ ($1\le\rho\le H_*$).}
        Let the rows of $F\in\F_p^{\rho\times\mu}$ form a basis of $\ker_{\mathrm{left}}(M_{\mathrm{red},:,2:d})$. Take $F=I_\mu$ when $d=1$. Define the $\rho\times(\mu+1)$ matrix $X_{\mathrm{dual}}(x)$ by taking $F M_{\mathrm{red},:,1}$ as column $0$ and $(1-\ell_i(x))F_{:,i}$ as column $i\in[\mu]$. Then
        \[
        e_1\T\in\Row(X_{\mathrm{dual}}(x))\iff e_1\T\in\Row(A_{\mathrm{red}}(x)).
        \]
        This deterministic test uses one branch with $h=\rho$ roots and at most $\mu$ non-root vertices. The key has size $(4\mu+2\rho+2)\,G_2$ and decryption never misses an authorized input.
        \item[(1c)] \emph{Rank intervals with shared Toeplitz matrices (\textsf{Aff-S}).}
        Divide the ranks into $B=\lceil d_{\mathrm{eff}}/H_*\rceil$ intervals $[L_b,K_b]$ of width $\ell_b\le H_*$. All branches share the same left and right Toeplitz matrices. Within an interval $[L,K]$, each step $q_{a,j}T^{(a)}(x)$ of the Berkowitz--Frobenius recurrence uses at most $K-a$ affine vertices, since one row may read all variables. The external residual $q_{0,K}H(x)$ uses at most $w-K$ further vertices. In either direction the miss probability is less than $2/(p-1)$.
        \begin{itemize}
            \item \emph{Forward construction.} For $H_*<d\le\mu$, put $d_{\mathrm{eff}}=w=d$. Sampling $B_{\mathrm{all}}\gets\Toep(d,\mu)$ and $Z_{\mathrm{all}}\gets\Toep(d-1,d-1)$ takes $\mu+3d-4=O(m)$ field elements. The vertex bound is
            \[
            D_{\mathrm{fwd}} \le \frac{d^4}{12 H_*} + O(d^3),
            \]
            which gives triple linearity when $H_*=O(n)$ and $d^4=O(H_*m)$. At $H_*=n$, $m=n^3$ and $d=n^2$, the bound becomes $D_{\mathrm{fwd}}\le(1/12+o(1))n^7$.
            \item \emph{Dual construction.} For $\rho>H_*$, put $d_{\mathrm{eff}}=\rho$ and $w=\mu+1$. Sampling $B_{\mathrm{dual}}\gets\Toep(\rho,\rho)$ and $Z_{\mathrm{dual}}\gets\Toep(\mu,\rho-1)$ takes $\mu+3\rho-3=O(m)$ field elements. The vertex bound is
            \[
            D_{\mathrm{dual}} \le \frac{\rho^4}{12 H_*} + O(\rho^3) + (\mu+1)\left\lceil\frac{\rho}{H_*}\right\rceil,
            \]
            which gives triple linearity when $H_*=O(n)$ and $\rho^4+\mu\rho=O(H_*m)$.
        \end{itemize}
    \end{itemize}

    \item \textbf{The Krylov test for a uniform matrix.}
    For a uniformly random $S\gets\F_p^{s\times s}$ ($s\ge 1$), let $\tau(S):=\min\{t\ge 1: e_1\T S^t\in\spn\{e_1\T,e_1\T S,\dots,e_1\T S^{t-1}\}\}\in[1,s]$ be the Krylov stopping time of $e_1\T$.
    Each value $t\in[1,s]$ occurs with positive probability and satisfies
    \begin{equation}
    \label{eq:krylov-law}
    \Prb_{S\gets\F_p^{s\times s}}\!\big[e_1\T\notin\spn\{e_1\T S,\dots,e_1\T S^t\} \ \big|\ \tau(S)=t\big] = \frac{1}{p}.
    \end{equation}
    Moreover, for every matrix $S\in\F_p^{s\times s}$, $e_1\T\in\spn\{e_1\T S,\dots,e_1\T S^{\tau(S)}\}$ holds if and only if the stable-image characteristic-adjugate criterion accepts $S$ (equivalently, the constant coefficient of the minimal polynomial of $S$ restricted to the cyclic subspace $W_{\tau(S)}$ is nonzero).

    \item \textbf{Complementary literal subspaces.}
    For variable $j$, let $R_j(b)$ be the span of the rows labeled $(j,b)$. Suppose that $R_j(0)\oplus R_j(1)=\F_p^{d_{\mathrm{red}}}$ for every $j\in[n]$. Then $\mu_{\mathrm{red}}=nd_{\mathrm{red}}$. Write $\Pi_j$ for the projection onto $R_j(1)$ along $R_j(0)$, and $\mathcal{A}(\Pi)$ for the algebra generated by these projections.
    Let $U_{\mathrm{comm}}:=\sum_{i,j\in[n]} \Row(\Pi_i\Pi_j - \Pi_j\Pi_i)\cdot\mathcal{A}(\Pi)$ be the two-sided ideal subspace generated by all commutators.
    Then $U_{\mathrm{comm}}\subseteq \bigcap_{x\in\{0,1\}^n}\Row(A_{\mathrm{red}}(x))$ (eliminated at $0$ gates), and on the abelian quotient $\F_p^{d_{\mathrm{red}}}/U_{\mathrm{comm}}$ of dimension $d_{\mathrm{ab}}\le d_{\mathrm{red}}$, the set of rejecting inputs has size $|\mathcal{X}_{\mathrm{rej}}|\le d_{\mathrm{ab}}\le d$ and is computable in $O(n d_{\mathrm{ab}}^3)$ time via iterative eigenspace splitting.
    Excluding each rejecting input by one clause yields a CNF with at most $d$ clauses. This gives a deterministic, error-free compilation into \textsf{FoldVecBlock-K}$(1,1)$ with $H_*=1$ and $D\le nd=O(m)$ in polynomial time.

    \item \textbf{Deterministic evaluation and a complete-graph example.}
    \begin{itemize}
        \item[(4a)] \emph{Evaluation at rank $k$.} Fix $k\in[\min(\mu,d)]$ and put $N_k=k(\mu+d-2k)+1$. For $D_\mu(u)=\diag(u^1,\dots,u^\mu)$ and $D_d(u)=\diag(u^1,\dots,u^d)$, form
        \[
        S(u)=D_d(u)A_{\mathrm{red}}(x)\T D_\mu(u)A_{\mathrm{red}}(x).
        \]
        If $p>N_k$, testing $u\in\{1,\dots,N_k\}\subseteq\F_p^*$ detects every accepting rank-$k$ input with no false acceptance. The argument uses the unique minimum-weight basis in the Cauchy--Binet expansion.
        \item[(4b)] \emph{The family $K_k^*$.} For $k\ge2$, the span program in Appendix~\ref{app:thm2} takes $(x,y,z)\in\{0,1\}^k\times\{0,1\}^k\times\{0,1\}$ and decides $(\rk\binom{x}{y}=2)\lor(z=1)$. It has $m=6k(k-1)+1$ rows and $d=4k(k-1)+1$ columns. A deterministic single-variable triangular system computes the same predicate in \textsf{FoldVecBlock-K}$(1,1)$ with $H_*=1$ and $D=5k+1$.
    \end{itemize}
\end{enumerate}
\end{theorem}

\begin{table}[!htb]
\centering
\caption{Resources for Theorem~\ref{thm:main2}. The table counts non-root vertices and field elements of compiler randomness. For the rank-$k$ test we give the number of evaluation points in place of the vertex count.}
\label{tab:compilers}
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.23}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll ll@{}}
\toprule
Method & Root requirement & Vertices or evaluations & Randomness \\
\midrule
Toeplitz $L'$ & $H_*\ge d$ & $q\le\mu$ & $\mu+d-1$ \\
Dual $Z$ & $H_*\ge\rho$ & $\le\mu$ & $0$ \\
Forward \textsf{Aff-S} & $H_*<d$ & $\le d^4/(12H_*)+O(d^3)$ & $\mu+3d-4$ \\
Dual \textsf{Aff-S} & $H_*<\rho$ & $\le \rho^4/(12H_*)+O(\rho^3)$ & $\mu+3\rho-3$ \\
 & & $\quad{}+(\mu+1)\lceil\rho/H_*\rceil$ & \\
\midrule
Complementary spaces & $1$ & $\le nd$ & $0$ \\
Rank $k$ ($p>N_k$) & --- & $k(\mu+d-2k)+1$ points & $0$ \\
Complete graph $K_k^*$ & $1$ & $5k+1$ & $0$ \\
\bottomrule
\end{tabular*}
\end{table}

\section{Limits of Matrix Compilation}
\label{sec:thm3}

The interval construction uses the active matrix only through a row-space membership test. We ask what size a compiler needs if it must perform this test on every matrix in $\F_p^{d\times d}$. In this model the compiler fixes its affine pencils before seeing the matrix.

The proof of Theorem~\ref{thm:main3}(1) assigns a cost to the ranks covered by each branch. Lemma~\ref{lem:cb-jacobi} bounds the degree of every minor in terms of the number of non-root vertices. Lemma~\ref{lem:ff-transfer} turns success on a finite set of inputs of rank $s$ into a vanishing condition on all matrices of lower rank. The dimension bound in Lemma~\ref{lem:affine-gl} then gives a lower bound on the required number of vertices.

\subsection{Degree bounds and finite-field transfer}

\begin{lemma}[Affine spaces of nonsingular matrices~\cite{dSP12,dSP13}]
\label{lem:affine-gl}
Let $\F$ be any field and let $\mathcal{B}\subseteq\F^{s\times s}$ be a linear subspace such that $\det(I_s+B)\ne 0$ for every $B\in\mathcal{B}$.
Then $\dim(\mathcal{B})\le\binom{s}{2}=\frac{s(s-1)}{2}$, with equality achieved by strictly upper-triangular matrices.
\end{lemma}

Over a finite field the hypothesis is weaker than nilpotency. For instance, over $\F_3$ the matrix $B=\bigl(\begin{smallmatrix}0&1\\2&0\end{smallmatrix}\bigr)$ satisfies $B^2=2I_2$, yet $\det(I_2+tB)$ takes the values $1,2,2$ for $t=0,1,2$. The bound holds over every field~\cite[Theorem~1]{dSP13}.

\begin{lemma}[Degrees of minors]
\label{lem:cb-jacobi}
Let $\mathcal{S}$ be a block-affine system of Definition~\ref{def:fvb-system} with $h$ roots, $W=h+D$ vertices, and affine matrix $M(A)\in\GL_W(\F_p)$ in entries of $A\in\F_p^{d\times d}$.
Set $\widetilde{M}(A):=M(A)\T$, whose first $h$ columns are constant $\binom{I_h}{0}$ and whose last $D$ columns are affine in $A$, so $V(A)=[I_h\mid 0]\widetilde{M}(A)^{-1}Y\in\F_p^{h\times(s+1)}$.
Then for every $r\in[h]$ and every $r\times r$ index pair $(I,J)$,
\[
\det\big(V(A)_{I,J}\big) = \frac{N_{I,J}(A)}{\det\widetilde{M}(A)},
\]
where both $\det\widetilde{M}(A)$ and the numerator $N_{I,J}(A)$ are polynomials of total degree at most $D=W-h$ in the entries of $A$.
\end{lemma}

\begin{lemma}[Finite-field transfer]
\label{lem:ff-transfer}
Let $d\ge 1$ and let $p>4d^7$ be an odd prime.
Suppose a fixed collection of $B$ block-affine branches $\{\mathcal{S}_\beta\}_{\beta=1}^B$ with $D_{\mathrm{tot}}:=\sum_{\beta=1}^B(W_\beta-h_\beta) < \frac{d(d+1)(d+2)}{6}$ satisfies pointwise zero false acceptance for the matrix-membership predicate $e_1\T\in\Row(A)$ on all $A\in\F_p^{d\times d}$.
For each rank $s\in[d]$, let $\mathcal{Y}_{s-1}(\overline{\F_p}):=\{A\in\overline{\F_p}^{d\times d}:\rk(A)\le s-1\}$ and $\mathcal{A}_s(\F_p):=\{A\in\F_p^{d\times d}:\rk(A)=s\land e_1\T\in\Row(A)\}$.
If $\bigcup_{\beta=1}^B\mathcal{S}_\beta$ accepts at least half of $\mathcal{A}_s(\F_p)$, then there exist an active branch $\beta_s\in[B]$, an integer $r_s\in[1,h_{\beta_s}]$, an $r_s\times r_s$ minor index pair $(I_+,J_+)$, and a rational witness $A_0\in\mathcal{A}_s(\F_p)$ such that:
\begin{enumerate}
    \item Every $r_s\times r_s$ minor numerator $N_{I,J}(A)$ of $V_{\beta_s}(A)$ vanishes identically on all of $\mathcal{Y}_{s-1}(\overline{\F_p})$ (including accepting points in $\mathcal{Y}_{s-1}$), and
    \item $N_{I_+,J_+}(A_0)\ne 0$.
\end{enumerate}
\end{lemma}

\subsection{Universal matrices and Boolean policies}

\begin{theorem}[Lower bounds and a guarded lookup construction]
\label{thm:main3}
Fix odd prime $p$ and parameters $d,H_*\ge 1$.
\begin{enumerate}
    \item \textbf{Universal matrix compilers ($p>4d^7$).}
    Consider a randomized $\UZFA(\ep)$ compiler with uniform miss probability $\ep\le\ep_0<1/2$. Each random tape $\omega$ fixes a collection of affine pencils and constant output matrices $\{(M_\beta(A),Y_\beta)\}_{\beta=1}^B$ for \textsf{FoldVecBlock-K}$(H_*,g_{\mathrm{grp}})$. The same collection tests $e_1\T\in\Row(A)$ for all $A\in\F_p^{d\times d}$ without input-dependent preprocessing.
    Then there exists a fixed tape $\omega^*$ with active branches $B\ge 1$ such that its total non-root vertex count $D_{\mathrm{tot}}=\sum_{\beta=1}^B(W_\beta-h_\beta)$, total vertex count $W_{\mathrm{tot}}=\sum_{\beta=1}^B W_\beta$, and folded key size $|\SK|=\sum_\beta(4W_\beta-2h_\beta+2)\,G_2$ satisfy:
    \begin{align}
    D_{\mathrm{tot}} &\ge (1-2\ep)\frac{d(d+1)(d+2)}{3H_*(H_*+1)}, \qquad
    W_{\mathrm{tot}} \ge 1 + D_{\mathrm{tot}}, \label{eq:thm3-dtot}\\
    |\SK| &\ge \left((1-2\ep)\frac{4d(d+1)(d+2)}{3H_*(H_*+1)} + 4\right) G_2. \label{eq:thm3-sk}
    \end{align}
    Whenever $D_{\mathrm{tot}}<\frac{d(d+1)(d+2)}{6}$, strict rank-jump packing strengthens $\sum_\beta h_\beta\ge 1$ to $\sum_\beta h_\beta\ge |S_{\mathrm{good}}|$, giving $W_{\mathrm{tot}}\ge |S_{\mathrm{good}}|+D_{\mathrm{tot}}$ and $|\SK|\ge (4D_{\mathrm{tot}}+2|S_{\mathrm{good}}|+2B)\,G_2$.
    Three cases illustrate the dependence on the root capacity.
    \begin{itemize}
        \item At $H_*=1$: $D_{\mathrm{tot}}\ge\frac{1-2\ep}{6}d(d+1)(d+2)$ (leading constant $\frac{1}{6}-o(1)$ when $\ep=o(1)$).
        \item At $H_*=n, d=n^2$: $D_{\mathrm{tot}}\ge(\frac{1-2\ep}{3}-o(1))n^4$ and $|\SK|\ge(\frac{4(1-2\ep)}{3}-o(1))n^4\,G_2$ (and for $H_*=O(n)$ with uniform $\ep\le\ep_0<1/2$, $D_{\mathrm{tot}}=\Omega((1-2\ep_0)n^4)$).
        \item \emph{Branches covering a bounded number of ranks.} If every branch covers at most $c_0$ good rank strata ($|S_\beta|\le c_0$, e.g.\ $c_0=1$ for per-rank compilation), then $D_{\mathrm{tot}}\ge(1-2\ep)\frac{d(d+1)(d+2)}{6c_0 H_*}$, which at $H_*=n, d=n^2, c_0=1$ yields $D_{\mathrm{tot}}\ge\left(\frac{1-2\ep}{6}-o(1)\right)n^5$.
    \end{itemize}

    \item \textbf{Guarded lookup tables.}
    Fix integers $a,b,t\ge 1$ with $N:=2^a$, $2^b\le p$, and $t<p$, and let $n_0=t+2a+b$ Boolean inputs encode a selector $e\in\{0,1\}^t$, row/column addresses $(u,v)\in\{0,1\}^a\times\{0,1\}^a$, and a target value $z\in\{0,1\}^b$ (representing $Z=\sum_{r=0}^{b-1}2^r z_r\in\F_p$).
    Given $t$ arbitrary lookup tables $T^{(1)},\dots,T^{(t)}\in\{0,\dots,2^b-1\}^{N\times N}$, define the guarded Boolean lookup predicate
    \[
    f_{\mathrm{LUT}}^{\mathrm{guard}}(e,u,v,z)=1 \iff \left(\sum_{j=1}^t e_j = 1\right) \ \land\ \big(T^{(j^*)}(u,v)=Z\big),
    \]
    where $j^*$ is the unique index with $e_{j^*}=1$.
    \begin{itemize}
        \item[(2a)] \emph{Span program.} There is a forward span program $\mathcal{P}_{\mathrm{LUT}}^{\mathrm{guard}}$ over $\F_p$ with $d_{\mathrm{guard}} = b + 3N - 1 + t(t-1)$ columns and $m_{\mathrm{guard}} = 2b + 2(N-1) + tN + aN + t(t-1)$ rows that computes $f_{\mathrm{LUT}}^{\mathrm{guard}}$ \emph{exactly on all $2^{n_0}$ inputs} (including all invalid selector weights $\sum_j e_j\ne 1$).
        \item[(2b)] \emph{Folded system.} The compiler \textsf{LUT-Fold-K} maps $f_{\mathrm{LUT}}^{\mathrm{guard}}$ deterministically to a single-root ($H_*=1, g_{\mathrm{grp}}=1$) \textsf{FoldVecBlock-K} system with $W=3N$ vertices ($|\SK|=12N\,G_2$), matching $\mathcal{P}_{\mathrm{LUT}}^{\mathrm{guard}}$ on all $2^{n_0}$ inputs.
    \end{itemize}
    For $p>4d_{\mathrm{guard}}^7$ and $\ep\le\ep_0<1/2$, part~(1) requires $\Omega(d_{\mathrm{guard}}^3)$ vertices at $H_*=1$ on arbitrary $d_{\mathrm{guard}}\times d_{\mathrm{guard}}$ matrices. The $3N=O(d_{\mathrm{guard}})$ construction uses the known Boolean structure of the lookup predicate. The two bounds apply to different input domains.

    \item \textbf{Triangular systems with one variable per row.}
    Fix odd prime $p\ge 5$, integer $t=\Theta(n)$ with $t < p \le 2^{O(n)}$, $b:=\lfloor\log_2 p\rfloor\ge 2$, and power of two $N=2^a=\Theta(d)$ satisfying $n^2 \le d \le 2^{O(n)}$ (so $n_0=t+2a+b=\Theta(n)$, $d_{\mathrm{guard}}=\Theta(d)$, and $m_{\mathrm{guard}}=\Theta(nd)$).
    Consider any randomized $\UZFA(\ep)$ compiler (with uniform miss $\ep\le\ep_0<1/2$) targeting general single-variable triangular systems (Definition~\ref{def:fvb-system} with $G_m=1$ where each non-root row reads at most one Boolean variable $x_{j(r)}$) over the family $\mathcal{F}_{\mathrm{LUT}}^{\mathrm{guard}}$ of all $(2^b)^{tN^2}$ guarded lookup predicates.
    By the general single-variable normal form (Lemma~\ref{lem:normal-form}, Appendix~\ref{app:thm3}), the worst-case non-root vertex count $D_{\mathrm{tot}}=\sum_\beta D_\beta$ over tables and compiler tapes must satisfy $D_{\mathrm{tot}}=\Omega(\sqrt{n}\,d)$ (at $d=n^2$: $D_{\mathrm{tot}}=\Omega(n^{5/2})$).
\end{enumerate}
\end{theorem}

\begin{remark}[Scope of the counting argument]
\label{rem:meta-barriers}
Theorem~\ref{thm:main3}(3) uses the restriction to one variable per row. In normal form, a branch with $D_\beta$ such vertices has $O(D_\beta^2)$ field coefficients. Allowing every variable in each affine row gives $\Theta(nW^2)$ coefficients in a dense representation. For $W=\Theta(d)$, this already matches the $\Theta(tN^2)=\Theta(nd^2)$ table entries in the lookup family.

An unrestricted single-root system can represent a De~Morgan formula with $S$ leaves in $O(S)$ vertices or a Boolean branching program of size $S_{\mathrm{BP}}$ in $S_{\mathrm{BP}}$ vertices. An unconditional $\omega(n^2/\log n)$ or $\omega(n^{3-o(1)})$ lower bound for an explicit Boolean family in this model would therefore imply corresponding bounds for branching programs~\cite{Nechiporuk66} or formulas~\cite{Hastad98}, respectively. Lower bounds for ABPs computing formal polynomials~\cite{CKSV20} concern equality as polynomials. Applying them here would require a reduction that preserves the lower bound when equality is required only on the Boolean cube.
\end{remark}

\section{Selective Security with Bilinear Roots}
\label{sec:thm4}

\subsection{The bilinear construction}

In the selective game the adversary declares $x^\star\in\{0,1\}^n$ before $\Setup$. It may still choose the messages and all legal key queries adaptively. This change lets us arrange $d$ root coordinates in an $H_1\times H_2$ array. A key supplies $H_1$ root masks and a ciphertext supplies $H_2$ root components. Their pairings cover all $d\le H_1H_2$ positions.

\begin{construction}[\textsf{FoldBiRoot-K}$(H_1,H_2)$]
\label{con:biroot}
Fix attribute length $n$ and root dimensions $H_1,H_2\ge 1$ with $d\le H_1 H_2$ (e.g., $H_1=H_2=n$ for arbitrary $d\le n^2$).
\begin{itemize}
    \item $\Setup(1^\lambda,1^n,1^{H_1},1^{H_2})$: Sample $\mathcal{G}\gets\mathcal{G}_{\mathrm{bg}}(1^\lambda)$, scalars $\sigma_A,\sigma_H,\sigma_0\gets\F_p$ defining $A=(1,\sigma_A)\T, H=(1,\sigma_H)\T, H_0=(1,\sigma_0)\T$, master vector $k\gets\F_p^2$, slope matrix $W_0\gets\F_p^{2\times 2}$, attribute matrices $W_j\gets\F_p^{2\times 2}$ ($j\in[n]$), and root matrices $D_b\gets\F_p^{2\times 2}$ ($b\in[0,H_2)$).
    Output
    \[
    \PK = \Big([A]_1,\ [W_0\T A]_1,\ \{[W_j\T A]_1\}_{j\in[n]},\ \{[D_b\T A]_1\}_{b\in[0,H_2)},\ [A\T k]_T\Big)
    \]
    and $\MSK=(\sigma_A,\sigma_H,\sigma_0,k,W_0,\{W_j\},\{D_b\})$.
    The public key has size $|\PK|=(2n+2H_2+4)\,G_1+G_T$.

    \item $\Enc(\PK, x\in\{0,1\}^n, \mathcal{M}\in G_T)$: Sample $s\gets\F_p$, set $c=sA$, and output
    \[
    \CT = \Big(x,\ [c]_1,\ \{[(W_j+x_j W_0)\T c]_1\}_{j\in[n]},\ \{[D_b\T c]_1\}_{b\in[0,H_2)},\ \mathcal{M}\cdot[c\T k]_T\Big).
    \]
    The ciphertext has size $|\CT|=(2n+2H_2+2)\,G_1+G_T$.

    \item $\KeyGen(\MSK, \mathcal{P})$ for literal-reduced span program $M_{\mathrm{red}}\in\F_p^{\mu\times d}$ ($d\le H_1 H_2$, zero-padded active matrix $A_{\mathrm{red}}(x)\in\F_p^{\mu\times d}$):
    Sample $U_{\mathrm{proj}}\gets\Toep(d,\mu)$ (tape $\mu+d-1$) and form the $d\times d$ affine matrix
    \[
    S(x) := U_{\mathrm{proj}} A_{\mathrm{red}}(x) = S^{(0)} + \sum_{u=1}^n x_u S^{(u)} \in \F_p^{d\times d}.
    \]
    Sample $r_{0,a}\gets\F_p$ ($a\in[0,H_1)$) and $r_t\gets\F_p$ ($t\in[0,d)$), setting $L_{0,a}:=r_{0,a}H_0\in\F_p^2$ and $L_t:=r_t H\in\F_p^2$.
    Indexing $r=a H_2+b\in[0,d)$ with $a\in[0,H_1), b\in[0,H_2)$, compute $K_{\mathrm{root}}\in\F_p^{d\times 2}$ and $K_{\mathrm{gate}}\in\F_p^2$:
    \begin{align}
    K_{\mathrm{root},r}\T &:= (D_b L_{0,a})\T + \sum_{t=0}^{d-1}\!\Big(-S^{(0)}_{r,t}(W_0 L_t)\T + \sum_{u=1}^n S^{(u)}_{r,t}(W_u L_t)\T\Big), \label{eq:biroot-kroot}\\
    K_{\mathrm{gate}} &:= k + W_0 L_0. \label{eq:biroot-kgate}
    \end{align}
    Output $\SK = (\mathcal{P},\ U_{\mathrm{proj}},\ [K_{\mathrm{root}}]_2,\ [K_{\mathrm{gate}}]_2,\ \{[L_{0,a}]_2\}_{a\in[0,H_1)},\ \{[L_t]_2\}_{t\in[0,d)})$ (where $\mathcal{P}$ may alternatively be supplied as public auxiliary input to $\Dec$).
    The group elements in the key contribute $|\SK| = (2d + 2 + 2H_1 + 2d)\,G_2 = (4d + 2H_1 + 2)\,G_2$.

    \item $\Dec(\SK, \CT)$: Compute $S(x)=U_{\mathrm{proj}}A_{\mathrm{red}}(x)$ and solve $\alpha\T S(x)=e_1\T$ ($\alpha\in\F_p^d$). If unsolvable, output $\bot$.
    Otherwise set $[K_*]_2 := [\alpha\T K_{\mathrm{root}} + K_{\mathrm{gate}}\T]_2$, aggregate $[C_{\mathrm{row},a}]_1 := [\sum_{b=0}^{H_2-1}\alpha_{aH_2+b}D_b\T c]_1$ ($a\in[0,H_1)$, zero-padded for $aH_2+b\ge d$) and $[L_{\mathrm{agg},u}]_2 := [\sum_{t=0}^{d-1}(\alpha\T S^{(u)})_t L_t]_2$ ($u\in[n]$), and output
    \[
    \mathcal{M}' = C_{\mathrm{msg}} \cdot e([c]_1,[K_*]_2)^{-1} \cdot \prod_{a=0}^{H_1-1} e([C_{\mathrm{row},a}]_1,[L_{0,a}]_2) \cdot \prod_{u=1}^n e([C_u]_1,[L_{\mathrm{agg},u}]_2).
    \]
    Decryption uses $2n+2H_1+2$ scalar pairings, of which $2H_1$ correspond to the roots.
\end{itemize}
\end{construction}

\subsection{Linear shifts of the root matrices}

The adaptive proof in Section~\ref{sec:thm1} changes the root matrices while preserving the public key and the root components of previously issued normal keys. For bilinear roots, the following space describes the linear changes compatible with these requirements.

\begin{definition}[Constrained root shifts]
\label{def:shift-space}
Consider a $\kLin$ bilinear-root setup over $\F_p$ with encryption basis $A\in\F_p^{(k+1)\times k}$ (so $\dim\ker A\T = 1$, spanned by $u_\perp\ne 0$), root key basis $H_0\in\F_p^{m_0\times(m_0-s)}$ (corank $s\in[1,m_0-1]$), and $h_2$ root matrices $D_0,\dots,D_{h_2-1}\in\F_p^{(k+1)\times m_0}$.
The \emph{constrained linear root-shift space} $\mathcal{S}_{\mathrm{root}}$ consists of all tuples $\Delta D=(\Delta D_0,\dots,\Delta D_{h_2-1})\in(\F_p^{(k+1)\times m_0})^{h_2}$ that simultaneously leave the public key projections $[D_b\T A]_1$ and every normal-key root component $[D_b L_{0,a}]_2$ ($L_{0,a}\in\Col(H_0)$) invariant:
\[
\mathcal{S}_{\mathrm{root}} := \big\{(\Delta D_0,\dots,\Delta D_{h_2-1}) : A\T \Delta D_b = 0 \ \land\ \Delta D_b H_0 = 0 \ \ \forall\, b\in[0,h_2)\big\}.
\]
When multiple pre-challenge keys constrain $\Delta D_b$ via normal bases $H_0^{(1)},\dots,H_0^{(q)}$ whose column spans jointly span $\F_p^{m_0}$ (i.e., $\sum_{i=1}^q \Col(H_0^{(i)})=\F_p^{m_0}$), we denote the corresponding multi-basis space by $\mathcal{S}_{\mathrm{root}}^{\mathrm{multi}}$.
\end{definition}

\begin{theorem}[Selective security and the dimension of the shift space]
\label{thm:main4}
\begin{enumerate}
    \item \textbf{Selective security.}
    For every span program with $d\le H_1H_2$, Construction~\ref{con:biroot} has no false acceptances and has miss probability at most $1/p$ under uniform Toeplitz sampling. At $H_1=H_2=n$ and $d=n^2$ it uses $(4n+2)\,G_1+G_T$ per ciphertext, $(4n^2+2n+2)\,G_2$ per key and $4n+2$ scalar pairings.

    Fix any $x^\star\in\{0,1\}^n$ before setup. The adversary may choose $(\mathcal M_0,\mathcal M_1)$ adaptively and make any polynomial number $Q_-+Q_+$ of adaptive key queries before and after the challenge, with $f_q(x^\star)=0$ for each query. Under $\SXDH$, its selective IND-CPA advantage satisfies
    \[
    \Adv_{\mathcal{A}}^{\mathrm{sel\text{-}IND\text{-}CPA}}(\lambda) \le 2\ep_1(\lambda,T_{\mathrm{red}}) + 2\ep_2(\lambda,T_{\mathrm{red}}) + 2\nu(\lambda) + 10\rho_*(\lambda).
    \]
    \item \textbf{Restrictions on linear root shifts.}
    Let $C_{\mathrm{root}}:=m_0 h_2$ be the total number of root columns across $\{D_b\}_{b=0}^{h_2-1}$.
    \begin{itemize}
        \item[(2a)] \emph{Dimension.} For a single normal root basis $H_0$ of corank $s$, $\dim(\mathcal{S}_{\mathrm{root}}) = s h_2 = \frac{s}{m_0} C_{\mathrm{root}}$. For any $h_1$ target root vectors $L'_{0,a}$ ($a\in[0,h_1)$), the induced $h_1\times h_2$ scalar shift matrix $\Theta E$ has rank at most $s$. For spanning multi-basis keys ($\sum_i \Col(H_0^{(i)})=\F_p^{m_0}$), $\dim(\mathcal{S}_{\mathrm{root}}^{\mathrm{multi}})=0$.
        \item[(2b)] \emph{Rank-one shifts.} At $s=1$ and square dimension $h_1=h_2=h\ge 2$, every directly observed shift matrix $\Delta=\theta\delta\T\in\F_p^{h\times h}$ induced by $\mathcal{S}_{\mathrm{root}}$ satisfies $\det(\Delta)=0$ with probability $1$, whereas for $Y\gets U(\F_p^{h\times h})$, $\Prb[\det(Y)=0]=1-\prod_{i=1}^h(1-p^{-i})<2/p$.
        Hence the degree-$h$ determinant event $\det(\cdot)=0$ establishes
        \[
        \TV\big(\Delta_{\mathrm{rank1}},\ U(\F_p^{h\times h})\big) \ge \prod_{i=1}^h (1-p^{-i}) > 1 - \frac{2}{p}.
        \]
    \end{itemize}
\end{enumerate}
\end{theorem}

\begin{remark}[Scope of Theorem~\ref{thm:main4}(2)]
Part~(2) applies to shifts in $\mathcal{S}_{\mathrm{root}}$ when the shift matrix itself is observable. An adaptive proof using a different root encoding or relaxing the requirement that each product remain fixed lies outside this model. Appendix~\ref{app:thm4} proves both parts.
\end{remark}

\section{Key Size and Correctness}
\label{sec:discussion}

\paragraph{What the key holder stores.}
The group-element counts in Tables~\ref{tab:main-results}--\ref{tab:compilers} exclude the policy. Decryption also needs the system descriptor $\mathcal{S}_{\mathrm{desc}}$. The key holder can store it directly or reconstruct it from the policy $\mathcal P$ and the public compiler randomness $\omega$.

The difference matters for dense policies. In the linear-size regimes, the key contributes $O(m)$ group elements and the compiler uses $O(m)$ field elements of randomness. An explicit dense policy matrix takes $md$ field elements, and writing out all coefficients of a full affine system can take $O(nW^2)$ field elements. Reconstructing the rows as needed avoids storing the expanded system. If the policy is supplied separately, the key holder need only retain the group elements and the compiler randomness. Encryption takes $O(\poly(\lambda)(n+H_*))$ bit operations for $\kappa=\poly(\lambda)$.

\paragraph{Correctness on small instances.}
A randomized projection can lose the target even when decryption implements the projected predicate exactly. To distinguish these events, we compared each projected predicate with the original span program and checked decryption against the projected predicate separately. Table~\ref{tab:checks} gives the observed misses for four families of span programs. At $p=101$, decryption agreed with each of the two interval constructions on all $16$ inputs of a separate example. The dual \textsf{Aff-S} projection missed one of the $15$ authorized inputs.

\begin{table}[!htb]
\centering
\caption{Misses on authorized inputs under exact arithmetic in $\F_p$. Each randomized method used $32$ tapes. The deterministic method used one evaluation per input. There were no false acceptances in $1{,}024$ trials per randomized method or $32$ deterministic trials at either prime.}
\label{tab:checks}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{0.88\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
 & \multicolumn{2}{c}{Misses} & Trials per prime\\
\cmidrule(lr){2-3}
Method & $p=101$ & $p=257$ & on authorized inputs\\
\midrule
Toeplitz $L'$ & 13 & 6 & 1,536\\
Dual $Z$ & 0 & 0 & 48\\
Forward \textsf{Aff-S} & 13 & 3 & 1,536\\
Dual \textsf{Aff-S} & 19 & 6 & 1,536\\
\bottomrule
\end{tabular*}
\end{table}

Two of the identities admit exhaustive checks at small dimensions. Among all $19{,}683$ matrices in $\F_3^{3\times3}$, the Krylov test missed the target in $729$ of $2{,}187$ cases at stopping time $1$, $1{,}944$ of $5{,}832$ at time $2$, and $3{,}888$ of $11{,}664$ at time $3$. Each fraction is $1/3$, as in Eq.~\eqref{eq:krylov-law}. The adjugate and stable-image criteria agreed on every matrix. In the guarded lookup example, the $36$-row, $19$-column span program and the $12$-vertex folded system agreed on all $512$ inputs, including all $320$ invalid selectors.

These comparisons use finite-field exponents. They measure agreement of the algebraic computations and give no timing estimates for elliptic-curve pairings. The security arguments appear in Appendices~\ref{app:thm1} and~\ref{app:thm4}.

\paragraph{Open questions.}
For $m=n^3$, $d=n^2$ and $H_*=n$, the universal matrix bound is $\Omega(n^4)$ for $p>4d^7$ and $\ep\le\ep_0<1/2$, while the forward interval construction uses $O(n^7)$ non-root vertices. Can a compiler exploit the literal labels of an arbitrary span program to obtain $O(m)$ key elements even when both $d$ and $\rho$ exceed the root capacity? A second question is whether the bilinear construction admits an adaptive proof that avoids the constraints of Definition~\ref{def:shift-space}.

\appendix
\renewcommand{\theHsection}{App.\Alph{section}}

\section{Proof of Theorem~\ref{thm:main1} and Corollary~\ref{cor:parttree}}
\label{app:thm1}

\subsection{Sampling and the challenge in $G_1$}

Fix a PPT adversary $\mathcal{A}$ making at most $Q_{\max}^-$ pre-challenge key queries (with per-query branch cap $B_q^{\max}$ and per-branch block cap $M_{q,\beta}^{\max}$) and any polynomial number $Q_+$ of post-challenge queries.
Define $J_{\max}:=1+\sum_{q=1}^{Q_{\max}^-}\sum_{\beta=1}^{B_q^{\max}}(2M_{q,\beta}^{\max}+1)$ as in Eq.~\eqref{eq:jmax}.
We compare the real finite-tape IND-CPA experiment $\mathsf{Game}_{\mathrm{real}}^{(b)}$ ($b\in\{0,1\}$) via a chain of ideal-$\F_p$ hybrids $\mathsf{Game}_0^{(b)}, \mathsf{Game}_1^{(b)}, \dots, \mathsf{Game}_{\mathrm{end}}^{(b)}$.

\paragraph{Coupling to uniform sampling.}
By Lemma~\ref{lem:sampling}, replacing every modular field draw in $\mathsf{Game}_{\mathrm{real}}^{(b)}$ by an ideal uniform $\F_p$ draw shifts the adversary's output distribution by at most $\rho_*(\lambda)$ on each endpoint ($b\in\{0,1\}$):
\[
\abs{\Prb[\mathsf{Game}_{\mathrm{real}}^{(b)}=1] - \Prb[\mathsf{Game}_0^{(b)}=1]} \le \rho_*(\lambda).
\]
Furthermore, each of the $(4J_{\max}-2)$ subsequent $\DDH_2$ and $2$ $\DDH_1$ reductions simulates its game using finite-tape sampling, incurring at most $2\rho_*$ per $\DDH$ transition when converting between ideal and finite-tape views.

\paragraph{Replacing the challenge vector.}
In $\mathsf{Game}_1^{(b)}$, the challenge ciphertext vector $c\in\F_p^2$ is sampled uniformly from $\F_p^2$ (independent of $A=(1,\sigma_A)\T$) instead of $c=sA$.
Conditioned on any fixed group $\mathcal{G}$, the bad event $\mathcal{B}_c:=\{c\T U=0\}$ (where $U=(-\sigma_A,1)\T$) occurs with probability $1/p$ over $c\gets\F_p^2$ (since $U\ne 0$ by Lemma~\ref{lem:basis}). In $\mathsf{Game}_1^{(b)}$ we leave $c\gets\F_p^2$ unmodified and account for $\mathcal{B}_c$ inside the final joint bridge $\Theta_{\mathrm{br}}$.
Given a $\DDH_1$ instance $([A]_1, [c]_1)$ where $A=(1,\sigma_A)\T$, the reduction samples all other $\MSK$ elements $(k,\{W_{0,g}\},\{W_j\},\{D_a\},\sigma_H,\sigma_0)$ in the clear, publishes $\PK$ using $[A]_1$ and exponent-linear combinations, answers all key queries using $\MSK$, checks original-predicate legality $f_q(x^\star)=0$ in $\poly(\lambda,|f_q|)$ time (Axiom~(A1)), and computes $\CT^\star$ using $[c]_1$ via $[W_j\T c]_1, [W_{0,g}\T c]_1, [D_a\T c]_1, [c\T k]_T = e([c]_1,[k]_2)$.
Thus $|\Prb[\mathsf{Game}_0^{(b)}=1]-\Prb[\mathsf{Game}_1^{(b)}=1]|\le \ep_1(\lambda,T_{\mathrm{red}})+2\rho_*(\lambda)$.

\subsection{Pre-challenge key queries}

Order all pre-challenge slots deterministically as $(q,\beta)$ for $q=1,\dots,Q_{\max}^-$ and $\beta=1,\dots,B_q^{\max}$.
The action at slot $(q,\beta)$ depends on whether the branch exists.
\begin{itemize}
    \item If the adversary made fewer than $q$ pre-challenge queries (absent slot), or query $q$ failed syntax recognition (malformed query), or $\mathrm{Comp}$ produced fewer than $\beta$ branches, the reduction executes $2M_{q,\beta}^{\max}+1$ identity transitions (costing $0$).
    \item Otherwise, branch $\mathcal{S}_{q,\beta}$ is a valid group-distinct system (Axiom~(A2)) with $h\le H_*$ roots, $M_{\mathrm{blk}}\le M_{q,\beta}^{\max}$ non-root blocks $\mathcal{B}_1,\dots,\mathcal{B}_{M_{\mathrm{blk}}}$, and $s\ge 0$ residuals.
    (If $M_{\mathrm{blk}}=0$, the branch receives a real key, undergoes only the root transition $E_0$, and the remaining $2M_{q,\beta}^{\max}$ steps are identity transitions.)
\end{itemize}
For a target branch $\mathcal{S}=\mathcal{S}_{q,\beta}$, our goal is to shift its local key vector $k$ in Eq.~\eqref{eq:folded-key} from $k$ to $k_{\mathrm{loc}} := k + \delta_{q,\beta} U$ (with an independent uniform shift scalar $\delta_{q,\beta}\gets\F_p$ along $U$, leaving $A\T k_{\mathrm{loc}}=A\T k$ invariant), while keeping $\PK$, all earlier switched branches, all later unswitched branches, and $\CT^\star$ distributed identically.

\paragraph{Prefix subspaces.}
Set $r_{M_{\mathrm{blk}}+1}:=W$ (with $r_1:=h$), and for $m=0,\dots,M_{\mathrm{blk}}$ let $E_m := \spn\{e_0,\dots,e_{r_{m+1}-1}\}\subseteq\F_p^W$ denote the prefix subspace covering the $h$ roots and the first $m$ blocks (so $E_0=\F_p^h\times\{0\}^{W-h}$ and $E_{M_{\mathrm{blk}}}=\F_p^W$).
In hybrid $\mathsf{H}_{q,\beta,m}$ ($m\in\{0,\dots,M_{\mathrm{blk}}\}$), the target branch $\mathcal{S}$ uses uniform $L_{\mathrm{root}}\gets\F_p^2$ (retaining $\theta_0:=V_0\T L_{\mathrm{root}}=0$ as a single common exceptional event throughout the symmetric progression), adds $+u U\T$ to $\widehat{K}$ in Eq.~\eqref{eq:folded-key} for uniform $u\gets E_m$, and sets the challenge root ciphertext components for $a\in[0,h)$ by \emph{adding} the compensating term
\[
(C_{0,a}^\star)\T := c\T D_a + \big(T_{\mathcal{S}}(x^\star)\T u\big)_a \cdot \theta_0^{-1}(c\T U)\, V_0\T
\]
(keeping $C_{0,a}^\star = D_a\T c$ unchanged for $a\ge h$, and defining the distribution to abort on the single exceptional event $\theta_0=0$ charged once below).
The primed hybrids use the shifted local key. The transitions for one branch are
\begin{align*}
\text{Normal } (u=0)
&\xrightarrow{\text{Root } E_0}
\mathsf{H}_{q,\beta,0} \xrightarrow{\Phi_1} \cdots \xrightarrow{\Phi_{M_{\mathrm{blk}}}} \mathsf{H}_{q,\beta,M_{\mathrm{blk}}}
\xrightarrow{\text{Center}}
\mathsf{H}'_{q,\beta,M_{\mathrm{blk}}} \\
&\xrightarrow{\Phi_{M_{\mathrm{blk}}}^{-1}} \cdots \xrightarrow{\Phi_1^{-1}} \mathsf{H}'_{q,\beta,0}
\xrightarrow{\text{Root}^{-1}}
\text{Switched } (k_{\mathrm{loc}}=k+\delta U,\ u=0).
\end{align*}

\paragraph{Randomizing the roots.}
Using $\DDH_2$ on $([H_0]_2, [L_{\mathrm{root}}]_2)$ (replacing $L_{\mathrm{root}}=r_{\mathrm{root}}H_0$ with uniform $L_{\mathrm{root}}\gets\F_p^2$, cost $\ep_2+2\rho_*$), condition on $\mathcal{G}$ and define $\theta_0:=V_0\T L_{\mathrm{root}}$.
With probability $1/p$ over $L_{\mathrm{root}}\gets\F_p^2$, $\theta_0=0$ (bad event, bounded by $\nu(\lambda)$ upon averaging over $\mathcal{E}_{\mathrm{gen}}$).
For $\theta_0\ne 0$, consider the bijection $\Psi_{\mathrm{root}}$ parameterized by $u=(u_0,\dots,u_{h-1},0,\dots,0)\T\in E_0$:
\[
D'_a := D_a - u_a \theta_0^{-1} U V_0\T \quad (a\in[0,h)), \qquad u' := u.
\]
The map preserves the following components of the view.
\begin{enumerate}
    \item $\PK$: $A\T(U V_0\T)=(A\T U)V_0\T=0$, so $[(D'_a)\T A]_1=[D_a\T A]_1$.
    \item Other keys: for every other key with $L'_{\mathrm{root}}\in\spn(H_0)$, $(U V_0\T)L'_{\mathrm{root}}=U(V_0\T L'_{\mathrm{root}})=0$, so $D'_a L'_{\mathrm{root}} = D_a L'_{\mathrm{root}}$.
    \item Target key $\widehat{K}$: $e_a(D'_a L_{\mathrm{root}})\T + u_a e_a U\T = e_a(D_a L_{\mathrm{root}})\T - u_a\theta_0^{-1} e_a (U\theta_0)\T + u_a e_a U\T = e_a(D_a L_{\mathrm{root}})\T$.
    \item Challenge root ciphertext: since $c\T D'_a = c\T D_a - u_a \theta_0^{-1}(c\T U)V_0\T$ and $T_{\mathcal{S}}(x^\star)_{0:h-1,:}=I_h$ gives $(T_{\mathcal{S}}(x^\star)\T u)_a = u_a$, the compensated $\mathsf{H}_{q,\beta,0}$ root component is $c\T D'_a + (T_{\mathcal{S}}(x^\star)\T u)_a \theta_0^{-1}(c\T U)V_0\T = c\T D_a$ identically.
\end{enumerate}
The map $\Psi_{\mathrm{root}}$ is independent of $x^\star$.
Because $L_{\mathrm{root}}$ stays uniform on the same conditional distribution ($\theta_0\ne 0$) from $\mathsf{H}_{q,\beta,0}$ through $\mathsf{H}'_{q,\beta,0}$ and is returned to $\spn(H_0)$ only at $\text{Root}^{-1}$, the root pair costs $2$ $\DDH_2$ calls (entry and exit) and $1$ bad event $\theta_0=0$.

\paragraph{Extending the offset through block $m$.}
Fix block $\mathcal{B}_m=\{r_m,\dots,r_m+G_m-1\}$.
By Axiom~(A2), the row groups $g_a := \gamma_{\mathrm{row}}(r_m+a)\in[g_{\mathrm{grp}}]$ ($a\in[0,G_m)$) are \emph{pairwise distinct}, and the diagonal block $M_{\mathcal{B}_m}(x)\in\F_p^{G_m\times G_m}$ is invertible for every $x\in\{0,1\}^n$.
\begin{enumerate}
    \item \emph{Enter via $\DDH_2$.} Sample a single $\DDH_2$ challenge $([H]_2, [J]_2)$ (cost $\ep_2+2\rho_*$) and set $L_{r_m+a} := r_{r_m+a}H + J$ ($a\in[0,G_m)$), where $r_{r_m+a}\gets\F_p$ are fresh. When $J\in\spn(H)$, the distribution is exact. When $J\gets\F_p^2$, $\theta_m := V\T J \ne 0$ holds with probability $1-1/p$ (conditioned on $\mathcal{G}$, averaging to bad-event cost $\nu(\lambda)$).
    \item \emph{Piecewise challenge-dependent bijection $\Phi_{q,\beta,m}$.}
    For any fixed candidate challenge attribute $\tilde{x}\in\{0,1\}^n$, given $u\in E_{m-1}$ and fresh $\alpha_m\gets\F_p^{G_m}$, solve the invertible transposed block system
    \[
    M_{\mathcal{B}_m}(\tilde{x})\T \eta_m = \alpha_m \in \F_p^{G_m},
    \]
    and define the transformed parameters:
    \begin{align*}
    u' &:= u + \sum_{a=0}^{G_m-1} \eta_{m,a}\, m_{r_m+a}(\tilde{x})\T \in E_m, \\
    W'_{0,g_a} &:= W_{0,g_a} + \eta_{m,a}\theta_m^{-1} U V\T \quad (a\in[0,G_m)), \\
    W'_j &:= W_j - \tilde{x}_j \eta_{m,a}\theta_m^{-1} U V\T \quad (\forall\, j\in[n]\text{ with }\gamma_{\mathrm{var}}(j)=g_a).
    \end{align*}
    (All slopes $W_{0,g}$ with $g\notin\{g_0,\dots,g_{G_m-1}\}$ and variables in other groups remain untouched.)
    Because $\{g_0,\dots,g_{G_m-1}\}$ are \emph{pairwise distinct}, each $W_{0,g_a}$ and each $W_j$ is shifted at most once, so the map is well-defined.
    For a fixed $\tilde{x}$, the inverse and the invariance of the transcript follow from the block structure.
    \begin{itemize}
        \item \emph{Inverse map.} The coordinates of $u\in E_{m-1}$ on $\mathcal B_m$ vanish. Thus $u'_{\mathcal{B}_m}=M_{\mathcal{B}_m}(\tilde{x})\T\eta_m=\alpha_m$. Since the diagonal block is invertible, we recover $\eta_m=(M_{\mathcal{B}_m}(\tilde{x})\T)^{-1}u'_{\mathcal{B}_m}$ from $u'$ and undo the changes to $(u,W_{0,g_a},W_j)$. It follows that $u'$ is uniform on $E_m$.
        \item \emph{$\PK$ and all other keys.} $A\T(UV\T)=0$ preserves $\PK$. For any other key (or other block of $\mathcal{S}$) whose $L_{r'}\in\spn(H)$, $(UV\T)L_{r'}=0$ leaves its key unchanged.
        \item \emph{Target key $\widehat{K}$.} Since $V\T L_{r_m+a} = V\T(r_{r_m+a}H + J) = \theta_m$, the shift in row $(r_m+a)$'s contribution to Eq.~\eqref{eq:folded-key} is
        \begin{align*}
        &-m_{r_m+a,0}\T\big(\eta_{m,a} U\big)\T + \sum_{j:\gamma_{\mathrm{var}}(j)=g_a} m_{r_m+a,j}\T\big(-\tilde{x}_j \eta_{m,a} U\big)\T \\
        &\qquad = -\eta_{m,a}\, m_{r_m+a}(\tilde{x})\T U\T.
        \end{align*}
        Adding $(u'-u)U\T = +\sum_{a=0}^{G_m-1}\eta_{m,a} m_{r_m+a}(\tilde{x})\T U\T$ cancels every row shift identically.
        \item \emph{Challenge ciphertext $\CT^\star$ at $x^\star=\tilde{x}$.} For every $j$ with $\gamma_{\mathrm{var}}(j)=g_a$, $W'_j+\tilde{x}_j W'_{0,g_a} = W_j + \tilde{x}_j W_{0,g_a}$, leaving $C_j^\star$ unchanged.
        Moreover, since $m_{r_m+a}(\tilde{x}) T_{\mathcal{S}}(\tilde{x}) = 0$ for all $r_m+a\ge h$, we have $T_{\mathcal{S}}(\tilde{x})\T u' = T_{\mathcal{S}}(\tilde{x})\T u$, leaving the compensated challenge root component $C_0^\star$ identically unchanged.
    \end{itemize}
    For each $\tilde{x}\in\{0,1\}^n$, the map $\Phi_{q,\beta,m}$ fixes the public key, all pre-challenge keys and the preceding transcript pointwise. It therefore preserves the event that the adversary chooses $x^\star=\tilde{x}$. We may apply the map separately on each such event.
    \item \emph{Exit via $\DDH_2$.} Apply a second $\DDH_2$ step (cost $\ep_2+2\rho_*$) to return $J$ to $\spn(H)$ while retaining the uniform offset $u'\gets E_m$.
\end{enumerate}

\paragraph{Changing the local key.}
When $u$ is uniform on all of $\F_p^W$, let $x^\star$ be the challenge attribute.
By legality ($f_q(x^\star)=0$) and Axiom~(A3) (pointwise zero false acceptance), $\mathcal{S}$ rejects $x^\star$, so there exists a deterministically chosen rejection witness $w^*=(1,w_1^*,\dots,w_s^*)\T\in\F_p^{s+1}$ with $T_{\mathcal{S}}(x^\star)\T(Y w^*)=0$.
Given any fixed or fresh shift scalar $\delta\in\F_p$, define the bijective change of variables:
\[
k_{\mathrm{loc}}' := k_{\mathrm{loc}} + \delta U, \qquad \zeta'_\tau := \zeta_\tau + \delta w_\tau^* U \ \ (\tau\in[s]), \qquad u' := u - \delta Y w^*.
\]
This substitution preserves the view for three reasons.
(i)~$y_0(k'_{\mathrm{loc}}-k_{\mathrm{loc}})\T + \sum_{\tau=1}^s y_\tau(\zeta'_\tau-\zeta_\tau)\T + (u'-u)U\T = \delta(Y w^* - Y w^*)U\T = 0$, leaving $\widehat{K}$ unchanged.
(ii)~$T_{\mathcal{S}}(x^\star)\T u' = T_{\mathcal{S}}(x^\star)\T u - \delta T_{\mathcal{S}}(x^\star)\T Y w^* = T_{\mathcal{S}}(x^\star)\T u$, leaving the compensated challenge root component $C_0^\star$ unchanged.
(iii)~All other keys and $\PK$ are untouched.
Then reversing the $M_{\mathrm{blk}}$ blocks and root transition removes $u$ back to $0$, leaving branch $\mathcal{S}_{q,\beta}$ with shifted key $k_{\mathrm{loc}} = k + \delta_{q,\beta} U$ (where $\delta_{q,\beta}\gets\F_p$ is an independent shift scalar along $U$).

\paragraph{Cost per branch.}
An active branch uses one $\DDH_2$ transition on entering the root hybrid and one on leaving it. Each of the $M_{\mathrm{blk}}$ blocks uses two transitions in each direction, for a total of at most $4M_{q,\beta}^{\max}+2$. The event $\theta_0=0$ is common to the two root transitions and is counted once. Each block contributes one event $\theta_m=0$ in each direction, giving at most $2M_{q,\beta}^{\max}+1$ events. Padding contributes no cost.
Summing the bounds over the slots $(q,\beta)$ gives
\begin{align*}
\#\DDH_2^{\mathrm{pre}} &= \sum_{q=1}^{Q_{\max}^-}\sum_{\beta=1}^{B_q^{\max}}(4M_{q,\beta}^{\max}+2) = 2(J_{\max}-1), \\
\#\text{bad}^{\mathrm{pre}} &= \sum_{q=1}^{Q_{\max}^-}\sum_{\beta=1}^{B_q^{\max}}(2M_{q,\beta}^{\max}+1) = J_{\max}-1.
\end{align*}
We apply this argument to both challenge bits. The pre-challenge part of the reduction therefore costs at most $4J_{\max}-4$ calls to $\DDH_2$ and $2(J_{\max}-1)$ bad events.

\subsection{Post-challenge queries and the joint change of variables}

After the pre-challenge transitions, each branch uses an independent shift $k_{\mathrm{loc}}^{(q,\beta)}=k+\delta_{q,\beta} U$. A single pair of $\DDH_2$ transitions now connects $\mathsf{Game}_{\mathrm{pre}}^{(0)}$ and $\mathsf{Game}_{\mathrm{pre}}^{(1)}$, exchanging the challenge messages at cost $2\ep_2+4\rho_*$.
\begin{enumerate}
    \item Given a $\DDH_2$ instance $([H]_2, [H']_2)$, answer every post-challenge query $\mathcal{S}$ (which by legality and Axiom~(A3) rejects $x^\star$) as follows:
    compute the deterministic rejection witness $w^*=(1,w_1^*,\dots,w_s^*)\T$ with $T_{\mathcal{S}}(x^\star)\T(Y w^*)=0$.
    Since $\Col(T_{\mathcal{S}}(x^\star)) = \ker(M_{\mathcal{S}}(x^\star)_{h:W-1, :})$, the orthogonality $T_{\mathcal{S}}(x^\star)\T(Y w^*)=0$ implies that $Y w^*$ lies in the row span of $\{m_r(x^\star)\}_{r=h}^{W-1}$.
    Because $M_{\mathcal{S}}(x^\star)$ is block-lower-triangular with invertible diagonal blocks, reverse block back-substitution solves uniquely for coefficients $\gamma_h,\dots,\gamma_{W-1}\in\F_p$ such that
    \begin{equation}
    \label{eq:backsub-post}
    \sum_{r=h}^{W-1} \gamma_r\, m_r(x^\star)\T = Y w^*.
    \end{equation}
    Set $L_r := r_r H + \gamma_r H'$ ($r=h,\dots,W-1$, fresh $r_r\gets\F_p$) and $L_{\mathrm{root}}:=r_{\mathrm{root}}H_0$.
    When $H'\in\spn(H)$, this is distributed as $\mathsf{Game}_{\mathrm{pre}}^{(b)}$. When $H'\gets\F_p^2$, $\theta^*:=V\T H'\ne 0$ with probability $1-1/p$.
    \item Conditioned on fixed $\mathcal{G}$, let $\mathcal{B}_{\mathrm{post}} := \{c\T U=0 \lor V\T H'=0\}$. Since $c, H'\gets\F_p^2$ are independent uniform, $\Prb[\mathcal{B}_{\mathrm{post}}\mid\mathcal{G}] = \frac{2}{p}-\frac{1}{p^2} < \frac{2}{p}$, averaging to $<2\nu(\lambda)$ over $\mathcal{E}_{\mathrm{gen}}$.
    \item Outside $\mathcal{B}_{\mathrm{post}}$, both $c\T U\ne 0$ and $\theta^*=V\T H'\ne 0$.
    For any challenge messages $\mathcal{M}_0,\mathcal{M}_1\in G_T$ (write $\mathcal{M}_0\mathcal{M}_1^{-1} = [\Delta_{\mathrm{msg}}]_T$), define $\delta^* := \Delta_{\mathrm{msg}}\cdot(c\T U)^{-1}\in\F_p$ and apply the simultaneous global bijection $\Theta_{\mathrm{br}}$:
    \begin{align*}
    k' &:= k + \delta^* U, \qquad \delta'_{q,\beta} := \delta_{q,\beta} - \delta^* \quad (\text{all pre-challenge branches}), \\
    W'_{0,g} &:= W_{0,g} + \delta^*(\theta^*)^{-1} U V\T \quad (\forall g\in[g_{\mathrm{grp}}]), \\
    W'_j &:= W_j - x^\star_j \delta^*(\theta^*)^{-1} U V\T \quad (\forall j\in[n]), \\
    \zeta'^{(q')}_\tau &:= \zeta^{(q')}_\tau + \delta^* w^{*(q')}_\tau U \quad (\text{every post-challenge branch }q').
    \end{align*}
    We check the effect of $\Theta_{\mathrm{br}}$ on the transcript.
    \begin{itemize}
        \item $\PK$: $A\T U=0\implies [A\T k']_T=[A\T k]_T$, $[W'_{0,g}{}\T A]_1=[W_{0,g}\T A]_1$, $[W'_j{}\T A]_1=[W_j\T A]_1$.
        \item Pre-challenge keys: $k' + \delta'_{q,\beta} U = k + \delta_{q,\beta} U$, and $(UV\T)L_r=0$ for all pre-challenge $L_r\in\spn(H)$, leaving every pre-challenge key identical.
        \item Challenge ciphertext $\CT^\star$: $W'_j+x^\star_j W'_{0,\gamma_{\mathrm{var}}(j)}$ is unchanged, $D_a$ is unchanged, and $\mathcal{M}_1\cdot[c\T k']_T = \mathcal{M}_1\cdot[c\T k + \delta^*(c\T U)]_T = \mathcal{M}_1\cdot[\Delta_{\mathrm{msg}}]_T\cdot[c\T k]_T = \mathcal{M}_0\cdot[c\T k]_T$, swapping $\mathcal{M}_0\leftrightarrow\mathcal{M}_1$.
        \item Every adaptive post-challenge key $\mathcal{S}$: by Eq.~\eqref{eq:backsub-post} and $V\T L_r = \gamma_r\theta^*$, the change in $\widehat{K}$ is
        \begin{align*}
        &\delta^* y_0 U\T + \sum_{\tau=1}^s \delta^* w_\tau^* y_\tau U\T - \sum_{r=h}^{W-1} \gamma_r \delta^* m_r(x^\star)\T U\T \\
        &\qquad = \delta^*\Big(Y w^* - \sum_{r=h}^{W-1}\gamma_r m_r(x^\star)\T\Big)U\T = 0.
        \end{align*}
    \end{itemize}
    Thus the adversary's views for $b=0$ and $b=1$ are identically distributed outside $\mathcal{B}_{\mathrm{post}}$.
    Finally, returning $H'$ to $\spn(H)$ on the $b=1$ side (the second $\DDH_2$ call of the global post-bridge) and reversing back to $\mathsf{Game}_{\mathrm{real}}^{(1)}$ completes the hybrid chain.
\end{enumerate}

\paragraph{Total cost.}
Each challenge bit contributes one $\DDH_1$ transition and at most $2(J_{\max}-1)$ pre-challenge $\DDH_2$ transitions. The joint change of variables adds two $\DDH_2$ transitions, bringing the $\DDH_2$ total to $4J_{\max}-2$. The bad events contribute at most $2(J_{\max}-1)\nu+2\nu=2J_{\max}\nu$.

The two endpoints each contribute $\rho_*$, and each of the $2+(4J_{\max}-2)$ computational transitions contributes at most $2\rho_*$. The resulting sampling term is $(8J_{\max}+2)\rho_*$. Adding the four terms gives Eq.~\eqref{eq:thm1-adv}.

\subsection{Equivalence of the reverse traversal and direct expansion}

To prove Theorem~\ref{thm:main1}(2), we write the expansion of Eq.~\eqref{eq:dag-exact} as a triangular system.
Let $E_0:=\{(u\to v,\mathsf{kind},w_e)\in\mathcal{E} : \mathsf{kind}=\mathsf{const}\text{ or }\mathsf{kind}=(j,0)\}$ be the constant/negated-literal edges.
By definition of the expanded node basis vectors $v_u\in\F_p^{1\times W}$:
\[
v_0 = e_0\T, \qquad v_v = \sum_{(u\to v, w_e)\in E_0} w_e v_u + \sum_{j:\,r=1+i(v,j)} e_r\T \qquad (v\ge 1).
\]
Equivalently, in matrix form where $V\in\F_p^{N\times W}$ has rows $v_0,\dots,v_{N-1}$ and $A_0\in\F_p^{N\times N}$ is strictly lower-triangular with $(A_0)_{v,u} = \sum_{(u\to v,w_e)\in E_0} w_e$, we have $(I_N - A_0)V = P$, where $P\in\F_p^{N\times W}$ has row $0$ equal to $e_0\T$ and row $v\ge 1$ equal to $\sum_{j:\,r=1+i(v,j)} e_r\T$.
Now rewrite Eq.~\eqref{eq:dag-exact} using $y_0\T = v_{N-1} = e_{N-1}\T V$ and $B_{v_r,j_r} = \sum_{(u\to v_r,(j_r,b),w_e)} (-1)^{1-b} w_e v_u$:
\begin{align*}
y_0 k\T - \sum_{r=1}^D B_{v_r,j_r}\T (W_{j_r} L_r)\T
&= V\T \bigg(e_{N-1} k\T \\
&\qquad + \sum_{e=(u\to v,(j,b),w_e)} (-1)^b w_e\, e_u (W_j L_{1+i(v,j)})\T\bigg) \\
&=: V\T R,
\end{align*}
where $R\in\F_p^{N\times 2}$ is precisely the initial array of $\mathbf{m}_u$ after the literal-edge accumulation loop of \textsf{KeyGen-Adjoint}.
Since $V=(I_N-A_0)^{-1}P$, we have $V\T R = P\T (I_N - A_0\T)^{-1} R$.
The reverse topological sweep $\mathbf{m}_u\gets\mathbf{m}_u + w_e\mathbf{m}_v$ along all edges in $E_0$ computes $M := (I_N - A_0\T)^{-1} R\in\F_p^{N\times 2}$ in $O(N+E)$ operations.
Multiplying on the left by $P\T$ sets row $r=1+i(v,j)$ to $\mathbf{m}_v$ and row $0$ to $\mathbf{m}_0$. Subtracting $(W_0 L_r)\T$ at each gate $r\in[D]$ and adding $(D_0 L_{\mathrm{root}})\T$ at row $0$ produces Eq.~\eqref{eq:dag-exact}.
Analogously, \textsf{Eval-Forward} evaluates $T(x)=M_{\mathcal{S}}(x)^{-1}e_0$ in topological order in $O(N+E)$ operations, and \textsf{BackSub-Adjoint} computes $\mathsf{adj} = (I_N - A(x)\T)^{-1} e_{N-1}$ where $A(x)$ is the adjacency matrix of edges active at $x$, satisfying $\sum_{r=1}^D \mathsf{adj}_{v_r} m_r(x)\T = y_0$ when $\mathsf{adj}_0 = \mathsf{val}_{N-1}(x) = 0$.
\qed

\subsection{Tree composition and expressiveness}
\label{app:parttree}

\paragraph{Key generation and decryption.}
Given a rooted $\land/\lor$-tree $T$ with leaf systems $\{\mathcal{S}_\ell\}_{\ell=1}^L$ and master secret $k_T=k\in\F_p^2$ (representing any multi-branch leaf $\ell$ with branches $\{\mathcal{S}_{\ell,\beta}\}_{\beta=1}^{B_\ell}$ as an $\lor$-node over its single-branch leaves):
\begin{itemize}
    \item $\KeyGenTree(\MSK, T, k_T)$:
    If $T$ is a single-branch leaf $\mathcal{S}$, call $\KeyGen(\MSK, \mathcal{S})$ with $k_{\mathrm{loc}}=k_T$.
    If $T = \lor(T_1,\dots,T_c)$, recurse on each child $T_i$ ($i\in[c]$) with the same $k_T$.
    If $T = \land(T_1,\dots,T_c)$, sample fresh $k_{T_1},\dots,k_{T_{c-1}}\gets\F_p^2$, set $k_{T_c}:=k_T-\sum_{i=1}^{c-1}k_{T_i}$, and recurse on each child $T_i$ with share $k_{T_i}$.
    \item $\DecTree(\SK_T, \CT)$:
    Find a minimal accepting leaf set $S_{\mathrm{acc}}\subseteq[L]$ recursively. At an $\lor$-node choose the first accepting child. At an $\land$-node take the union of the children's accepting sets. If $T$ rejects $x$, output $\bot$.
    For each selected leaf $\ell\in S_{\mathrm{acc}}$, compute its witness $w^{(\ell)}=T_{\mathcal{S}_\ell}(x)v^{(\ell)}$ ($v^{(\ell)}\in\F_p^{h_\ell}$, zero-padded to $H_*$).
    Aggregate \emph{in $G_2$ before pairing}:
    \begin{align*}
    [K_*]_2 &:= \Big[\sum_{\ell\in S_{\mathrm{acc}}} w^{(\ell)\T} \widehat{K}^{(\ell)}\Big]_2, \\
    [L_{\mathrm{root},a}^{\mathrm{agg}}]_2 &:= \Big[\sum_{\ell\in S_{\mathrm{acc}}} v^{(\ell)}_a L_{\mathrm{root}}^{(\ell)}\Big]_2 \ \ (a\in[0,H_*)), \\
    [L_{\mathrm{agg},j}]_2 &:= \Big[\sum_{\ell\in S_{\mathrm{acc}}} L_{\mathrm{agg},j}^{(\ell)}\Big]_2 \ \ (j\in[n]).
    \end{align*}
    Output
    \[
    \mathcal{M}' = C_{\mathrm{msg}}\cdot e([c]_1,[K_*]_2)^{-1}\cdot\prod_{a=0}^{H_*-1}e([C_{0,a}]_1,[L_{\mathrm{root},a}^{\mathrm{agg}}]_2)\cdot\prod_{j=1}^n e([C_j]_1,[L_{\mathrm{agg},j}]_2).
    \]
\end{itemize}
Because $\sum_{\ell\in S_{\mathrm{acc}}} k_\ell = k_T = k$ holds by induction on the tree structure, correctness follows identically from summing the single-leaf cancellation identity over $\ell\in S_{\mathrm{acc}}$, using $2+2H_*+2n=2n+2H_*+2$ scalar pairings ($2n+4$ at $H_*=1$).
For randomized leaf compilers with individual miss probabilities $\ep_\ell$, fix any input $x$ accepted by the original tree $T$ and any minimal satisfying leaf witness $S_{\mathrm{wit}}\subseteq[L]$ of the original tree. A union bound gives $\Prb[\DecTree\text{ misses }x] \le \Prb[\exists\ell\in S_{\mathrm{wit}}:\text{leaf }\ell\text{ misses }x] \le \sum_{\ell\in S_{\mathrm{wit}}}\ep_\ell$.

\paragraph{Reducing a tree query to a single leaf.}
For a pre-challenge query, the adversary chooses the tree before it chooses $x^\star$. The reduction must therefore generate the key without knowing which leaves will reject. We first express the change in the adversary's output probability as a sum over leaves. We then implement each summand in $\mathsf{Game}_1^{(b)}$ using a padded sequence of source-group reductions.

\emph{Rejecting leaves and path generation.}
Given any rooted monotone $\land/\lor$-tree $T$ (with each original leaf $s\in[L]$ in canonical left-to-right DFS order expanded into an $\lor$-node over its compiled branches $\beta\in[B_s]$), index all expanded single-branch leaves by $t=(s,\beta)$ in canonical DFS order.
For any $x\in\{0,1\}^n$ with $T(x)=0$, define the \emph{canonical rejecting leaf set} $W(T,x)$ recursively.
For a single-branch leaf $t$, $W(t,x):=\{t\}$.
For $T=\lor(T_1,\dots,T_c)$, $W(T,x):=\bigsqcup_{j=1}^c W(T_j,x)$ (every child rejects $x$).
For $T=\land(T_1,\dots,T_c)$, let $i^*(T,x):=\min\{j\in[c]: T_j(x)=0\}$ be the first rejecting child and set $W(T,x):=W(T_{i^*(T,x)},x)$.
By immediate induction, $t\in W(T,x)\implies \mathcal{S}_t(x)=0$, and $W(T,x)$ is computable in polynomial time given $(T,x)$ via Axiom~(A1).

Next, for any fixed expanded leaf index $t$ of $T$, $\iota\in\{0,1\}$, root secret $k_T\in\F_p^2$, and scalar $\delta\in\F_p$, define the key-generation algorithm $\mathsf{GenTree}_t^{(\iota)}(\MSK,T,k_T,\delta)$ by walking down the unique root-to-leaf path $v_0\to v_1\to\dots\to v_d = t$ with $k_{v_0}:=k_T$. This algorithm does not depend on $x^\star$.
\begin{itemize}
    \item At each $\land$-node $v_r$ on the path (where $v_{r+1}$ is child $j_r$): sample fresh uniform shares $k_u\gets\F_p^2$ for every sibling child $u\ne v_{r+1}$, generate each sibling subtree $u$ normally via $\KeyGenTree(\MSK,u,k_u)$, and pass $k_{v_{r+1}}:=k_{v_r}-\sum_{u\ne v_{r+1}} k_u$ down to $v_{r+1}$.
    \item At each $\lor$-node $v_r$ on the path (where $v_{r+1}$ is child $j_r$): generate every \emph{earlier} sibling subtree $u_1,\dots,u_{j_r-1}$ via $\KeyGenTree(\MSK,u_i,k_{v_r}+\delta U)$, generate every \emph{later} sibling subtree $u_{j_r+1},\dots,u_c$ via $\KeyGenTree(\MSK,u_i,k_{v_r})$, and pass $k_{v_{r+1}}:=k_{v_r}$ down to $v_{r+1}$.
    \item At the target leaf $t=v_d$: generate leaf $t$'s key via $\KeyGen(\MSK,\mathcal{S}_t,k_{v_d}+\iota\delta U)$.
\end{itemize}
Every leaf $t'\ne t$ in $\mathsf{GenTree}_t^{(\iota)}(\MSK,T,k_T,\delta)$ is generated with normal masks $L_{\mathrm{root}}\in\spn(H_0)$ and $L_r\in\spn(H)$ (requiring only $[H_0]_2,[H]_2$ in $G_2$, never clear $\sigma_0,\sigma_H$) and with shares computed solely from $(k_T,\delta,U)$ plus fresh $\F_p^2$ additive-sharing coins, independent of $(\{D_a\},\{W_{0,g}\},\{W_j\})$.

\begin{lemma}[Telescoping over the leaves]
\label{lem:tree-telescope}
Fix a rooted monotone $\land/\lor$-tree $T$ with expanded leaf set $\mathcal L(T)$, and fix $(\MSK,k_T,\delta)$. Let $F:\mathrm{KeySpace}(T)\to\{0,1\}^n\times[0,1]$ be arbitrary. Write $F(\SK_T)=(X(\SK_T),B(\SK_T))$. Both the challenge $X$ and the expected legal output $B$ may depend on the key. For $t\in\mathcal L(T)$, define
\[
\begin{aligned}
g_T(\SK_T)&=\mathbf{1}[T(X(\SK_T))=0]\cdot B(\SK_T),\\
g_{T,t}(\SK_T)&=\mathbf{1}[T(X(\SK_T))=0\land t\in W(T,X(\SK_T))]\cdot B(\SK_T).
\end{aligned}
\]
Then

\begin{equation}
\label{eq:tree-telescope}
\begin{aligned}
&\E\big[g_T(\KeyGenTree(\MSK,T,k_T))\big] - \E\big[g_T(\KeyGenTree(\MSK,T,k_T+\delta U))\big] \\
&\quad = \sum_{t\in\mathcal{L}(T)} \Big(\E\big[g_{T,t}(\mathsf{GenTree}_t^{(0)}(\MSK,T,k_T,\delta))\big] \\
&\qquad\qquad\qquad - \E\big[g_{T,t}(\mathsf{GenTree}_t^{(1)}(\MSK,T,k_T,\delta))\big]\Big).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
We induct on the height of $T$, simultaneously over all maps $F=(X,B)$ and all $k_T\in\F_p^2$.
\begin{itemize}
    \item \emph{Base case (single leaf $t$).} Whenever $T(x)=0$, $W(T,x)=\{t\}$, so $g_{T,t}=g_T$, while $\mathsf{GenTree}_t^{(0)}=\KeyGen(\MSK,\mathcal{S}_t,k_T)$ and $\mathsf{GenTree}_t^{(1)}=\KeyGen(\MSK,\mathcal{S}_t,k_T+\delta U)$. Eq.~\eqref{eq:tree-telescope} is immediate.
    \item \emph{$\lor$-node $T=\lor(T_1,\dots,T_c)$.} For $j=0,\dots,c$, let $H_j$ independently draw keys for $T_1,\dots,T_j$ from $\KeyGenTree(\MSK,T_i,k_T+\delta U)$ and for $T_{j+1},\dots,T_c$ from $\KeyGenTree(\MSK,T_i,k_T)$.
    Fix $j\in[c]$ and condition on any fixed realization $\SK_{-j}$ of the independent keys for $\{T_i\}_{i\ne j}$.
    Define the induced map $F_j(\SK_{T_j}):=\big(X(\SK_{T_j},\SK_{-j}),\,\mathbf{1}[\forall i\ne j: T_i(X(\SK_{T_j},\SK_{-j}))=0]\cdot B(\SK_{T_j},\SK_{-j})\big)$.
    Since $T(x)=0\iff T_j(x)=0\land\forall i\ne j: T_i(x)=0$, for every $t\in\mathcal{L}(T_j)$ we have $g_{T_j,t}(\SK_{T_j})=g_{T,t}(\SK_T)$ and $g_{T_j}(\SK_{T_j})=g_T(\SK_T)$.
    Applying the induction hypothesis to $(T_j,k_T,F_j)$ and taking expectation over $\SK_{-j}$ yields
    \begin{align*}
    &\sum_{t\in\mathcal{L}(T_j)}\Big(\E[g_{T,t}(\mathsf{GenTree}_t^{(0)})]-\E[g_{T,t}(\mathsf{GenTree}_t^{(1)})]\Big) \\
    &\quad = \E[g_T(H_{j-1})] - \E[g_T(H_j)].
    \end{align*}
    Summing over $j=1,\dots,c$ telescopes to $\E[g_T(H_0)]-\E[g_T(H_c)]$, which is the left-hand side of Eq.~\eqref{eq:tree-telescope}.
    \item \emph{$\land$-node $T=\land(T_1,\dots,T_c)$.} Partition $\{x:T(x)=0\}=\bigsqcup_{j=1}^c\mathcal{X}_j$ where $\mathcal{X}_j:=\{x:T_1(x)=\dots=T_{j-1}(x)=1\land T_j(x)=0\}$.
    Fix $j\in[c]$. For every $t\in\mathcal{L}(T_j)$, $T(x)=0\land t\in W(T,x)\iff x\in\mathcal{X}_j\land t\in W(T_j,x)$, and in $\mathsf{GenTree}_t^{(\iota)}$ the sibling shares $\{k_{T_i}\}_{i\ne j}\gets(\F_p^2)^{c-1}$ and sibling keys $\SK_{-j}$ are sampled independently of $T_j$ while $k_{T_j}:=k_T-\sum_{i\ne j}k_{T_i}$.
    Condition on any fixed $(\{k_{T_i}\}_{i\ne j},\SK_{-j})$ and define the induced map $F_j(\SK_{T_j}):=(X_j,B_j)$, where $X_j:=X(\SK_{T_j},\SK_{-j})$ and $B_j:=\mathbf{1}[T_1(X_j)=\dots=T_{j-1}(X_j)=1]\cdot B(\SK_{T_j},\SK_{-j})$.
    Then $g_{T_j,t}(\SK_{T_j})=g_{T,t}(\SK_T)$ and $g_{T_j}(\SK_{T_j})=\mathbf{1}[X(\SK_T)\in\mathcal{X}_j]\cdot B(\SK_T)$.
    Applying the induction hypothesis to $(T_j,k_{T_j},F_j)$ and averaging over $(\{k_{T_i}\}_{i\ne j},\SK_{-j})$ gives
    \begin{align*}
    &\sum_{t\in\mathcal{L}(T_j)}\Big(\E[g_{T,t}(\mathsf{GenTree}_t^{(0)})]-\E[g_{T,t}(\mathsf{GenTree}_t^{(1)})]\Big) \\
    &\quad = \E\big[\mathbf{1}[X(\SK^{(0)})\in\mathcal{X}_j]\,B(\SK^{(0)})\big] \\
    &\qquad - \E\big[\mathbf{1}[X(\SK^{(1)})\in\mathcal{X}_j]\,B(\SK^{(1)})\big],
    \end{align*}
    since the unshifted tuple $(k_{T_1},\dots,k_{T_c})$ matches $\KeyGenTree(\MSK,T,k_T)$ and shifting the $j$-th share to $k_{T_j}+\delta U$ matches $\KeyGenTree(\MSK,T,k_T+\delta U)$.
    Summing over $j=1,\dots,c$ and using $\sum_{j=1}^c\mathbf{1}[X(\SK_T)\in\mathcal{X}_j]=\mathbf{1}[T(X(\SK_T))=0]$ pointwise yields Eq.~\eqref{eq:tree-telescope}.
\end{itemize}
\qed
\end{proof}

\paragraph{Padding adaptively chosen trees.}
In $\mathsf{Game}_1^{(b)}$ with $c\gets\F_p^2$, define $\mathsf{Hybrid}_{q^*}^{(b)}$ for $0\le q^*\le Q_{\max}^-$. For the first $q^*$ pre-challenge tree queries, it returns $\KeyGenTree(\MSK,T_q,k+\delta_q U)$ with independent $\delta_q\gets\F_p$. For all remaining queries it returns $\KeyGenTree(\MSK,T_q,k)$.

Fix $q^*\in[Q_{\max}^-]$. To compare consecutive hybrids, consider a padded slot $(s,\beta)\in[L_{q^*}^{\max}]\times[B_{q^*,s}^{\max}]$ and a bit $\iota$. Experiment $\mathsf{Exp}_{q^*,s,\beta}^{(\iota)}$ follows $\mathsf{Hybrid}_{q^*-1}^{(b)}$ on all queries $q\ne q^*$ and samples $\delta_{q^*}\gets\F_p$. When $\mathcal A$ submits $T_{q^*}$, index its $L_{q^*}\le L_{q^*}^{\max}$ leaves in depth-first order, with $B_{q^*,s}\le B_{q^*,s}^{\max}$ branches at leaf $s$. If the query is valid and $s\le L_{q^*}$ and $\beta\le B_{q^*,s}$, answer with $\mathsf{GenTree}_{(s,\beta)}^{(\iota)}(\MSK,T_{q^*},k,\delta_{q^*})$. Otherwise answer normally, so the experiments for $\iota=0$ and $\iota=1$ coincide.

After $\mathcal A$ outputs $b'$ and $x^\star$, evaluate the indicator

\[
Z_{q^*,s,\beta} := \mathbf{1}\big[\text{query }q^*\text{ valid}\ \land\ (\forall q:\, T_q(x^\star)=0)\ \land\ (s,\beta)\in W(T_{q^*},x^\star)\big]\cdot b'\in\{0,1\}
\]
in polynomial time using Axiom~(A1) (defining $(s,\beta)\notin W(T_{q^*},x^\star)$ whenever $s>L_{q^*}$ or $\beta>B_{q^*,s}$).
Condition on the state up to query $q^*$. This fixes $\MSK$, $\delta_{q^*}$ and the chosen tree $T_{q^*}$. Apply Lemma~\ref{lem:tree-telescope} to that tree, taking $F(\SK_{T_{q^*}})$ to include the continuation of $\mathcal A$ and all remaining queries. Averaging over the prefix state gives
\begin{align*}
&\Prb[\mathsf{Hybrid}_{q^*-1}^{(b)}=1] - \Prb[\mathsf{Hybrid}_{q^*}^{(b)}=1] \\
&\quad = \sum_{s=1}^{L_{q^*}^{\max}}\sum_{\beta=1}^{B_{q^*,s}^{\max}}
\Big(\Prb\big[Z_{q^*,s,\beta}(\mathsf{Exp}_{q^*,s,\beta}^{(0)})=1\big] - \Prb\big[Z_{q^*,s,\beta}(\mathsf{Exp}_{q^*,s,\beta}^{(1)})=1\big]\Big).
\end{align*}
Now fix a single slot $(q^*,s,\beta)$ with block cap $M^{\max}:=M_{q^*,s,\beta}^{\max}$.
The single-branch argument applies to the two experiments $\mathsf{Exp}_{q^*,s,\beta}^{(0)}$ and $\mathsf{Exp}_{q^*,s,\beta}^{(1)}$ as follows.
\begin{enumerate}
    \item \emph{Keys outside the chosen branch.}
    In $\mathsf{Exp}_{q^*,s,\beta}^{(\iota)}$ every key outside $\mathcal{S}:=\mathcal{S}_{q^*,s,\beta}$ uses masks $L'_{\mathrm{root}}\in\spn(H_0)$ and $L'_{r'}\in\spn(H)$. This includes earlier and later queries, all sibling subtrees produced by $\mathsf{GenTree}_{(s,\beta)}^{(\iota)}$, and post-challenge queries. Their shares depend only on $(k,\{\delta_q\},U)$ and fresh additive-sharing coins in $\F_p^2$, independent of $(\{D_a\},\{W_{0,g}\},\{W_j\})$.

    Both reductions know $\sigma_A$, $k$, all shifts $\delta_q$ and the matrices $D_a$, $W_{0,g}$ and $W_j$. The root reduction on $([H_0]_2,[L_{\mathrm{root}}]_2)$ also knows $\sigma_H$ and uses $[H_0]_2$ to answer all other queries without $\sigma_0$. The block reduction on $([H]_2,[J]_2)$ knows $\sigma_0$, computes $L_{\mathrm{root}}$ and the compensated $C_0^\star$ directly, and uses $[H]_2$ for all other blocks and keys without $\sigma_H$.

    The map $\Psi_{\mathrm{root}}$ shifts $D_a$ by multiples of $UV_0\T$. The map $\Phi_m$ shifts $W_{0,g_a}$ and $W_j$ by multiples of $UV\T$. Both maps preserve $\PK$, all other leaves and queries, and $\CT^\star$. The entire transcript, including the adaptively chosen tree shapes and their sampled shares, stays fixed.
    \item \emph{Padding.} Whenever query $q^*$ is absent/malformed, $s>L_{q^*}$, $\beta>B_{q^*,s}$, or $\mathcal{S}$ has $M_{\mathrm{blk}}<M^{\max}$ blocks, the unused steps $m\in\{M_{\mathrm{blk}}+1,\dots,M^{\max}\}$ (or all $2M^{\max}+1$ steps when the branch is absent) execute identity transitions of cost $0$.
    Thus $\mathsf{Exp}_{q^*,s,\beta}^{(\iota)}\to\mathsf{Mid}_{q^*,s,\beta}^{(\iota)}$ (for each $\iota\in\{0,1\}$) uses at most $(2M^{\max}+1)$ $\DDH_2$ transitions (cost $(2M^{\max}+1)(\ep_2+2\rho_*)+M^{\max}\nu$, retaining $\theta_0=V_0\T L_{\mathrm{root}}=0$ as the single common root bad event) and never relies on $\mathcal{S}(x^\star)=0$.
    \item \emph{Changing $(\zeta,u)$ alone.} Compare the endpoints $\mathsf{Mid}_{q^*,s,\beta}^{(0)}$ and $\mathsf{Mid}_{q^*,s,\beta}^{(1)}$.
    Absent or malformed slots give identical distributions. The event $\theta_0=0$ contributes at most $\nu$. If $(s,\beta)\notin W(T_{q^*},x^\star)$, then $Z_{q^*,s,\beta}=0$ at both endpoints. This includes the case $f_{q^*,s}(x^\star)=1$.
    On every remaining transcript where $\theta_0\ne 0$ and $(s,\beta)\in W(T_{q^*},x^\star)$, original-policy legality $T_{q^*}(x^\star)=0$ implies original leaf rejection $f_{q^*,s}(x^\star)=0$, which by Axiom~(A3) guarantees compiled-branch rejection $\mathcal{S}(x^\star)=0$. Holding $\MSK$, $\delta_{q^*}$, $T_{q^*}$, the target leaf share $k_{v_d}$, and all keys outside $\mathcal{S}$ fixed, we choose a deterministic rejection witness $w^*$ with $T_{\mathcal{S}}(x^\star)\T(Yw^*)=0$.
    The bijection on leaf $\mathcal{S}$'s own fresh randomness
    \[
    \zeta'_\tau := \zeta_\tau + \delta_{q^*} w_\tau^* U \ \ (\tau\in[s_{\mathrm{res}}]), \qquad u' := u - \delta_{q^*} Y w^*
    \]
    satisfies $y_0(k_{v_d}+\delta_{q^*}U)\T + \sum_\tau y_\tau(\zeta'_\tau)\T + u'U\T = y_0 k_{v_d}\T + \sum_\tau y_\tau\zeta_\tau\T + uU\T$ and $T_{\mathcal{S}}(x^\star)\T u' = T_{\mathcal{S}}(x^\star)\T u$, mapping $\mathsf{Mid}_{q^*,s,\beta}^{(0)}$ bijectively onto $\mathsf{Mid}_{q^*,s,\beta}^{(1)}$ while leaving $k$, $\delta_{q^*}$, $\PK$, $\CT^\star$, all other leaves/queries, $x^\star$, and $Z_{q^*,s,\beta}$ identical.
\end{enumerate}
By the triangle inequality, $|\Prb[Z_{q^*,s,\beta}(\mathsf{Exp}_{q^*,s,\beta}^{(0)})=1]-\Prb[Z_{q^*,s,\beta}(\mathsf{Exp}_{q^*,s,\beta}^{(1)})=1]|\le (4M_{q^*,s,\beta}^{\max}+2)(\ep_2+2\rho_*)+(2M_{q^*,s,\beta}^{\max}+1)\nu$.
Summing over all $(q^*,s,\beta)$ across both $b=0$ and $b=1$ endpoints yields the hybrid counts with $J_{\max}^{\mathrm{tree}} = 1 + \sum_{q=1}^{Q_{\max}^-}\sum_{s=1}^{L_q^{\max}}\sum_{\beta=1}^{B_{q,s}^{\max}}(2M_{q,s,\beta}^{\max}+1)$.

Finally, for every \emph{post-challenge} tree query $T$ (where $x^\star$ is already fixed and $T(x^\star)=0$), compute the same canonical rejecting leaf set $W(T,x^\star)$.
On every marked leaf $t\in W(T,x^\star)$, embed the single global post-challenge $\DDH_2$ vector $H'$ using its rejection back-substitution coefficients $\gamma^{(t)}$ (Eq.~\eqref{eq:backsub-post}). On every unmarked leaf $t\notin W(T,x^\star)$, sample normal $L_r\in\spn(H)$.
Under the global bridge $\Theta_{\mathrm{br}}$ ($k\mapsto k+\delta^* U$, $\delta_q\mapsto\delta_q-\delta^*$ for pre-challenge trees), shifting the share of the first rejecting child $i^*(v,x^\star)$ by $+\delta^* U$ at each $\land$-node $v$ on a path to $W(T,x^\star)$ (holding all other $\land$-children's shares fixed) induces a shift of $+\delta^* U$ on leaf $t$ iff $t\in W(T,x^\star)$, which cancels every marked leaf's $\gamma^{(t)}H'$ term identically while leaving every unmarked leaf unchanged.
Thus all post-challenge tree queries share the single global $\DDH_2$ pair.

\paragraph{Expressiveness and clearing denominators.}
Let $p(\lambda)>2^\lambda$ be a growing odd prime of bit-length $\poly(\lambda)$.
\begin{itemize}
    \item $\NC^1/\poly$: By Spira's balancing theorem~\cite{Spira71}, every polynomial-size Boolean formula has equivalent depth $O(\log n)$, and by Barrington's theorem~\cite{Barrington89} is computed by a width-$5$ polynomial-size branching program, hence a polynomial-size ABP and single-root \textsf{FoldVecBlock-K} system.
    \item Polynomial-size ABPs~\cite{MV97,ITCS24} are direct instances of $h=1, G=1$ \textsf{FoldVecBlock-K} systems (inside the syntactically certified subclass of Remark~\ref{rem:rat-recognition}).
    \item Polynomial-size group-distinct rational-block networks (under the universal-invertibility promise of Definition~\ref{def:fvb-system}, or restricted to any efficiently recognizable certified subclass of Remark~\ref{rem:rat-recognition}): Let $\mathcal{S}$ have $M_{\mathrm{blk}}$ invertible blocks $M_1(x),\dots,M_{M_{\mathrm{blk}}}(x)$ of sizes $G_m\le g_{\mathrm{grp}}$ (each $\det M_m(x)\ne 0$ for all $x\in\{0,1\}^n$).
    We clear the denominators in one step using the product $Q_{\mathrm{tot}}(x):=\prod_{m=1}^{M_{\mathrm{blk}}} \det M_m(x) = \det M_{\mathcal{S}}(x) \ne 0$.
    Every entry of $Q_{\mathrm{tot}}(x)T_{\mathcal{S}}(x) = \mathrm{adj}(M_{\mathcal{S}}(x))\binom{I_h}{0}$ is a $(W-1)\times(W-1)$ signed subdeterminant of $M_{\mathcal{S}}(x)$, so every entry of $B(x):=Q_{\mathrm{tot}}(x)V_{\mathcal{S}}(x) = (Q_{\mathrm{tot}}(x)T_{\mathcal{S}}(x))\T Y$ is an explicit linear combination of such subdeterminants—computable in polynomial arithmetic size and $O(\log^2 W)$ arithmetic depth via Berkowitz's algorithm~\cite{Berkowitz84}.
    Acceptance is equivalent to feasibility of the linear system $v\T B(x) = Q_{\mathrm{tot}}(x)e_1\T$ over $\F_p$ ($v\in\F_p^h$).
    For growing $\poly(\lambda)$-bit primes $p(\lambda)$, evaluating all entries and testing feasibility via Gaussian elimination lies in $\mathsf{P}/\poly$ without exponential blowup.
    For a fixed odd prime $p$, take $\mathcal S$ as polynomial-size advice. Each entry of $B(x)$ and $Q_{\mathrm{tot}}(x)$ is an $\F_p$-linear combination of polynomial-size determinants, computable in $\mathsf{FMod}_p\mathsf{L}$ using logspace-uniform $\ModL$ queries~\cite{BDHM92,MV97}. Feasibility of $v\T B(x)=Q_{\mathrm{tot}}(x)e_1\T$ lies in $\ModL$~\cite{BDHM92,deBeaudrap12}. For prime moduli the closure theorem $\mathsf L^{\ModL}=\ModL^{\ModL}=\ModL$ follows from the results of Buntrock et al.~\cite{BDHM92} and Hertrampf et al.~\cite{HRV00}. See also~\cite{deBeaudrap12}. Composition therefore places polynomial-size valid networks in $\ModL/\poly$.
\end{itemize}
\qed

\section{Proof of Theorem~\ref{thm:main2}}
\label{app:thm2}

\subsection{Direct constructions}

\paragraph{Uniformity of a Toeplitz product.}
For any $r,c\ge 1$ and any nonzero vector $v\in\F_p^c$, let $T\gets\Toep(r,c)$ have entries $T_{i,j}=t_{j-i+r-1}$ with uniform tape $t_0,\dots,t_{r+c-2}\gets\F_p$.
Let $j^*\in[c]$ be the smallest index with $v_{j^*}\ne 0$.
Then for $i=r, r-1, \dots, 1$, the coordinate $(Tv)_i = \sum_{j=j^*}^c t_{j-i+r-1} v_j$ contains the tape variable $t_{j^*-i+r-1}$ with nonzero coefficient $v_{j^*}$, while all terms $j>j^*$ use strictly larger tape indices $j-i+r-1 > j^*-i+r-1$.
By reverse triangularity in $i=r,r-1,\dots,1$, $Tv$ is \emph{uniform over $\F_p^r$} (regardless of whether $r\le c$ or $r>c$).
By transposition, for any nonzero $u\in\F_p^r$, $u\T T$ is uniform over $\F_p^c$.

\paragraph{Part (1a). Toeplitz $L'$.}
If $\mu=0$, output $\mathcal{S}_{\mathrm{rej}}$.
Otherwise draw $B\gets\Toep(d,\mu)$ (tape $\mu+d-1$) and set $S(x):=B A_{\mathrm{red}}(x)\in\F_p^{d\times d}$.
Since $\Row(S(x))\subseteq\Row(A_{\mathrm{red}}(x))$, $e_1\T\in\Row(S(x))\Rightarrow e_1\T\in\Row(A_{\mathrm{red}}(x))$ for every tape.
Conversely, suppose $e_1\T\in\Row(A_{\mathrm{red}}(x))$, and let $R_x:=A_{\mathrm{red}}(x)\in\F_p^{\mu\times d}$ have rank $s\in[1,d]$.
Factor $R_x = C R$ with $C\in\F_p^{\mu\times s}, R\in\F_p^{s\times d}$ of full rank $s$, and let $u_0\in\F_p^s$ satisfy $u_0\T R = e_1\T$ (so $u_0\ne 0$).
The relation $e_1\T\in\Row(BCR)$ holds whenever $u_0\T\in\Row(BC)$, which fails if and only if there exists a separating witness $z\in\F_p^s$ with $u_0\T z = 1$ and $B(Cz)=0$.
Since $u_0\ne 0$, the affine hyperplane $\{z\in\F_p^s : u_0\T z=1\}$ contains exactly $p^{s-1}$ vectors $z$, each with $Cz\ne 0$ (since $\rk(C)=s$).
By the uniformity of Toeplitz products, $\Prb_B[B(Cz)=0]=p^{-d}$ for each such $z$.
A union bound and $s\le d$ give
\[
\Prb_B[e_1\T\notin\Row(S(x))] \le p^{s-1}\cdot p^{-d} = p^{s-1-d} \le \frac{1}{p}
\]
(achieved with equality at $d=\mu=s=1$).
Compiling $S(x)$ into \textsf{FoldVecBlock-K}$(d,1)$ uses $h=d$ roots (representing $v\in\F_p^d$ in $v\T S(x)=e_1\T$) and at most $q\le\mu$ single-variable gates (computing $v\T B_{:,i}$ for each row $i\in[\mu]$ gated by literal $\ell_i(x)$, with linear output $Y$ from $M_{\mathrm{red}}$), giving $|\SK|=(4q+2d+2)\,G_2$.

\paragraph{Part (1b). Dual $Z$.}
If $\mu=0$ or $\rho=0$, $e_1\T$ cannot lie in $\Row(A_{\mathrm{red}}(x))$ for any $x\in\{0,1\}^n$ (if $\rho=0$, $\ker_{\mathrm{left}}(M_{\mathrm{red},:,2:d})=\{0\}$, so no $v\in\F_p^\mu$ satisfies $v\T M_{\mathrm{red}}=e_1\T$). The compiler outputs $\mathcal{S}_{\mathrm{rej}}$ ($h=1,W=1,y_0=0$).
For $\rho\ge 1$, let $F\in\F_p^{\rho\times\mu}$ be a row basis of $\ker_{\mathrm{left}}(M_{\mathrm{red},:,2:d})$ (taking $F:=I_\mu$ and $\rho:=\mu$ when $d=1$, where $M_{\mathrm{red},:,2:d}$ has $0$ columns).
Define $X_{\mathrm{dual}}(x)\in\F_p^{\rho\times(\mu+1)}$ with column $0$ equal to $F M_{\mathrm{red},:,1}$ and column $i\in[\mu]$ equal to $(1-\ell_i(x))F_{:,i}$.
We claim $e_1\T\in\Row(X_{\mathrm{dual}}(x))\iff e_1\T\in\Row(A_{\mathrm{red}}(x))$:
\begin{itemize}
    \item If $u\T X_{\mathrm{dual}}(x)=e_1\T$ ($u\in\F_p^\rho$), set $v\T:=u\T F\in\F_p^{1\times\mu}$. Since $F M_{\mathrm{red},:,2:d}=0$, $v\T M_{\mathrm{red},:,2:d}=0$. Column $0$ gives $v\T M_{\mathrm{red},:,1}=1$. For every inactive row $i$ ($\ell_i(x)=0$), column $i$ gives $v_i=(u\T F)_i=0$. Thus $v$ is supported on active rows and satisfies $v\T A_{\mathrm{red}}(x)=e_1\T$.
    \item Conversely, if $v\in\F_p^\mu$ is supported on active rows and $v\T M_{\mathrm{red}}=e_1\T$, then $v\T M_{\mathrm{red},:,2:d}=0$, so $v\T=u\T F$ for a unique $u\in\F_p^\rho$, which satisfies $u\T X_{\mathrm{dual}}(x)=e_1\T$.
\end{itemize}
This equivalence holds deterministically for all $d\ge 1$ (including $d=1$, empty active sets, and zero rows).
Compiling $X_{\mathrm{dual}}(x)$ into \textsf{FoldVecBlock-K}$(\rho,1)$ uses $h=\rho$ roots (representing $u\in\F_p^\rho$), $0$ vertices for constant column $0$, and at most $1$ single-variable vertex per row $i\in[\mu]$ to compute $(1-\ell_i(x))(u\T F_{:,i})$, giving $D\le\mu$ and $|\SK|=(4\mu+2\rho+2)\,G_2$.

\subsection{Rank intervals and shared Toeplitz matrices}

For part~(1c), let $X(x)\in\F_p^{r_{\mathrm{in}}\times w}$ be affine with target $e_1\T\in\F_p^{1\times w}$ and rank bounded by $d_{\mathrm{eff}}\le\min(r_{\mathrm{in}},w)$. The forward construction uses $X(x)=A_{\mathrm{red}}(x)$ with $(r_{\mathrm{in}},w,d_{\mathrm{eff}})=(\mu,d,d)$. The dual construction uses $X(x)=X_{\mathrm{dual}}(x)$ with $(r_{\mathrm{in}},w,d_{\mathrm{eff}})=(\rho,\mu+1,\rho)$. If $r_{\mathrm{in}}=0$, output $\mathcal S_{\mathrm{rej}}$.

\paragraph{Shared randomness.}
Sample one left Toeplitz matrix $B_{\mathrm{all}}\gets\Toep(d_{\mathrm{eff}}, r_{\mathrm{in}})$ (tape $r_{\mathrm{in}}+d_{\mathrm{eff}}-1$) and one right Toeplitz matrix $Z_{\mathrm{all}}\gets\Toep(w-1, d_{\mathrm{eff}}-1)$ (tape $w+d_{\mathrm{eff}}-3$).
This uses $r_{\mathrm{in}}+w+2d_{\mathrm{eff}}-4$ field elements, or $\mu+3d-4$ in the forward direction and $\mu+3\rho-3$ in the dual direction.
Partition $[1,d_{\mathrm{eff}}]$ into $B:=\lceil d_{\mathrm{eff}}/H_*\rceil$ disjoint intervals $[L_b,K_b]$ of widths $\ell_b=K_b-L_b+1\le H_*$ ($K_b=\min(bH_*,d_{\mathrm{eff}})$).
For each interval $[L,K]$ (suppressing index $b$), extract the prefix submatrices
\[
U_K\T := (B_{\mathrm{all}})_{1:K, :} \in \F_p^{K\times r_{\mathrm{in}}}, \qquad
Z_K := (Z_{\mathrm{all}})_{1:(w-K),\, 1:(K-1)} \in \F_p^{(w-K)\times(K-1)},
\]
and set
\[
V_K := \begin{pmatrix} 1 & 0 & 0 \\ 0 & I_{K-1} & 0 \\ 0 & Z_K & I_{w-K} \end{pmatrix} \in \GL_w(\F_p), \qquad
U_K\T X(x) V_K = \big[\, T(x) \ \big|\ H(x) \,\big],
\]
where $T(x)\in\F_p^{K\times K}$ and $H(x)\in\F_p^{K\times(w-K)}$ are both affine in $x\in\{0,1\}^n$.

\paragraph{The Berkowitz--Frobenius recurrence on $[L,K]$.}
Throughout this section we use the \emph{positive-sign} characteristic polynomial
\[
\widehat{F}_{T(x)}(z) := \det\big(I_K + z T(x)\big) = 1 + \widehat{c}_1 z + \dots + \widehat{c}_K z^K
\]
(whose coefficients satisfy $\widehat{c}_j = (-1)^j c_j$ relative to $\det(zI_K-T(x))=z^K+\sum_{j=1}^K c_j z^{K-j}$, so $\widehat{c}_1=+\mathrm{tr}(T(x))$ and $\widehat{c}_K=+\det(T(x))$), together with the \emph{positive-sign adjugate rows}
\[
\widehat{r}_0 := e_1\T\in\F_p^{1\times K}, \qquad \widehat{r}_j := \widehat{c}_j e_1\T - \widehat{r}_{j-1} T(x) \qquad (j=1,\dots,K),
\]
which satisfy $\widehat{r}_j = e_1\T\sum_{t=0}^j (-1)^t \widehat{c}_{j-t} T(x)^t$ and the generating-function identity $\widehat{F}_{T(x)}(z)\,e_1\T(I_K+zT(x))^{-1} = \sum_{j=0}^{K-1}\widehat{r}_j z^j + \widehat{r}_K z^K + O(z^{K+1})$ (with $\widehat{r}_K=0$ identically by Cayley--Hamilton).
Using $\ell=K-L+1\le H_*$ root variables $\lambda_0,\dots,\lambda_{\ell-1}$ and setting $\Lambda(z):=\sum_{i=0}^{\ell-1}\lambda_i z^i$, define for $a=K,K-1,\dots,0$ the trailing $(K-a)\times(K-a)$ submatrix $T^{(a)}(x):=T(x)_{a:K-1,\, a:K-1}$ (0-indexed), the untruncated polynomial $\widetilde{F}^{(a)}(z):=\det(I_{K-a}+zT^{(a)}(x))\cdot\Lambda(z)\in\F_p[z]$, and its reduction in the truncated ring $R_K:=\F_p[z]/(z^{K+1})$,
\[
F^{(a)}(z) := \widetilde{F}^{(a)}(z) \bmod z^{K+1} = \sum_{j=0}^K f^{(a)}_j z^j \in R_K.
\]
Partitioning $T^{(a)}=\bigl(\begin{smallmatrix}t_{a,a}&b_a\T\\c_a&T^{(a+1)}\end{smallmatrix}\bigr)$ ($m_a:=K-a$) and applying the Schur complement identity to $\det(I_{m_a}+zT^{(a)})$ in $\F_p[z]$ gives the untruncated polynomial vector
\[
\widetilde{Q}^{(a)}(z) := \Big(\widetilde{F}^{(a+1)}(z),\ -z\,\Lambda(z)\, b_a\T\,\mathrm{adj}\big(I_{m_a-1}+zT^{(a+1)}\big)\Big) \in \F_p[z]^{1\times m_a},
\]
whose reduction $Q^{(a)}(z):=\widetilde{Q}^{(a)}(z)\bmod z^{K+1}\in R_K^{1\times m_a}$ satisfies (since $I_{m_a-1}+zT^{(a+1)}$ is invertible in $R_K$ with inverse $\sum_{t=0}^K(-zT^{(a+1)})^t\bmod z^{K+1}$)
\begin{align*}
Q^{(a)}(z) &\equiv \Big(F^{(a+1)}(z),\ -z\, F^{(a+1)}(z)\, b_a\T(I_{m_a-1}+zT^{(a+1)})^{-1}\Big) \pmod{z^{K+1}}, \\
G^{(a)}(z) &:= Q^{(a)}(z)\, T^{(a)}(x) \bmod z^{K+1} = \big(G^{(a)}_0(z),\ G^{(a)}_{\mathrm{tail}}(z)\big) \in R_K^{1\times m_a},
\end{align*}
obeying $F^{(a)}(z) \equiv F^{(a+1)}(z) + z\, G^{(a)}_0(z) \pmod{z^{K+1}}$ and $Q^{(a)}_{\mathrm{tail}}(z) \equiv -z\, G^{(a)}_{\mathrm{tail}}(z) \pmod{z^{K+1}}$.
At $a=0$, this gives $Q^{(0)}(z)(I_K+zT(x)) \equiv (F^{(1)}(z)+zG^{(0)}_0(z))e_1\T \equiv F^{(0)}(z)e_1\T \pmod{z^{K+1}}$, and therefore
\begin{equation}
\label{eq:affs-genfunc}
Q^{(0)}(z) \equiv F^{(0)}(z)\, e_1\T(I_K+zT(x))^{-1} \equiv \Lambda(z)\Big(\sum_{j=0}^{K}\widehat{r}_j z^j\Big) \pmod{z^{K+1}}.
\end{equation}
Extracting coefficients $q_{a,j}:=[z^{j-1}]Q^{(a)}(z)$ yields the backward recurrence in \textsf{FoldVecBlock-K}$(\ell,1)$:
\begin{itemize}
    \item Initialize $f^{(K)}_i := \lambda_i$ ($0\le i<\ell$) and $f^{(K)}_i := 0$ ($i\ge\ell$).
    \item For $a=K-1,K-2,\dots,0$ ($m_a:=K-a\in[1,K]$, $j_{\max}:=\min(K,m_a+\ell-1)$):
    set $f^{(a)}_0 := f^{(a+1)}_0$ and $g^{(a),\mathrm{tail}}_{0} := 0\in\F_p^{1\times(m_a-1)}$.
    For $j=1,\dots,j_{\max}$:
    form $q_{a,j} := (f^{(a+1)}_{j-1},\, -g^{(a),\mathrm{tail}}_{j-1})$ and compute
    \[
    g^{(a)}_{j} := q_{a,j}\, T^{(a)}(x) \in \F_p^{1\times m_a}
    \]
    using \emph{at most $m_a = K-a$ full-variable affine vertices} (skipping structurally zero coordinates).
    Set $f^{(a)}_j := f^{(a+1)}_j + (g^{(a)}_{j})_0$ and $g^{(a),\mathrm{tail}}_j := (g^{(a)}_{j})_{1:m_a-1}$.
    \item At $a=0$, Eq.~\eqref{eq:affs-genfunc} determines the outputs. The first coordinate of $q_{0,K+1}$ uses $f^{(1)}_K$, while the target uses $f^{(0)}_K$. In detail,
    \begin{align}
    f^{(0)}_K &= \sum_{i=0}^{\ell-1}\lambda_i \widehat{c}_{K-i}, \qquad
    q_{0,K} = \sum_{i=0}^{\ell-1}\lambda_i \widehat{r}_{K-1-i}, \nonumber \\
    q_{0,K+1} &:= [z^K]Q^{(0)}(z) = \big(f^{(1)}_K,\, -g^{(0),\mathrm{tail}}_{K}\big) = \sum_{i=0}^{\ell-1}\lambda_i \widehat{r}_{K-i}. \label{eq:affs-outwires}
    \end{align}
    \item \emph{External residual wires.} Compute $h_{\mathrm{ext}} := q_{0,K}\, H(x) = \sum_{i=0}^{\ell-1}\lambda_i\, \widehat{r}_{K-1-i} H(x)$ using \emph{at most $(w-K)$ full-variable affine vertices}.
    \item \emph{Output matrix $Y$.} Set column $0$ (target) of $Y$ to $f^{(0)}_K$ and the $w$ residual columns of $Y$ to $(q_{0,K+1},\ h_{\mathrm{ext}})\in\F_p^{1\times w}$.
\end{itemize}

\paragraph{No false acceptance.}
Suppose branch $[L,K]$ accepts $x$ with root vector $\lambda=(\lambda_0,\dots,\lambda_{\ell-1})\T\in\F_p^\ell$.
By Eq.~\eqref{eq:affs-outwires}, $\alpha := f^{(0)}_K = \sum_{i=0}^{\ell-1}\lambda_i \widehat{c}_{K-i}\ne 0$, $q_{0,K+1}=\sum_{i=0}^{\ell-1}\lambda_i \widehat{r}_{K-i}=0$, and $h_{\mathrm{ext}}=\sum_{i=0}^{\ell-1}\lambda_i \widehat{r}_{K-1-i}H(x)=0$.
Set $z\T := q_{0,K} = \sum_{i=0}^{\ell-1}\lambda_i \widehat{r}_{K-1-i}\in\F_p^{1\times K}$.
Since $\widehat{r}_{K-1-i}T(x) = \widehat{c}_{K-i}e_1\T - \widehat{r}_{K-i}$ for every $i$, we obtain
\begin{align*}
z\T T(x) &= \Big(\sum_{i=0}^{\ell-1}\lambda_i \widehat{c}_{K-i}\Big)e_1\T - \sum_{i=0}^{\ell-1}\lambda_i \widehat{r}_{K-i} = \alpha e_1\T, \\
z\T H(x) &= \sum_{i=0}^{\ell-1}\lambda_i \widehat{r}_{K-1-i}H(x) = 0.
\end{align*}
Hence $(\alpha^{-1} z\T U_K\T) X(x) V_K = (\alpha^{-1} z\T)[T(x)\mid H(x)] = [e_1\T\mid 0] = e_1\T\in\F_p^{1\times w}$.
Since $e_1\T V_K^{-1}=e_1\T$, right-multiplying by $V_K^{-1}$ yields $(\alpha^{-1}z\T U_K\T)X(x) = e_1\T\in\Row(X(x))$.

\paragraph{Completeness under uniform sampling.}
Let $X=X(x)$ have rank $s\in[1,d_{\mathrm{eff}}]$ with $e_1\T\in\Row(X)$, and let $[L,K]$ be the unique interval containing $s$ (with offset $i:=K-s\in[0,\ell-1]$).
Factor $X = CR$ with $C\in\F_p^{r_{\mathrm{in}}\times s}$ and $R\in\F_p^{s\times w}$ of full rank $s$, and write $R_0 := R V_{K, :, 1:K} = [R_{:,1}\mid R_{:,2:K}+R_{:,K+1:w}Z_K]\in\F_p^{s\times K}$ and $R_2 := R_{:,K+1:w}\in\F_p^{s\times(w-K)}$.
Since $e_1\T\in\Row(R)$ and $e_1\T V_K=e_1\T$, there exists $u_0\in\F_p^s$ with $u_0\T R_0=e_1\T$ and $u_0\T R_2=0$ (in particular $R_{:,1}\ne 0$).
\begin{enumerate}
    \item \emph{Right Toeplitz rank preservation.} We bound $\Prb_{Z_K}[\rk(R_0)<s]$.
    Take any nonzero $z\in\F_p^s$ with $z\T R_0=0$. Since $(z\T R_0)_1 = z\T R_{:,1}=0$, $z$ must lie in the $(s-1)$-dimensional hyperplane $\{z: z\T R_{:,1}=0\}$, which contains $\frac{p^{s-1}-1}{p-1}$ projective lines.
    If $z\T R_2=0$, then $z\T R_0=0\Rightarrow z\T R_{:,1:K}=0\Rightarrow z\T R=0$, impossible since $\rk(R)=s$.
    If $z\T R_2\ne 0$, then by the uniformity of Toeplitz products, $(z\T R_2)Z_K$ is uniform on $\F_p^{K-1}$, so $\Prb[(z\T R_0)_{2:K}=0]=p^{-(K-1)}$.
    Since $s\le K$, a union bound gives
    \[
    \Prb_{Z_K}[\rk(R_0)<s] \le \frac{p^{s-1}-1}{p-1}\cdot p^{-(K-1)} < \frac{1}{p-1}.
    \]
    \item \emph{Left Toeplitz nonsingularity of $G:=R_0(U_K\T C)\in\F_p^{s\times s}$.}
    Condition on any $Z_K$ with $\rk(R_0)=s$.
    For any nonzero $y\in\F_p^s$, $Cy\ne 0$ (since $\rk(C)=s$), so by the uniformity of Toeplitz products $U_K\T(Cy)$ is uniform on $\F_p^K$. Since $R_0\in\F_p^{s\times K}$ has full row rank $s$, $Gy=R_0(U_K\T Cy)$ is uniform on $\F_p^s$, giving $\Prb[Gy=0]=p^{-s}$.
    Union bounding over all $\frac{p^s-1}{p-1}$ projective lines $[y]\in\mathbb{P}(\F_p^s)$ yields
    \[
    \Prb_{U_K}[\det(G)=0 \mid \rk(R_0)=s] \le \frac{p^s-1}{p-1}\cdot p^{-s} < \frac{1}{p-1}.
    \]
    \item \emph{Acceptance when $\det(G)\ne 0$.}
    By Sylvester's determinant identity, $\widehat{F}_{T(x)}(z) = \det(I_K+z(U_K\T C)R_0) = \det(I_s+zG) = 1+\widehat{c}_1 z+\dots+\widehat{c}_s z^s$, so $\widehat{c}_s = \det(G)\ne 0$.
    Since $e_1\T = u_0\T R_0$ implies $e_1\T T(x)^t = u_0\T G^t R_0$ ($t\ge 0$), Cayley--Hamilton on $G$ ($\sum_{t=0}^s (-1)^t\widehat{c}_{s-t}G^t = 0$) gives
    \[
    \widehat{r}_{s-1} = u_0\T\Big(\sum_{t=0}^{s-1}(-1)^t\widehat{c}_{s-1-t}G^t\Big)R_0 = u_0\T(\widehat{c}_s G^{-1})R_0,
    \]
    whence $\widehat{r}_s = \widehat{c}_s e_1\T - \widehat{r}_{s-1}T(x) = \widehat{c}_s e_1\T - \widehat{c}_s u_0\T R_0 = 0$ and $\widehat{r}_{s-1}H(x) = u_0\T(\widehat{c}_s G^{-1})R_0(U_K\T C)R_2 = \widehat{c}_s u_0\T R_2 = 0$.
    Setting the normalized root witness $\lambda:=\widehat{c}_s^{-1} e_{K-s}\in\F_p^\ell$ yields target value $f^{(0)}_K=\widehat{c}_s^{-1}\widehat{c}_s=1$ and zero residuals $q_{0,K+1}=\widehat{c}_s^{-1}\widehat{r}_s=0$ and $h_{\mathrm{ext}}=\widehat{c}_s^{-1}\widehat{r}_{s-1}H(x)=0$, so $\lambda\T V_{[L,K]}(x)=e_1\T$ and branch $[L,K]$ accepts $x$ under Definition~\ref{def:fvb-system}.
\end{enumerate}
Summing both failure probabilities gives ideal miss $<\frac{2}{p-1}$.

\paragraph{Vertex count.}
Interval $[L,K]$ uses $D_{\mathrm{int}}(L,K) = \sum_{m=1}^K m\cdot\min(K,m+\ell-1) \le \frac{K^3}{3} + \frac{\ell+1}{2}K^2 + \frac{K}{6}$ inner vertices plus $(w-K)$ external residual vertices.
Summing over $b=1,\dots,B=\lceil d_{\mathrm{eff}}/H_*\rceil$ with $K_b=\min(bH_*,d_{\mathrm{eff}})$ and $\ell_b\le H_* < d_{\mathrm{eff}}$ yields:
\begin{align*}
D_{\mathrm{tot}} &\le \frac{H_*^3}{3}\left(\frac{B(B+1)}{2}\right)^2 + \frac{H_*+1}{2}H_*^2\frac{B(B+1)(2B+1)}{6} + B w \\
&= \frac{d_{\mathrm{eff}}^4}{12H_*} + O(d_{\mathrm{eff}}^3) + w\left\lceil\frac{d_{\mathrm{eff}}}{H_*}\right\rceil.
\end{align*}
Setting $(d_{\mathrm{eff}},w)=(d,d)$ gives $D_{\mathrm{fwd}}\le\frac{d^4}{12H_*}+O(d^3)$. Setting $(d_{\mathrm{eff}},w)=(\rho,\mu+1)$ gives $D_{\mathrm{dual}}\le\frac{\rho^4}{12H_*}+O(\rho^3)+(\mu+1)\lceil\frac{\rho}{H_*}\rceil$.
\qed

\subsection{Krylov spaces and deterministic constructions}

\paragraph{Part (2). The Krylov stopping time.}
Fix any stopping time $t\in[1,s]$.
Condition on the first $t$ linearly independent Krylov vectors $v_0:=e_1\T, v_1:=e_1\T S,\dots,v_{t-1}:=e_1\T S^{t-1}$ spanning a $t$-dimensional subspace $W_t\subseteq\F_p^{1\times s}$.
Since any linearly independent sequence $(v_0,\dots,v_{t-1})$ with $v_0=e_1\T$ can be extended to a basis of $\F_p^{1\times s}$ and realized by linear maps sending $v_{j-1}\mapsto v_j$, every $t\in[1,s]$ has strictly positive probability $\Prb[\tau(S)=t]>0$.
Conditioned on $(v_0,\dots,v_{t-1})$ and on the stopping event $\tau(S)=t$ (i.e., $v_t:=v_{t-1}S\in W_t$), the vector $v_t = \sum_{j=0}^{t-1}\alpha_j v_j$ is uniformly distributed over $W_t$, so the coordinate vector $(\alpha_0,\dots,\alpha_{t-1})$ is uniform over $\F_p^t$.
Because $v_0,\dots,v_{t-1}$ are linearly independent, $e_1\T = v_0 \in \spn\{v_1,\dots,v_t\}$ holds if and only if $\alpha_0\ne 0$ (since $v_t - \sum_{j=1}^{t-1}\alpha_j v_j = \alpha_0 e_1\T$).
Hence $\Prb[e_1\T\notin\spn\{e_1\T S,\dots,e_1\T S^t\} \mid \tau(S)=t] = \Prb[\alpha_0=0] = 1/p$ for every $t\in[1,s]$, proving Eq.~\eqref{eq:krylov-law}.
Moreover, the minimal polynomial of $S$ restricted to the $S$-invariant cyclic subspace $W_t$ is $m_{S|W_t}(z)=z^t-\sum_{j=0}^{t-1}\alpha_j z^j$, whose constant term is $-\alpha_0$.
In the Fitting decomposition $W_t = \im((S|_{W_t})^t)\oplus\ker((S|_{W_t})^t)$, the stable image $\im((S|_{W_t})^t)$ contains $e_1\T$ iff $S|_{W_t}$ is invertible on $W_t$, iff $\alpha_0\ne 0$.
Likewise, writing $\widehat{F}_S(z)=1+\sum_{j=1}^r \widehat{c}_j z^j$ with maximal index $r\in[0,s]$ satisfying $\widehat{c}_r\ne 0$, if $r=0$ then $S$ is nilpotent so $\alpha_0=0$ and both criteria reject. If $r\ge 1$, the positive-sign adjugate test ($\widehat{c}_r\ne 0 \land \widehat{r}_r=0$) holds iff $e_1\T\in\im(S^s)$, which restricted to $W_t$ holds iff $\alpha_0\ne 0$.

\paragraph{Part (3). Commutators of complementary projections.}
Suppose every variable $j\in[n]$ satisfies $R_j(0)\oplus R_j(1)=\F_p^{d_{\mathrm{red}}}$, defining the idempotent projection $\Pi_j\in\F_p^{d_{\mathrm{red}}\times d_{\mathrm{red}}}$ onto $R_j(1)$ along $R_j(0)$.
Write $\Pi_j^{(1)}:=\Pi_j$ and $\Pi_j^{(0)}:=I-\Pi_j$, so for every $x\in\{0,1\}^n$ the active row space is $R(x):=\Row(A_{\mathrm{red}}(x))=\sum_{j=1}^n\Row(\Pi_j^{(x_j)})$.
Since $[I,\Pi_j]=0$, replacing $\Pi_i$ by $I-\Pi_i$ negates $[\Pi_i,\Pi_j]$, so for every $x\in\{0,1\}^n$ and every pair $(i,j)$,
\[
[\Pi_i,\Pi_j] = \pm\big(\Pi_i^{(x_i)}\Pi_j^{(x_j)} - \Pi_j^{(x_j)}\Pi_i^{(x_i)}\big).
\]
For any row vector $v\T$, both $(v\T\Pi_i^{(x_i)})\Pi_j^{(x_j)}\in\Row(\Pi_j^{(x_j)})$ and $(v\T\Pi_j^{(x_j)})\Pi_i^{(x_i)}\in\Row(\Pi_i^{(x_i)})$ lie in $R(x)$, whence $\Row([\Pi_i,\Pi_j])\subseteq R(x)$ for all $x\in\{0,1\}^n$.
By induction on word length in the algebra $\mathcal{A}(\Pi)$ generated by $\{\Pi_1,\dots,\Pi_n\}$ (since right-multiplying a vector $w\T\in R(x)$ by $\Pi_k$ equals either $w\T\Pi_k^{(x_k)}\in R(x)$ or $w\T - w\T\Pi_k^{(x_k)}\in R(x)$), the entire commutator ideal subspace $U_{\mathrm{comm}}:=\sum_{i,j}\Row([\Pi_i,\Pi_j]\cdot\mathcal{A}(\Pi))$ is contained in $\bigcap_{x\in\{0,1\}^n} R(x)$.
Quotienting by $U_{\mathrm{comm}}$ (at $0$ gates) yields commuting idempotent projections $\overline{\Pi}_1,\dots,\overline{\Pi}_n$ on $Q:=\F_p^{d_{\mathrm{red}}}/U_{\mathrm{comm}}$ of dimension $d_{\mathrm{ab}}:=\dim Q\le d_{\mathrm{red}}$.
The $2^n$ mutually orthogonal idempotents $P_a:=\prod_{j=1}^n\overline{\Pi}_j^{(a_j)}$ ($a\in\{0,1\}^n$) sum to $I_Q$ and decompose $Q=\bigoplus_{a\in\{0,1\}^n} Q_a$ ($Q_a:=\Row(P_a)$).
For each $x\in\{0,1\}^n$, $\overline{R}(x)=\sum_{j=1}^n\Row(\overline{\Pi}_j^{(x_j)})$ equals $\bigoplus_{a\ne\bar{x}} Q_a$ (where $\bar{x}$ is the bitwise complement of $x$).
The program can reject $x$ only if $Q_{\bar{x}}\ne\{0\}$. Since $\dim Q=d_{\mathrm{ab}}$, at most $d_{\mathrm{ab}}\le d_{\mathrm{red}}\le d$ strings $x$ have $Q_{\bar{x}}\ne\{0\}$, so $|\mathcal{X}_{\mathrm{rej}}|\le d_{\mathrm{ab}}\le d$.
To compute $\mathcal{X}_{\mathrm{rej}}$ in polynomial time (Axiom~(A1)), we maintain a list $\mathcal{L}_j$ of nonzero joint eigenspaces labeled by prefixes $a_{1..j}\in\{0,1\}^j$. Initialize $\mathcal{L}_0:=\{(Q,\emptyset)\}$. At step $j=1,\dots,n$, split each $(V,a_{1..j-1})\in\mathcal{L}_{j-1}$ into $V\overline{\Pi}_j$ (label $a_{1..j-1}1$) and $V(I-\overline{\Pi}_j)$ (label $a_{1..j-1}0$) and discard zero subspaces.
Because the subspaces in $\mathcal{L}_j$ remain direct-sum components of $Q$, we have $|\mathcal{L}_j|\le d_{\mathrm{ab}}$ at every step $j\in[n]$, yielding all nonzero $Q_a$ (and hence all $x^{(r)}=\bar{a}\in\mathcal{X}_{\mathrm{rej}}$ for which $e_1\T\bmod U_{\mathrm{comm}}\notin\bigoplus_{b\ne a}Q_b$) in $O(n d_{\mathrm{ab}}^3)$ field operations.
Each rejecting input $x^{(r)}\in\mathcal{X}_{\mathrm{rej}}$ is excluded by a single disjunction $\bigvee_{j=1}^n(x_j\ne x^{(r)}_j)$ of $n$ single-variable gates, yielding a CNF with at most $d$ clauses. It compiles without error into \textsf{FoldVecBlock-K}$(1,1)$ with $H_*=1$ and $D\le nd=O(m)$ vertices.

\paragraph{Part (4a). Evaluation at a fixed rank.}
Fix $M_{\mathrm{red}}\in\F_p^{\mu\times d}$ and rank $k\in[\min(\mu,d)]$.
Set $D_\mu(u):=\diag(u^1,\dots,u^\mu)$, $D_d(u):=\diag(u^1,\dots,u^d)$, and $S(u):=D_d(u)A_{\mathrm{red}}(x)\T D_\mu(u)A_{\mathrm{red}}(x)\in\F_p[u]^{d\times d}$ where $A(x):=A_{\mathrm{red}}(x)$.
As in part~(1c), define $\widehat{F}_{S(u)}(z)=\det(I_d+zS(u))=1+\sum_{j=1}^d\widehat{c}_j(S(u))z^j$, with $\widehat r_0=e_1\T$ and $\widehat r_j=\widehat c_j e_1\T-\widehat r_{j-1}S(u)$. Fix $u_0\in\F_p^*$. The test accepts when $\widehat c_k(S(u_0))\ne0$ and $\widehat r_k(S(u_0))=0$. In that case $\widehat r_{k-1}S(u_0)=\widehat c_k e_1\T$, so
\[
 e_1\T=(\widehat c_k^{-1}\widehat r_{k-1})S(u_0)\in\Row(S(u_0))\subseteq\Row(A(x)).
\]
Thus acceptance is sound for every evaluation point.
Conversely, suppose $\rk(A(x))=k$ and $e_1\T\in\Row(A(x))$.
Factor $A(x)=CR$ with $C\in\F_p^{\mu\times k}, R\in\F_p^{k\times d}$ of full rank $k$, and put $G(u):=R D_d(u)R\T C\T D_\mu(u)C\in\F_p[u]^{k\times k}$.
By Sylvester's identity, $\widehat{F}_{S(u)}(z)=\det(I_k+zG(u))$, so $\widehat{c}_k(S(u))=\det(G(u))$, and whenever $\widehat{c}_k(S(u_0))\ne 0$, Cayley--Hamilton on $G(u_0)$ yields $\widehat{r}_k(S(u_0))=0$ (acceptance) as in Part~(1c).
Applying Cauchy--Binet to $\widehat{c}_k(S(u))=\sum_{|J|=k}\det(S(u)_{J,J})$ gives
\[
\widehat{c}_k(S(u)) = \sum_{\substack{I\subseteq[\mu],\, |I|=k \\ J\subseteq[d],\, |J|=k}} u^{\sum_{i\in I} i + \sum_{c\in J} c}\, \det(A(x)_{I,J})^2.
\]
Let $I^*=\{i^*_1<\dots<i^*_k\}\subseteq[\mu]$ be the greedy row basis obtained by scanning rows $1,\dots,\mu$ in increasing order and adding row $i$ iff it increases rank.
For \emph{every} row basis $I=\{i_1<\dots<i_k\}$ of $A(x)$ and every $r\in[k]$, we must have $i^*_r\le i_r$: otherwise $\{i_1,\dots,i_r\}\subseteq\{1,\dots,i^*_r-1\}$ would imply $\rk(\{1,\dots,i^*_r-1\})\ge r$, contradicting the greedy choice of $i^*_r$ after only $r-1$ basis elements.
Hence every basis $I\ne I^*$ satisfies $\sum_{i\in I} i > \sum_{i\in I^*} i$ strictly.
Analogously, the greedy column basis $J^*\subseteq[d]$ satisfies $\sum_{c\in J} c > \sum_{c\in J^*} c$ for every column basis $J\ne J^*$.
Since $I^*$ is a row basis and $J^*$ is a column basis of $A(x)$, their intersection submatrix $A(x)_{I^*,J^*}$ is nonsingular ($\det(A(x)_{I^*,J^*})\ne 0$).
Therefore the lowest-degree monomial $u^{\sum I^*+\sum J^*}$ in $\widehat{c}_k(S(u))$ appears with the \emph{unique} nonzero coefficient $\det(A(x)_{I^*,J^*})^2\ne 0$, so $\widehat{c}_k(S(u))\not\equiv 0$ in $\F_p[u]$.
Finally, every $(I,J)$ has exponent between $e_{\min}:=2\sum_{r=1}^k r = k(k+1)$ and $e_{\max}:=\sum_{r=0}^{k-1}(\mu-r)+\sum_{r=0}^{k-1}(d-r) = k(\mu+d-k+1)$, so $Q_k(u):=u^{-e_{\min}}\widehat{c}_k(S(u))$ is a nonzero polynomial of degree at most $e_{\max}-e_{\min}=k(\mu+d-2k)=N_k-1$.
Since $p>N_k$, at least one nonzero point $u_0\in\{1,\dots,N_k\}\subseteq\F_p^*$ satisfies $Q_k(u_0)\ne 0$, hence $\widehat{c}_k(S(u_0))\ne 0$ and the rank-$k$ test accepts deterministically.

\paragraph{Part (4b). A linear-size representation of $K_k^*$.}
For $k\ge 2$ and $2k+1$ Boolean variables $(x_1,\dots,x_k,y_1,\dots,y_k,z)$, the predicate $f_{K_k^*}(x,y,z)=1\iff (\rk\binom{x}{y}=2)\lor(z=1)\iff (x\ne 0\land y\ne 0\land x\ne y)\lor(z=1)$ holds iff $z=1$ or there exists an ordered pair $i\ne j$ satisfying $(x_i=1\land y_j=1\land x_j=0)$ or $(x_i=1\land y_j=1\land y_i=0)$ ($2k(k-1)$ three-literal conjunctions).
Allocating target column $0$ plus two fresh columns $(c_1,c_2)$ per conjunction (rows $L_1\mapsto e_0-e_{c_1}, L_2\mapsto e_{c_1}-e_{c_2}, L_3\mapsto e_{c_2}$) plus one row $(z=1)\mapsto e_0$ yields an explicit forward span program $K_k^*$ with $m=6k(k-1)+1$ rows and $d=4k(k-1)+1$ columns.
Over $\F_p$ with $p>2$, the triangular recurrence
\begin{align*}
p_1 &= \prod_{i=1}^k(1-x_i) \ \ (k\text{ gates}), \qquad X_v = 1-p_1, \\
p_2 &= X_v\prod_{i=1}^k(1-y_i) \ \ (k\text{ gates}), \qquad XY_v = X_v - p_2, \\
w &= XY_v\prod_{i=1}^k\big(1-x_i-y_i+2x_i y_i\big) \ \ (3k\text{ gates: }x_i w, y_i w, y_i(x_i w)), \\
\mathsf{out} &= (XY_v-w) + z\big(1-(XY_v-w)\big) \ \ (1\text{ gate}),
\end{align*}
computes $f_{K_k^*}(x,y,z)\in\{0,1\}$ without error using $H_*=1$ and $D=k+k+3k+1=5k+1$ vertices.
\qed

\section{Proof of Theorem~\ref{thm:main3}}
\label{app:thm3}

\subsection{The universal matrix lower bound}

\paragraph{Proof of Lemma~\ref{lem:affine-gl}.}
The affine space $I_s+\mathcal B$ lies in $\GL_s(\F)$, so the bound of de~Seguins~Pazzis~\cite[Theorem~1]{dSP13} gives $\dim\mathcal B\le\binom{s}{2}$. This holds over every field, including $\F_2$, with no nilpotency assumption. Strictly upper-triangular matrices attain equality. See~\cite{dSP12} for the extension to spaces with a prescribed lower bound on rank.
\qed

\paragraph{Proof of Lemma~\ref{lem:cb-jacobi}.}
Since $V(A) = [I_h\mid 0]\widetilde{M}(A)^{-1}Y$ where $\widetilde{M}(A):=M(A)\T\in\GL_W(\F_p)$, for any $r\in[h]$ and any $r$-subsets $I\subseteq[h], J\subseteq[s+1]$, the Cauchy--Binet formula gives
\[
\det\big(V(A)_{I,J}\big) = \sum_{K\subseteq[W],\, |K|=r} \det\big((\widetilde{M}(A)^{-1})_{I,K}\big)\cdot \det\big(Y_{K,J}\big).
\]
By Jacobi's complementary minor identity on $\widetilde{M}(A)^{-1}$, each $r\times r$ minor satisfies
\[
\det\big((\widetilde{M}(A)^{-1})_{I,K}\big) = \frac{\pm\det\big(\widetilde{M}(A)_{\overline{K},\,\overline{I}}\big)}{\det\widetilde{M}(A)},
\]
with a \emph{single} power of $\det\widetilde{M}(A)$ in the denominator.
Setting $N_{I,J}(A):=\sum_{|K|=r}\pm\det(\widetilde{M}(A)_{\overline{K},\overline{I}})\det(Y_{K,J})$, we obtain the single-denominator identity $\det(V(A)_{I,J})=N_{I,J}(A)/\det\widetilde{M}(A)$.
Because the first $h$ columns of $\widetilde{M}(A)$ are constant $\binom{I_h}{0}$ and only the last $D=W-h$ columns are affine of degree $\le 1$ in $A$, every minor of $\widetilde{M}(A)$—and hence both $\det\widetilde{M}(A)$ and $N_{I,J}(A)$—has total degree at most $D=W-h$ in the entries of $A$.
\qed

\paragraph{Proof of Lemma~\ref{lem:ff-transfer}.}
Assume $p>4d^7$ and $D_{\mathrm{tot}}=\sum_{\beta=1}^B D_\beta < \frac{d(d+1)(d+2)}{6}$ (where $D_\beta:=W_\beta-h_\beta$).
First observe that every branch $\beta$ with $D_\beta=0$ has $M_\beta(A)=I_{h_\beta}$ and $V_\beta(A)=Y_\beta$ constant. By zero false acceptance on $A=0$, a branch with $D_\beta=0$ rejects every input and can be discarded.
Thus every active branch has $D_\beta\ge 1$, so the number of active branches satisfies $B\le D_{\mathrm{tot}} < \frac{d(d+1)(d+2)}{6}$.
If $d=1$, this inequality forces $D_{\mathrm{tot}}=0$, contradicting acceptance on $\mathcal A_1$. Hence $d\ge2$ and $p>512$. For $d=2$ we have $D_\beta,B\le3$, so $8D_\beta B\le72<p$. For $d\ge3$, the bound $d(d+1)(d+2)/6\le d^3$ gives $8D_\beta B<8d^6<4d^7<p$. In both cases $2D_\beta/p+3/(p-1)<1$.
For each branch $\beta$, since $\det\widetilde{M}_\beta(A)\ne 0$ for all $A\in\F_p^{d\times d}$, the polynomial $\det\widetilde{M}_\beta$ does not vanish identically on $\mathcal{Y}_{s-1}(\overline{\F_p})$ or on $\im(\psi_s(\overline{\F_p}))$. Hence $V_\beta(A)=[v_\beta^{(0)}(A)\mid V_\beta^B(A)]$ is well-defined over the rational-function fields $\overline{\F_p}(C,R)$ and $\overline{\F_p}(u,C',R')$ (equivalently on the Zariski-open domain $\{\det\widetilde{M}_\beta\ne 0\}$).
At any $A\in\F_p^{d\times d}$, $\mathcal{S}_\beta$ accepts $A$ iff $\rk(V_\beta(A)) = \rk(V_\beta^B(A))+1$.

Fix rank $s\in[d]$ such that $\bigcup_{\beta=1}^B\mathcal{S}_\beta$ accepts at least half of $\mathcal{A}_s(\F_p)$.
We use two degree-$2$ flat polynomial parameterizations:
\begin{enumerate}
    \item \emph{Lower-rank parameterization $\phi_{s-1}$.}
    If $s=1$, $\mathcal{Y}_0(\overline{\F_p})=\{0\}$ consists solely of the rejecting matrix $A=0$, where $\rk(V_\beta(0))=\rk(V_\beta^B(0))$ trivially by zero false acceptance.
    For $s\ge 2$, define $\phi_{s-1}:\overline{\F_p}^{d\times(s-1)}\times\overline{\F_p}^{(s-1)\times d}\to\mathcal{Y}_{s-1}(\overline{\F_p})$ by $\phi_{s-1}(C,R):=CR$ (surjective onto $\mathcal{Y}_{s-1}(\overline{\F_p})$).
    On the finite flat space $\F_p^{d\times(s-1)}\times\F_p^{(s-1)\times d}$, define the event $\mathcal{E}_{\mathrm{rej},s-1}:=\{\rk(R_{:,2:d})=s-1\}$.
    Whenever $(C,R)\in\mathcal{E}_{\mathrm{rej},s-1}$, we claim $e_1\T\notin\Row(CR)$: if $v\T CR=e_1\T$, putting $u\T:=v\T C$ gives $u\T R_{:,2:d}=0$, forcing $u=0$ since $\rk(R_{:,2:d})=s-1$, contradicting $u\T R=e_1\T$.
    Moreover, since $R_{:,2:d}$ is uniform in $\F_p^{(s-1)\times(d-1)}$ ($s-1\le d-1$),
    \[
    \Prb[\mathcal{E}_{\mathrm{rej},s-1}] = \prod_{i=0}^{s-2}(1-p^{-(d-1-i)}) > 1 - \frac{1}{p-1}.
    \]
    For any branch $\beta$, define the generic (maximum) ranks over $\overline{\F_p}(C,R)$:
    \[
    r_s':=\rk_{\overline{\F_p}(C,R)}\big(V_\beta(CR)\big), \qquad r_s'^B:=\rk_{\overline{\F_p}(C,R)}\big(V_\beta^B(CR)\big),
    \]
    attained on the rational-function domain $\mathcal{Y}_{s-1}(\overline{\F_p})\cap\{\det\widetilde{M}_\beta\ne 0\}$.
    Suppose for contradiction that $r_s' = r_s'^B + 1$.
    Then there exists an $r_s'\times r_s'$ minor numerator $N_{I,J}(CR)$ of $V_\beta(CR)$ that is not identically zero as a polynomial in $(C,R)$ (of total degree $\le 2D_\beta$ by Lemma~\ref{lem:cb-jacobi}), yet vanishes at every $(C,R)\in\mathcal{E}_{\mathrm{rej},s-1}$ (because $CR$ rejects, forcing $\rk(V_\beta(CR))=\rk(V_\beta^B(CR))\le r_s'^B < r_s'$).
    By the Schwartz--Zippel lemma~\cite{Schwartz80,Zippel79} on the flat space $(C,R)$, $\Prb[N_{I,J}(CR)=0]\le 2D_\beta/p$.
    Since $2D_\beta/p + 1/(p-1) < 1$, this contradicts $\mathcal{E}_{\mathrm{rej},s-1}\subseteq\{N_{I,J}(CR)=0\}$.
    Hence the generic (maximum) ranks satisfy $r_s' = r_s'^B$ on $\mathcal{Y}_{s-1}(\overline{\F_p})\cap\{\det\widetilde{M}_\beta\ne 0\}$ (so every $(r_s'^B+1)\times(r_s'^B+1)$ minor numerator vanishes identically on all of $\mathcal{Y}_{s-1}(\overline{\F_p})$, including accepting points in $\mathcal{Y}_{s-1}$).

    \item \emph{Rank-$s$ accepting parameterization $\psi_s$.}
    Define $\psi_s:\overline{\F_p}^d\times\overline{\F_p}^{d\times(s-1)}\times\overline{\F_p}^{(s-1)\times(d-1)}\to\overline{\F_p}^{d\times d}$ by
    \[
    \psi_s(u,C',R') := u e_1\T + C' [0 \mid R'] = [\, u \ \mid\ C'R' \,].
    \]
    First note that $\mathcal{Y}_{s-1}(\overline{\F_p}) \subseteq \im(\psi_s(\overline{\F_p}))$: for any $A=[a_1\mid A_2]\in\mathcal{Y}_{s-1}(\overline{\F_p})$, $\rk(A_2)\le\rk(A)\le s-1$, so $A_2=C'R'$ for some $(C',R')$ and $A=\psi_s(a_1,C',R')$.
    Next, on the finite flat space $\F_p^d\times\F_p^{d\times(s-1)}\times\F_p^{(s-1)\times(d-1)}$, define $\mathcal{E}_{\mathrm{acc},s}:=\{\rk(C')=s-1 \land \rk(R')=s-1 \land u\notin\Col(C')\}$.
    For every $(u,C',R')\in\mathcal{E}_{\mathrm{acc},s}$, $\rk(C'R')=s-1$ and $u\notin\Col(C')=\Col(C'R')$, so $\rk(\psi_s)=s$ and any $v\in\F_p^d$ with $v\T C'=0, v\T u=1$ satisfies $v\T\psi_s=e_1\T$, i.e.\ $\psi_s(u,C',R')\in\mathcal{A}_s(\F_p)$.
    Conversely, for every $A=[a_1\mid A_2]\in\mathcal{A}_s(\F_p)$, we have $\rk(A_2)=s-1$ and $a_1\notin\Col(A_2)$, so the preimage $\psi_s^{-1}(A)\cap\mathcal{E}_{\mathrm{acc},s}$ consists of $u=a_1$ and all rank-$(s-1)$ factorizations $C'R'=A_2$—whose cardinality is \emph{identically $|\GL_{s-1}(\F_p)|$}, independent of $A$.
    Thus $\psi_s|_{\mathcal{E}_{\mathrm{acc},s}}$ pushes the uniform distribution on $\mathcal{E}_{\mathrm{acc},s}$ forward to the \emph{uniform distribution on $\mathcal{A}_s(\F_p)$}.
    Moreover, since $d\ge 2\implies p>512\ge 7$, a union bound gives
    \[
    \Prb[\mathcal{E}_{\mathrm{acc},s}] \ge 1 - \frac{1}{p-1} - \frac{1}{p-1} - \frac{1}{p} > 1 - \frac{3}{p-1} \ge \frac{1}{2}.
    \]

    \item \emph{Strict generic rank jump and rational witness $A_0\in\mathcal{A}_s(\F_p)$.}
    Since $\bigcup_{\beta=1}^B\mathcal{S}_\beta$ accepts $\ge 1/2$ of $\mathcal{A}_s(\F_p)$, by pigeonhole some active branch $\beta_s\in[B]$ accepts at least a $\frac{1}{2B}$ fraction of $\mathcal{A}_s(\F_p)$, hence at least $\frac{1}{2B}\Prb[\mathcal{E}_{\mathrm{acc},s}] > \frac{1}{4B}$ of the flat space $(u,C',R')$.
    Let $r_s:=\rk_{\overline{\F_p}(u,C',R')}(V_{\beta_s}(\psi_s))$ and $r_s^B:=\rk_{\overline{\F_p}(u,C',R')}(V_{\beta_s}^B(\psi_s))$ be the generic ranks over $\overline{\F_p}(u,C',R')$.
    If $r_s=r_s^B$, choose a nonzero $r_s^B\times r_s^B$ minor numerator $N^B_{I_0,J_0}(\psi_s)$ of $V_{\beta_s}^B(\psi_s)$ (degree $\le 2D_{\beta_s}$ in $(u,C',R')$). Whenever $N^B_{I_0,J_0}(\psi_s)\ne 0$, $\rk(V_{\beta_s}^B(\psi_s))=r_s^B=r_s\ge\rk(V_{\beta_s}(\psi_s))$, so $\beta_s$ rejects.
    By Schwartz--Zippel, $\beta_s$ can accept at most a $\frac{2D_{\beta_s}}{p}$ fraction of $(u,C',R')$.
    Yet $8D_{\beta_s} B < p$ implies $\frac{2D_{\beta_s}}{p} < \frac{1}{4B}$, a contradiction.
    Hence $r_s = r_s^B + 1$ strictly.
    Because $\mathcal{Y}_{s-1}(\overline{\F_p})\subseteq\im(\psi_s(\overline{\F_p}))$ and $\det\widetilde{M}_{\beta_s}$ does not vanish identically on $\mathcal{Y}_{s-1}(\overline{\F_p})$, we have $r_s'^B\le r_s^B$, so combining Step~1 and Step~3 gives
    \[
    r_s' = r_s'^B \le r_s^B = r_s - 1 < r_s.
    \]
    Therefore every $r_s\times r_s$ minor numerator $N_{I,J}(A)$ of $V_{\beta_s}(A)$ vanishes identically on all of $\mathcal{Y}_{s-1}(\overline{\F_p})$, while some $r_s\times r_s$ minor numerator $N_{I_+,J_+}(\psi_s(u,C',R'))$ is not identically zero.
    Finally, by Schwartz--Zippel, $\Prb[N_{I_+,J_+}(\psi_s)=0] \le 2D_{\beta_s}/p$, and since $\frac{2D_{\beta_s}}{p} + \frac{3}{p-1} < 1$, there exists $(u_0,C'_0,R'_0)\in\mathcal{E}_{\mathrm{acc},s}$ whose image $A_0:=\psi_s(u_0,C'_0,R'_0)\in\mathcal{A}_s(\F_p)$ satisfies $N_{I_+,J_+}(A_0)\ne 0$.
\end{enumerate}
\qed

\paragraph{Proof of Theorem~\ref{thm:main3}(1).}
Assign stratum weights $w_s:=\frac{s(s+1)}{2}$ ($s\in[d]$), with $\sum_{s=1}^d w_s = \frac{d(d+1)(d+2)}{6}$.
For each $s\in[d]$, since every $A\in\mathcal{A}_s(\F_p)$ has miss probability $\le\ep$ over compiler tape $\omega$, averaging over $A\gets\mathcal{A}_s(\F_p)$ gives $\E_\omega[\mathrm{miss}_s(\omega)]\le\ep$, so $\Prb_\omega[\mathrm{miss}_s(\omega)>1/2] \le 2\ep$ by Markov's inequality.
Defining $S_{\mathrm{good}}(\omega):=\{s\in[d]: \mathrm{miss}_s(\omega)\le 1/2\}$, linearity of expectation gives $\E_\omega[\sum_{s\in S_{\mathrm{good}}(\omega)} w_s] \ge (1-2\ep)\frac{d(d+1)(d+2)}{6}$.
Fix a tape $\omega^*$ achieving at least the expectation. Since $\ep<1/2$, $S_{\mathrm{good}}(\omega^*)\ne\emptyset$, so at least $B\ge 1$ active branches exist (each with $h_\beta\ge 1$, whence $\sum_\beta h_\beta\ge B\ge 1$).
If $D_{\mathrm{tot}}\ge\frac{d(d+1)(d+2)}{6}$, then $D_{\mathrm{tot}}\ge(1-2\ep)\frac{d(d+1)(d+2)}{3H_*(H_*+1)}$ (since $\frac{1-2\ep}{3H_*(H_*+1)}\le\frac{1}{6}$ for $H_*\ge 1$), $W_{\mathrm{tot}}=D_{\mathrm{tot}}+\sum_\beta h_\beta\ge 1+D_{\mathrm{tot}}$, and $|\SK|=4D_{\mathrm{tot}}+2\sum_\beta h_\beta+2B\ge 4D_{\mathrm{tot}}+4$ all hold immediately (Eqs.~\eqref{eq:thm3-dtot}--\eqref{eq:thm3-sk}).
Otherwise assume $D_{\mathrm{tot}}<\frac{d(d+1)(d+2)}{6}$, so Lemma~\ref{lem:ff-transfer} applies.

For every $s\in S_{\mathrm{good}}(\omega^*)$, Lemma~\ref{lem:ff-transfer} yields $(\beta_s, r_s, I_+, J_+, A_0)$ with $A_0\in\mathcal{A}_s(\F_p)$ and $N_{I_+,J_+}(A_0)\ne 0$.
Let $P_0:=[I_{h_{\beta_s}}\mid 0]_{I_+,:}\widetilde{M}_{\beta_s}(A_0)^{-1}\in\F_p^{r_s\times W_{\beta_s}}$, and define the linear subspace
\[
\mathcal{K}_s := \big\{X\in\F_p^{d\times d} : P_0\big(\widetilde{M}_{\beta_s}(A_0+X) - \widetilde{M}_{\beta_s}(A_0)\big) = 0\big\}.
\]
Because the first $h_{\beta_s}$ columns of $\widetilde{M}_{\beta_s}(A)$ are constant $\binom{I_{h_{\beta_s}}}{0}$, the difference $\Delta\widetilde{M}_{\beta_s}(X)$ vanishes on its first $h_{\beta_s}$ columns, so $P_0\Delta\widetilde{M}_{\beta_s}(X)$ has at most $r_s(W_{\beta_s}-h_{\beta_s})=r_s D_{\beta_s}$ nonzero coordinates. Hence $\mathrm{codim}(\mathcal{K}_s)\le r_s D_{\beta_s}$.
For every $X\in\mathcal{K}_s$, $P_0\widetilde{M}_{\beta_s}(A_0+X)=P_0\widetilde{M}_{\beta_s}(A_0)=[I_{h_{\beta_s}}\mid 0]_{I_+,:}$, which implies $[I_{h_{\beta_s}}\mid 0]_{I_+,:}\widetilde{M}_{\beta_s}(A_0+X)^{-1}=P_0$ and hence $[V_{\beta_s}(A_0+X)]_{I_+,J_+}=P_0(Y_{\beta_s})_{:,J_+}=[V_{\beta_s}(A_0)]_{I_+,J_+}$, which is nonsingular.
Therefore $N_{I_+,J_+}(A_0+X)\ne 0$, which by Lemma~\ref{lem:ff-transfer}(1) forces $A_0+X\notin\mathcal{Y}_{s-1}(\overline{\F_p})$, i.e.\ $\rk(A_0+X)\ge s$ for every $X\in\mathcal{K}_s$.
Writing $A_0 = P\bigl(\begin{smallmatrix}I_s&0\\0&0\end{smallmatrix}\bigr)Q$ ($P,Q\in\GL_d(\F_p)$) and intersecting $\mathcal{K}_s$ with the $s^2$-dimensional subspace $\{P\bigl(\begin{smallmatrix}B&0\\0&0\end{smallmatrix}\bigr)Q : B\in\F_p^{s\times s}\}$ produces a linear subspace $\mathcal{B}_s\subseteq\F_p^{s\times s}$ of dimension $\ge s^2 - r_s D_{\beta_s}$ such that $\det(I_s+B)\ne 0$ for all $B\in\mathcal{B}_s$.
By Lemma~\ref{lem:affine-gl}, $s^2 - r_s D_{\beta_s}\le\dim(\mathcal{B}_s)\le\frac{s(s-1)}{2}$, giving
\begin{equation}
\label{eq:rs-dbeta}
r_s D_{\beta_s} \ge \frac{s(s+1)}{2} = w_s \qquad (\forall\, s\in S_{\mathrm{good}}(\omega^*)).
\end{equation}
Now partition $S_{\mathrm{good}}(\omega^*)$ by branch into $S_\beta:=\{s\in S_{\mathrm{good}}(\omega^*):\beta_s=\beta\}$.
For any $s_1<s_2$ in $S_\beta$, the witness $A_0(s_1)\in\mathcal{A}_{s_1}(\F_p)\subseteq\mathcal{Y}_{s_2-1}(\overline{\F_p})$ satisfies $\rk(V_\beta(A_0(s_1)))\ge r_{s_1}$, whereas by Lemma~\ref{lem:ff-transfer}(1) every matrix in $\mathcal{Y}_{s_2-1}(\overline{\F_p})$ has $\rk(V_\beta(A))\le r_{s_2}-1$. Hence $r_{s_1} < r_{s_2}$ strictly.
Because $1\le r_s\le h_\beta\le H_*$ are strictly increasing on $S_\beta$, we have:
\begin{itemize}
    \item $h_\beta\ge |S_\beta|$ for every branch $\beta$, so $\sum_\beta h_\beta \ge |S_{\mathrm{good}}(\omega^*)|$,
    \item $\sum_{s\in S_\beta} r_s \le \frac{h_\beta(h_\beta+1)}{2}\le\frac{H_*(H_*+1)}{2}$ in general, AND $\sum_{s\in S_\beta} r_s \le c_0 H_*$ whenever $|S_\beta|\le c_0$.
\end{itemize}
Summing Eq.~\eqref{eq:rs-dbeta} over $s\in S_\beta$ and then over all $\beta\in[B]$ yields
\[
D_{\mathrm{tot}}\cdot\frac{H_*(H_*+1)}{2} \ge \sum_{\beta=1}^B D_\beta\sum_{s\in S_\beta} r_s \ge \sum_{s\in S_{\mathrm{good}}(\omega^*)} w_s \ge (1-2\ep)\frac{d(d+1)(d+2)}{6},
\]
proving Eq.~\eqref{eq:thm3-dtot}, and substituting $|\SK|=\sum_\beta(4W_\beta-2h_\beta+2)=4D_{\mathrm{tot}}+2\sum_\beta h_\beta+2B$ yields Eq.~\eqref{eq:thm3-sk} directly.
Replacing $\frac{H_*(H_*+1)}{2}$ by $c_0 H_*$ when $|S_\beta|\le c_0$ yields the bounded-strata bound $D_{\mathrm{tot}}\ge (1-2\ep)\frac{d(d+1)(d+2)}{6c_0 H_*}$ identically.
\qed

\subsection{Guarded lookup tables}

\paragraph{The span program.}
Label coordinates of $\F_p^{d_{\mathrm{guard}}}$ by: value-chain coordinates $e_0,\dots,e_b$ (with target $e_0$), binary-tree internal/leaf nodes ($e_b$ is root, $2N-1$ nodes total with leaves $\mathsf{leaf}_0,\dots,\mathsf{leaf}_{N-1}$), column indicators $c_0,\dots,c_{N-1}$, and $t(t-1)$ guard coordinates $\{g_{j,j'}: j,j'\in[t], j\ne j'\}$.
The rows fall into five groups.
\begin{enumerate}
    \item \emph{$2b$ value-chain rows.} For $r\in[0,b)$, $(z_r=0)\mapsto e_r-e_{r+1}$ and $(z_r=1)\mapsto e_r-e_{r+1}+2^r\sum_{\ell=0}^{N-1}c_\ell$.
    \item \emph{$2(N-1)$ row-address tree rows.} For each internal node $v\in[1,N-1]$ at depth $\delta$ and bit $\epsilon\in\{0,1\}$, $(u_\delta=\epsilon)\mapsto \mathsf{node}_v-\mathsf{node}_{2v+\epsilon}$.
    \item \emph{$tN$ guarded table rows.} For each $j\in[t]$ and $i\in[0,N)$, $(e_j=1)\mapsto \mathsf{leaf}_i - \sum_{\ell=0}^{N-1} T^{(j)}(i,\ell)c_\ell + \sum_{j'\ne j}g_{j,j'}$.
    \item \emph{$aN$ column-clearing rows.} For each $\ell\in[0,N)$ and bit $r\in[0,a)$, $(v_r = 1-\ell_r)\mapsto c_\ell$.
    \item \emph{$t(t-1)$ guard-clearing rows.} For each $j\ne j'$, $(e_{j'}=0)\mapsto g_{j,j'}$.
\end{enumerate}
\emph{Correctness for all selector weights.}
Let $(e,u,v,z)\in\{0,1\}^{n_0}$.
The unique active value-chain path from $e_0$ to $e_b$ and active tree path from $e_b$ to $\mathsf{leaf}_u$ force any row combination producing $e_0$ to place total weight $1$ on $\mathsf{leaf}_u$ and total weight $0$ on $\mathsf{leaf}_i$ for every $i\ne u$. Let $\beta_{j,i}$ be the coefficient of table row $(j,i)$ (for active $j$ with $e_j=1$). Thus $\sum_{j\text{ active}}\beta_{j,u}=1$ and $\sum_{j\text{ active}}\beta_{j,i}=0$ for all $i\ne u$.
\begin{itemize}
    \item If $\sum_j e_j = 0$, no table row is active, contradicting $\sum_j\beta_{j,u}=1$.
    \item If $\sum_j e_j\ge 2$ (say $e_{j_1}=e_{j_2}=1$), then for every active $j$, pick $j'\ne j$ with $e_{j'}=1$: the guard-clearing row $(e_{j'}=0)\mapsto g_{j,j'}$ is INACTIVE, so $g_{j,j'}$ appears ONLY in table rows $(j,i)$ ($i\in[0,N)$) with coefficient $+1$. Cancelling $g_{j,j'}$ forces $\sum_{i=0}^{N-1}\beta_{j,i}=0$ for every active $j$. Summing over all active $j$ gives $0=\sum_{j\text{ active}}\sum_{i=0}^{N-1}\beta_{j,i}=\sum_{i=0}^{N-1}(\sum_{j\text{ active}}\beta_{j,i})=1+0=1$, contradiction. Hence $\mathcal{P}_{\mathrm{LUT}}^{\mathrm{guard}}$ rejects every selector of weight $\ne 1$.
    \item If $\sum_j e_j=1$ (unique $j^*$ with $e_{j^*}=1$), all guard coordinates $g_{j^*,j'}$ ($j'\ne j^*$) are cleared by active rows $(e_{j'}=0)$, all $c_\ell$ ($\ell\ne v$) are cleared by active column-clearing rows, and the unique remaining coefficient on $c_v$ is $Z - T^{(j^*)}(u,v)\pmod p$, which vanishes iff $T^{(j^*)}(u,v)=Z$ (since $0\le Z, T^{(j^*)}(u,v) < 2^b\le p$).
\end{itemize}

\paragraph{The folded representation.}
Use $1$ root $v_0=1$, $(N-1)$ row-selector tree vertices computing the $N$ one-hot row indicators $\mathbf{1}[u=i]$ ($i\in[0,N)$) as linear combinations of vertices, $N$ full-variable table vertices $y_\ell := \sum_{j=1}^t e_j \sum_{i=0}^{N-1} T^{(j)}(i,\ell)\mathbf{1}[u=i]$ ($\ell\in[0,N)$), $(N-1)$ column-selector binary merge vertices folding $-Z = -\sum_{r=0}^{b-1}2^r z_r$ directly into the top merge vertex $v_{\mathrm{top}} = \sum_{j=1}^t e_j T^{(j)}(u,v) - Z$, and $1$ selector-weight vertex $v_{\mathrm{wt}} = \sum_{j=1}^t e_j - 1$.
The vertex count is $W = 1+(N-1)+N+(N-1)+1 = 3N$ ($|\SK|=4W=12N\,G_2$).
Setting $Y=[e_0\mid e_{\mathrm{top}}\mid e_{\mathrm{wt}}]\in\F_p^{3N\times 3}$, the system accepts iff $v_{\mathrm{wt}}=0$ (i.e.\ $\sum_j e_j=1$, since $0\le\sum_j e_j\le t<p$) AND $v_{\mathrm{top}}=0$ (i.e.\ $T^{(j^*)}(u,v)=Z$, since $2^b\le p$), matching $\mathcal{P}_{\mathrm{LUT}}^{\mathrm{guard}}$ identically on all $2^{n_0}$ inputs.
\qed

\subsection{A normal form for the counting argument}

\begin{lemma}[Normal form for single-variable triangular systems]
\label{lem:normal-form}
Let $\mathcal{S}$ be any single-variable triangular ($G_m=1$) system $(h,W,s,\{\mathcal{B}_m\},Y)$ of Definition~\ref{def:fvb-system} over $\F_p$ with $D:=W-h$ non-root vertices, in which each non-root row $r\in\{h,\dots,W-1\}$ reads at most one Boolean variable $x_{j(r)}$ (with arbitrary invertible affine diagonal entry and arbitrary affine predecessor vectors).
Then there exists an equivalent system $\mathcal{S}'$ over $\F_p$ accepting the same set of inputs $x\in\{0,1\}^n$ and having the following properties.
\begin{enumerate}
    \item unit diagonal entries on all non-root rows,
    \item effective root count $h'\in[1, 2D+1]$,
    \item effective residual width $s'\le h'+D\le 3D+1$, and
    \item total description length at most $O((D+1)^2\log p + D\log n)$ bits.
\end{enumerate}
\end{lemma}
\begin{proof}
\begin{enumerate}
    \item \emph{Normalizing invertible diagonal entries on $\{0,1\}^n$.} Each non-root row $r\in\{h,\dots,W-1\}$ has the general single-variable affine form
    \[
    m_r(x) = (c_{r,0} + x_{j(r)} c_{r,1})e_r\T - \big(a_{r,0}\T + x_{j(r)} a_{r,1}\T\big),
    \]
    where $a_{r,0}, a_{r,1}\in\F_p^W$ are supported on coordinates $<r$ (not necessarily proportional), and everywhere-invertibility guarantees $c_{r,0}\ne 0$ and $c_{r,0}+c_{r,1}\ne 0$.
    On Boolean inputs $x_{j(r)}\in\{0,1\}$, the scalar inverse $(c_{r,0}+x_{j(r)}c_{r,1})^{-1}$ is itself affine in $x_{j(r)}$. Multiplying row $r$ by this nonzero scalar (using $x_{j(r)}^2=x_{j(r)}$) preserves the kernel $M_{\mathcal{S}}(x)T(x)=\binom{I_h}{0}$ identically on all $x\in\{0,1\}^n$ and replaces row $r$ by the unit-diagonal affine row $e_r\T - (\tilde{a}_{r,0}\T + x_{j(r)}\tilde{a}_{r,1}\T)$, where $\tilde{a}_{r,0}=c_{r,0}^{-1}a_{r,0}$ and $\tilde{a}_{r,1}=(c_{r,0}+c_{r,1})^{-1}(a_{r,0}+a_{r,1})-c_{r,0}^{-1}a_{r,0}$.

    \item \emph{Eliminating unused roots via finite-field direct complement.}
    Split $\tilde{a}_{r,b}=(\tilde{a}_{r,b}^{\mathrm{root}}, \tilde{a}_{r,b}^{\mathrm{gate}})\in\F_p^h\times\F_p^D$ ($b\in\{0,1\}$), and define the used functional subspace
    \[
    U_{\mathrm{used}} := \spn\!\Big(\{y_0^{\mathrm{root}}\} \cup \big\{\tilde{a}_{r,0}^{\mathrm{root}},\, \tilde{a}_{r,1}^{\mathrm{root}} : r\in\{h,\dots,W-1\}\big\}\Big) \subseteq \F_p^h,
    \]
    of dimension $h_{\mathrm{eff}} := \dim U_{\mathrm{used}} \le 2D+1$.
    Let $V_{\mathrm{null}}:=\{v\in\F_p^h : u\T v=0\ \forall u\in U_{\mathrm{used}}\}$ ($\dim V_{\mathrm{null}}=h-h_{\mathrm{eff}}$).
    If $h_{\mathrm{eff}}=0$, then $y_0^{\mathrm{root}}=0$ and all gate rows vanish on roots, so $T(x)\T y_0=0$ identically and $\mathcal{S}$ is replaced by $\mathcal{S}_{\mathrm{rej}}$ ($h'=1, D=0$).
    Otherwise ($h_{\mathrm{eff}}\ge 1$), choose any direct-sum complement $W_{\mathrm{act}}\subseteq\F_p^h$ with $\F_p^h = W_{\mathrm{act}}\oplus V_{\mathrm{null}}$ ($\dim W_{\mathrm{act}}=h_{\mathrm{eff}}\in[1,2D+1]$). Such a complement exists over every field $\F_p$ without assuming non-degeneracy of the dot product.
    For every $v\in V_{\mathrm{null}}$, induction on $r=h,\dots,W-1$ yields $T(x)v=\binom{v}{0}$ independent of $x$, so $v\T V(x)=(0,\, v\T(Y^B)^{\mathrm{root}})$ is a constant residual row independent of $x$.
    Quotienting the residual space $\F_p^s$ by $C_{\mathrm{const}}:=\{v\T(Y^B)^{\mathrm{root}} : v\in V_{\mathrm{null}}\}$ eliminates all of $V_{\mathrm{null}}$ without altering acceptance on any $x\in\{0,1\}^n$ ($e_1\T\in\Row(V(x))\iff e_1\T\in\Row(V(x)\bmod C_{\mathrm{const}})$).
    Restricting to a basis of $W_{\mathrm{act}}$ yields an equivalent system with $h':=h_{\mathrm{eff}}\in[1,2D+1]$ roots and $D$ gates.

    \item \emph{Compressing arbitrary residual width $s$ over $\F_p$ and bit count.}
    After Step~2, the residual output matrix $Y^B\in\F_p^{(h'+D)\times s}$ has $h'+D\le 3D+1$ rows, so keeping a column basis $Y'^B\in\F_p^{(h'+D)\times s'}$ ($s':=\rk(Y^B)\le 3D+1$) preserves $\ker_{\mathrm{left}}(T(x)\T Y^B)$ for all $x\in\{0,1\}^n$.
    The equivalent system $\mathcal{S}'$ is completely determined by: (a)~variable indices $j(r)\in[n]$ ($D\lceil\log_2(n+1)\rceil$ bits), (b)~gate vectors $(\tilde{a}_{r,0},\tilde{a}_{r,1})$ of length $\le 3D+1$ (at most $2D(3D+1)$ elements of $\F_p$), and (c)~compressed output $Y'\in\F_p^{(h'+D)\times(s'+1)}$ (at most $(3D+1)(3D+2)$ elements of $\F_p$), totaling $O((D+1)^2\log p + D\log n)$ bits.
\end{enumerate}
\qed
\end{proof}

\paragraph{Proof of Theorem~\ref{thm:main3}(3).}
Fix odd prime $p\ge 5$, integer $t=\Theta(n)$ with $t<p\le 2^{O(n)}$, $b:=\lfloor\log_2 p\rfloor\ge 2$, and power of two $N=2^a=\Theta(d)$ with $n^2\le d\le 2^{O(n)}$.
Then $n_0=t+2a+b=\Theta(n)$, $d_{\mathrm{guard}}=\Theta(d)$, $m_{\mathrm{guard}}=\Theta(nd)$, and $|\mathcal{F}_{\mathrm{LUT}}^{\mathrm{guard}}| = (2^b)^{tN^2} = 2^{btN^2}$.
Given any randomized $\UZFA(\ep)$ compiler with uniform miss $\ep\le\ep_0<1/2$ and worst-case non-root vertex count $D_{\mathrm{tot}}$ over tables and tapes, amplify by $r_0=O(\log(1/(1/2-\ep_0)))$ independent parallel repetitions to reduce the pointwise miss probability to $\ep'\le 1/8$ while multiplying $D_{\mathrm{tot}}$ by at most the constant $r_0$.
For each table tuple $T\in\mathcal{F}_{\mathrm{LUT}}^{\mathrm{guard}}$, let $\mathrm{err}(T,\omega)$ be the number of valid queries $(j,u,v)\in[t]\times[0,N)^2$ on which the compiled system $\mathcal{S}_\omega(T)$ misses $Z=T^{(j)}(u,v)$.
Then $\E_{\omega,T}[\mathrm{err}(T,\omega)]\le\ep' tN^2\le \frac{1}{8}tN^2$.
By Markov's inequality, there exists a fixed compiler tape $\omega^*$ such that at least half of all tables $T\in\mathcal{F}_{\mathrm{LUT}}^{\mathrm{guard}}$ satisfy $\mathrm{err}(T,\omega^*)\le \frac{1}{4}tN^2$.
By pointwise zero false acceptance (Axiom~(A3)), for each $(j,u,v)$, $\mathcal{S}_{\omega^*}(T)$ can accept at most one value $Z\in\{0,\dots,2^b-1\}$, namely the true value $T^{(j)}(u,v)$. Hence $\mathcal{S}_{\omega^*}(T)$ uniquely determines at least $\frac{3}{4}tN^2$ entries of $T$, leaving at most $\frac{1}{4}tN^2$ erased entries.
The number of tables consistent with any fixed compiled system $\mathcal{S}$ is therefore at most
\[
\sum_{k=0}^{\lfloor tN^2/4\rfloor}\binom{tN^2}{k}(2^b)^k \le 2^{\big(H_2(1/4)+\frac{b}{4}\big)tN^2} \le 2^{(0.812 + 0.25 b)tN^2}.
\]
Since $b\ge 2$, we have $b - (0.812 + 0.25b) = 0.75b - 0.812 \ge 0.34b$.
Covering at least half of all $2^{btN^2}$ tables therefore requires at least $\frac{1}{2}\cdot 2^{0.34 b t N^2}$ distinct compiled systems, hence at least $0.34 b t N^2 - 1 = \Omega(t N^2\log p) = \Omega(n d^2\log p)$ description bits.
Discarding any zero-gate branches (which are constant-rejecting by zero false acceptance on any rejecting input), each remaining active branch $\beta\in[B]$ has $D_\beta\ge 1$ (so $B\le D_{\mathrm{tot}}$).
Encoding the normalized branches via Lemma~\ref{lem:normal-form} together with $O(B)$ delimiter bits requires at most $\sum_{\beta=1}^B O(D_\beta^2\log p + D_\beta\log n_0 + 1) = O(D_{\mathrm{tot}}^2\log p + D_{\mathrm{tot}}\log n)$ bits.
Hence $O(D_{\mathrm{tot}}^2\log p + D_{\mathrm{tot}}\log n)\ge\Omega(nd^2\log p)$, yielding the worst-case bound $D_{\mathrm{tot}}=\Omega(\sqrt{n}\,d)$ (and at $d=n^2$: $D_{\mathrm{tot}}=\Omega(n^{5/2})$).
\qed

\section{Proof of Theorem~\ref{thm:main4}}
\label{app:thm4}

\subsection{Selective security of \textsf{FoldBiRoot-K}}

\paragraph{Correctness.}
In Construction~\ref{con:biroot}, $S(x) = U_{\mathrm{proj}} A_{\mathrm{red}}(x)\in\F_p^{d\times d}$ where $U_{\mathrm{proj}}\gets\Toep(d,\mu)$.
By Appendix~\ref{app:thm2}(1a), $e_1\T\in\Row(S(x))$ implies $e_1\T\in\Row(A_{\mathrm{red}}(x))$ for every projection, and for any accepting $x$, $\Prb_{U_{\mathrm{proj}}}[e_1\T\notin\Row(S(x))]\le 1/p$.
When $\alpha\T S(x) = e_1\T$, write $\alpha\T S^{(0)} + \sum_{u=1}^n x_u(\alpha\T S^{(u)}) = e_1\T$, so $-\alpha\T S^{(0)}_{:,t} = \sum_{u=1}^n x_u(\alpha\T S^{(u)})_t - \delta_{t,0}$.
Multiplying Eqs.~\eqref{eq:biroot-kroot}--\eqref{eq:biroot-kgate} by $\alpha\T$ and $c$:
\begin{align*}
c\T K_* &= c\T k + c\T W_0 L_0 + \sum_{a,b}\alpha_{aH_2+b} c\T D_b L_{0,a} \\
&\quad + \sum_{t=0}^{d-1}\!\Big((-\alpha\T S^{(0)}_{:,t})c\T W_0 L_t + \sum_{u=1}^n (\alpha\T S^{(u)})_t c\T W_u L_t\Big) \\
&= c\T k + \sum_{a=0}^{H_1-1} C_{\mathrm{row},a}\T L_{0,a}
+ \sum_{u=1}^n C_u\T L_{\mathrm{agg},u},
\end{align*}
because the $-\delta_{t,0} c\T W_0 L_t = -c\T W_0 L_0$ term cancels $+c\T W_0 L_0$ from $K_{\mathrm{gate}}$ identically.

\paragraph{Security reduction.}
Let $\mathcal{A}$ declare the selective challenge attribute $x^\star\in\{0,1\}^n$ before $\Setup$, make adaptive pre-challenge queries, submit adaptive messages $(\mathcal{M}_0,\mathcal{M}_1)$, and make unbounded adaptive post-challenge queries $Q_+$, with malformed queries rejected by syntax check and every legal query $\mathcal{P}_q$ satisfying $f_{\mathcal{P}_q}(x^\star)=0$.
Consider the five-step hybrid chain between $\mathsf{Game}_{\mathrm{real}}^{(0)}$ and $\mathsf{Game}_{\mathrm{real}}^{(1)}$:
\begin{enumerate}
    \item \emph{Finite-to-ideal coupling.} Cost $\rho_*$ on each endpoint ($2\rho_*$ total).
    \item \emph{$\DDH_1$ challenge relaxation ($b=0$ side, cost $\ep_1+2\rho_*$).} Replace $c=sA$ in $\CT^\star$ by uniform $c\gets\F_p^2$ (as in Appendix~\ref{app:thm1}, Step~2).
    \item \emph{$\DDH_2$ global query relaxation ($b=0$ side, cost $\ep_2+2\rho_*$).} Given a $\DDH_2$ challenge $([H]_2, [T_{\mathrm{sel}}]_2)$, answer every key query $\mathcal{P}_q$ (both pre-challenge and post-challenge) as follows:
    sample $U_{\mathrm{proj}}^{(q)}\gets\Toep(d,\mu)$ and form $S_q(x)=U_{\mathrm{proj}}^{(q)}A_{\mathrm{red},q}(x)$.
    By legality ($f_{\mathcal{P}_q}(x^\star)=0$) and the absence of false acceptance, $e_1\T\notin\Row(S_q(x^\star))$, so there exists a deterministically chosen normalized kernel witness $w^{(q)}=(1,w^{(q)}_1,\dots,w^{(q)}_{d-1})\T\in\F_p^d$ with $S_q(x^\star)w^{(q)}=0$.
    Sample $L_{0,a}:=r_{0,a}H_0$ ($a\in[0,H_1)$) and set $L_t := r_t H + w^{(q)}_t T_{\mathrm{sel}}$ ($t\in[0,d)$) with fresh $r_t\gets\F_p$.
    When $T_{\mathrm{sel}}\in\spn(H)$, this is exact. When $T_{\mathrm{sel}}\gets\F_p^2$, $\theta_{\mathrm{sel}}:=V\T T_{\mathrm{sel}}\ne 0$ with probability $1-1/p$.
    \item \emph{Simultaneous message-swap bijection (statistical cost $<2\nu$).}
    Conditioned on fixed $\mathcal{G}$, the bad event $\mathcal{B}_{\mathrm{sel}}:=\{c\T U=0 \lor V\T T_{\mathrm{sel}}=0\}$ has probability $\frac{2}{p}-\frac{1}{p^2}<\frac{2}{p}$ (averaging to $<2\nu(\lambda)$ over $\mathcal{E}_{\mathrm{gen}}$).
    Outside $\mathcal{B}_{\mathrm{sel}}$, write $\mathcal{M}_0\mathcal{M}_1^{-1}=[\Delta_{\mathrm{msg}}]_T$, set $\delta':=\Delta_{\mathrm{msg}}\cdot(\theta_{\mathrm{sel}}(c\T U))^{-1}\in\F_p$, and apply the bijective parameter shift:
    \[
    W'_0 := W_0 - \delta' U V\T, \quad
    W'_j := W_j + x^\star_j \delta' U V\T \ (j\in[n]), \quad
    k' := k + \delta'\theta_{\mathrm{sel}} U,
    \]
    keeping $\{D_b\}$ untouched.
    We show by induction on the queries that this substitution preserves the transcript, even when each query depends on the preceding answers.
    \begin{itemize}
        \item $\PK$: $A\T U=0$ leaves $[W'_0{}\T A]_1, [W'_j{}\T A]_1, [A\T k']_T$ unchanged.
        \item $\CT^\star$: $W'_j + x^\star_j W'_0 = W_j + x^\star_j W_0$ leaves every $C_j^\star$ unchanged, and $\mathcal{M}_1\cdot[c\T k']_T = \mathcal{M}_1\cdot[c\T k + \delta'\theta_{\mathrm{sel}}(c\T U)]_T = \mathcal{M}_0\cdot[c\T k]_T$ swaps $\mathcal{M}_0\leftrightarrow\mathcal{M}_1$.
        Since the pre-challenge transcript is unchanged, the adversary chooses the same pair $(\mathcal M_0,\mathcal M_1)$ in both experiments.
        \item Every key query $q$ (pre- or post-challenge, by induction on query index $q$): since $V\T L_t = w^{(q)}_t\theta_{\mathrm{sel}}$ and $w^{(q)}_0=1$:
        \begin{align*}
        \Delta K_{\mathrm{gate}} &= (k'-k) + (W'_0-W_0)L_0 = \delta'\theta_{\mathrm{sel}} U - \delta' w^{(q)}_0 \theta_{\mathrm{sel}} U = 0, \\
        \Delta K_{\mathrm{root},r}\T &= \sum_{t=0}^{d-1}\!\Big(-S^{(0)}_{q,r,t}(-\delta' w^{(q)}_t\theta_{\mathrm{sel}} U\T) + \sum_{u=1}^n S^{(u)}_{q,r,t}(x^\star_u \delta' w^{(q)}_t\theta_{\mathrm{sel}} U\T)\Big) \\
        &= \delta'\theta_{\mathrm{sel}}\big(S_q(x^\star)w^{(q)}\big)_r U\T = 0.
        \end{align*}
        Each response is therefore unchanged. By induction on $q$, the views for $b=0$ and $b=1$ have the same distribution outside $\mathcal B_{\mathrm{sel}}$.
    \end{itemize}
    \item Reverse $\DDH_2$ ($\ep_2+2\rho_*$) and $\DDH_1$ ($\ep_1+2\rho_*$) on the $b=1$ side.
\end{enumerate}
Summing gives $2\ep_1 + 2\ep_2 + 2\nu + (2 + 4\cdot 2)\rho_* = 2\ep_1 + 2\ep_2 + 2\nu + 10\rho_*$.
\qed

\subsection{The space of linear root shifts}

\paragraph{Part (2a). Dimension of the space.}
Let $A\in\F_p^{(k+1)\times k}$ have full column rank $k$, so $\ker(A\T)=\spn(u_\perp)$ is $1$-dimensional ($u_\perp\in\F_p^{k+1}\setminus\{0\}$).
For each $b\in[0,h_2)$, the condition $A\T\Delta D_b = 0$ holds iff every column of $\Delta D_b$ lies in $\spn(u_\perp)$, i.e.\ $\Delta D_b = u_\perp \eta_b\T$ for a unique vector $\eta_b\in\F_p^{m_0}$.
The second condition $\Delta D_b H_0 = 0$ then becomes $u_\perp(\eta_b\T H_0)=0 \iff \eta_b\in\ker(H_0\T)$.
Since $H_0\in\F_p^{m_0\times(m_0-s)}$ has rank $m_0-s$, $\dim\ker(H_0\T)=s$.
Since $\eta_0,\dots,\eta_{h_2-1}\in\ker(H_0\T)$ are completely independent across $b\in[0,h_2)$,
\[
\dim(\mathcal{S}_{\mathrm{root}}) = \sum_{b=0}^{h_2-1}\dim\ker(H_0\T) = s h_2 = \frac{s}{m_0}(m_0 h_2) = \frac{s}{m_0} C_{\mathrm{root}}.
\]
Let $E\in\F_p^{s\times h_2}$ collect the coordinates of $\eta_0,\dots,\eta_{h_2-1}$ in a basis $V_0\in\F_p^{m_0\times s}$ of $\ker(H_0\T)$ (so $\eta_b = V_0 E_{:,b}$).
For any $h_1$ target root vectors $L'_{0,0},\dots,L'_{0,h_1-1}\in\F_p^{m_0}$, form $\Theta\in\F_p^{h_1\times s}$ with rows $\Theta_{a,:}:=(L'_{0,a})\T V_0$.
Then the induced $h_1\times h_2$ matrix of scalar shifts along $u_\perp$ is $(\Delta D_b L'_{0,a}) = u_\perp(\Theta E)_{a,b}$, which factors through $\F_p^s$ and therefore has rank at most $s$.
Finally, if multiple normal bases $H_0^{(1)},\dots,H_0^{(q)}$ satisfy $\sum_{i=1}^q\Col(H_0^{(i)})=\F_p^{m_0}$, then $\bigcap_{i=1}^q\ker((H_0^{(i)})\T) = (\sum_{i=1}^q\Col(H_0^{(i)}))^\perp = \{0\}$, forcing $\eta_b=0$ for all $b$ and hence $\dim(\mathcal{S}_{\mathrm{root}}^{\mathrm{multi}})=0$.

\paragraph{Part (2b). Direct observation of a rank-one shift.}
At $s=1$ and square $h_1=h_2=h\ge 2$, every directly observed shift matrix $\Delta = \theta\delta\T\in\F_p^{h\times h}$ has rank at most $1 < h$, so $\det(\Delta)=0$ with probability $1$ (a degree-$h$ polynomial test).
For a uniformly random $Y\gets U(\F_p^{h\times h})$,
\[
\Prb[\det(Y)\ne 0] = \frac{|\GL_h(\F_p)|}{p^{h^2}} = \prod_{i=1}^h (1 - p^{-i}) > 1 - \sum_{i=1}^h p^{-i} > 1 - \frac{1}{p-1} > 1 - \frac{2}{p}
\]
(using Bernoulli's inequality $\prod_{i=1}^h(1-p^{-i}) > 1 - \sum_{i=1}^h p^{-i} > 1 - \frac{1}{p-1} \ge 1 - \frac{3}{2p} > 1 - \frac{2}{p}$ for all odd primes $p\ge 3$).
Therefore the single event $E_{\det}:=\{\det(\cdot)=0\}$ satisfies
\[
\TV\big(\Delta_{\mathrm{rank1}}, U(\F_p^{h\times h})\big) \ge \Prb[\Delta\in E_{\det}] - \Prb[Y\in E_{\det}] = \prod_{i=1}^h(1-p^{-i}) > 1 - \frac{2}{p}.
\]
\qed

\clearpage
\section{Comparison with KLMM}
\label{app:klmm}

We compare Toeplitz $L'$ with the adaptive multi-use scheme of Kowalczyk et al.~\cite[Section~3, pp.~7--9]{KLMM}. Both schemes use a universe of $2n$ literals with $n$ active literals per ciphertext. The policy has $m$ rows and $d$ columns, with $m\ge d$. We set $r=d$ and $t=m$ in KLMM. For Toeplitz $L'$ we use a dedicated setup with $H_*=d$ and $q\le\mu\le m$ gates.

The dual pairing vector spaces in KLMM have dimensions $6$, $3(d+1)$ and $3$. Table~\ref{tab:klmm} counts source-group elements and the source-group exponentiations performed during encryption. The counts exclude operations in $G_T$ and assume direct exponentiation without precomputation or simultaneous exponentiation.

\begin{table}[!htb]
\centering
\caption{Source-group costs of KLMM~\cite{KLMM} and Toeplitz $L'$ under the same policy dimensions. The last column subtracts the cost of $L'$ from that of KLMM.}
\label{tab:klmm}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Quantity & KLMM & Toeplitz $L'$ & Difference \\
\midrule
Public key & $12+3(d+1)^2+6n$ & $2n+2d+4$ & $3d^2+4d+4n+11$ \\
Ciphertext & $6+3(d+1)+3n$ & $2n+2d+2$ & $n+d+7$ \\
Secret key & $6+(3d+6)m$ & $4q+2d+2$ & $(3d+6)m-4q-2d+4$ \\
Encryption & $12+3(d+1)^2+3n$ & $2n+2d+2$ & $3d^2+4d+n+13$ \\
\bottomrule
\end{tabular*}
\end{table}

Since $q\le m$ and $d\le m$, Toeplitz $L'$ saves at least $3dm+4$ secret-key elements. It also removes the quadratic dependence on $d$ from the public key and the encryption cost.

KLMM has deterministic policy evaluation. Toeplitz $L'$ requires $(\mu+d-1)\lceil\log_2 p\rceil$ bits to store the public projection in fixed-width form. A rejecting input always remains rejecting. On an authorized input the projection misses with probability at most $1/p$ under uniform field sampling, subject to the finite-sampling correction in Lemma~\ref{lem:sampling}. Both schemes use randomness in $\Setup$, $\Enc$ and $\KeyGen$.

\end{document}